\documentclass[12pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage[
    colorlinks=true,
    linkcolor=purple,
    citecolor=cyan,
    urlcolor=magenta
]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{restatedthm}{\restatedname}
\newcommand{\restatedname}{}
\newenvironment{restated}[3][]{\renewcommand{\restatedname}{#2~\ref{#3}}\ifx\relax#1\relax\begin{restatedthm}\else\begin{restatedthm}[#1]\fi}{\end{restatedthm}}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\Bcal}{\mathscr{B}}
\newcommand{\Vsp}{\mathcal{V}}
\newcommand{\Gsp}{\mathcal{G}}
\newcommand{\Zsp}{\mathcal{Z}}
\newcommand{\Fsp}{\mathcal{F}}
\newcommand{\Usp}{\mathcal{U}}
\newcommand{\Ysp}{\mathcal{Y}}
\newcommand{\g}{\mathfrak{g}}
\newcommand{\kf}{\mathfrak{k}}
\newcommand{\pf}{\mathfrak{p}}
\newcommand{\af}{\mathfrak{a}}
\newcommand{\zf}{\mathfrak{z}}
\newcommand{\nf}{\mathfrak{n}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\slt}{\mathfrak{sl}_2}
\newcommand{\Nh}{\widehat N}
\numberwithin{equation}{section}

\title[The normalized power sequence of a matrix]{An asymptotic expansion of the\\ normalized power sequence of a matrix}

\author{Soumyashant Nayak}
\address{Statistics and Mathematics Unit, Indian Statistical Institute, 8th Mile, Mysore Road, RVCE Post, Bengaluru, Karnataka 560059, India}
\email{soumyashant@isibang.ac.in}

\subjclass[2020]{Primary 15A18; Secondary 15A21, 22E46, 47A10}
\keywords{Normalized power sequence, singular values, Gohberg--Kaashoek--Kos theorem, Yamamoto's theorem, weight filtration, $\slt$-triples, semisimple Lie groups, Cartan projection}

\begin{document}

\begin{abstract}
For a matrix $T\in M_m(\mathbb{C})$, let $|T|:=(T^*T)^{1/2}$. For $A\in M_m(\mathbb{C})$, it is known that the normalized powers $|A^n|^{1/n}$ converge in norm to a positive semidefinite matrix $H(A)$ whose eigenvalues are the moduli of the eigenvalues of $A$. We show that there is a Hermitian matrix $W(A)$ constructed from the weight filtration of the nilpotent part of $A$ in its Jordan--Chevalley decomposition, such that, with the logarithms taken on $(\ker A^m)^\perp$, we have
\[
\log\bigl(|A^n|^{1/n}\bigr)=\log H(A)+\frac{\log n}{n}\,W(A)+O\Bigl(\frac1n\Bigr).
\]
The matrices $H(A)$ and $W(A)$ commute, and for $n\ge m$, the nonzero singular values of $A^n$ are of the order of $a^nn^w$, where $(a,w)$ runs over the pairs of joint eigenvalues of $H(A)$ and $W(A)$ on $(\ker A^m)^\perp$, counted with multiplicity. The expansion strengthens a theorem of Gohberg, Kaashoek and Kos on the singular values of $A^n$, and shows that the convergence has order $\log n/n$ unless $A$ is diagonalizable on $\operatorname{ran}A^m$, in which case the error is $O(1/n)$. For an element $g$ of a noncompact connected real semisimple Lie group, we show that the logarithm of the absolute value of $g^n$ and the Cartan projection of $g^n$ are each of the form $nX+(\log n)Y+O(1)$, for elements $X$ and $Y$ of the Lie algebra, and that $Y=0$ if and only if the unipotent part of $g$ in its multiplicative Jordan decomposition is trivial.
\end{abstract}

\maketitle

\tableofcontents
\section{Introduction}\label{sec:intro}

For a bounded operator $T$ on a complex Hilbert space, we call $|T|:=(T^*T)^{1/2}$ the \emph{absolute value} of $T$. For $A\in M_m(\C)$, let $s_i(A)$ denote the $i^{\mathrm{th}}$-largest singular value of $A$, and let $\lambda_1(A),\ldots,\lambda_m(A)$ be the eigenvalues of $A$, counted with algebraic multiplicity and ordered so that $|\lambda_1(A)|\ge\cdots\ge|\lambda_m(A)|$. Building upon the work of Gautschi \cite{Gautschi53a,Gautschi53b}, Yamamoto \cite{Yamamoto67} proved that
\[
\lim_{n\to\infty}s_i(A^n)^{1/n}=|\lambda_i(A)|\qquad(1\le i\le m).
\]
In \cite{Nayak23}, the author proved an operator-valued strengthening of this theorem, namely, that the \emph{normalized power sequence}, $\{|A^n|^{1/n}\}_{n\in\N}$, converges in norm. As the eigenvalues of the limit are the numbers $|\lambda_i(A)|$, Yamamoto's theorem follows by eigenvalue perturbation.

The limit of the normalized power sequence depends only on the exponential rates of growth of the singular values of $A^n$, which may also contain polynomial factors in $n$, as the following example shows. Let $A=I_3+N_3$, where $N_3e_3=e_2$, $N_3e_2=e_1$ and $N_3e_1=0$. Then $|A^n|^{1/n}\to I$, whereas
\[
s_1(A^n)=\frac{n^2}{2}\Bigl(1+O\Bigl(\frac1n\Bigr)\Bigr),\qquad
s_2(A^n)=1+O\Bigl(\frac1n\Bigr),\qquad
s_3(A^n)=\frac{2}{n^2}\Bigl(1+O\Bigl(\frac1n\Bigr)\Bigr).
\]
The lines spanned by the corresponding right singular vectors converge to those spanned by $e_3,e_2,e_1$, respectively, and
\[
\log|A^n|=(\log n)\diag(-2,0,2)+O(1).
\]
Thus, although $A$ is unipotent, $s_1(A^n)$ grows like $n^2$ and $s_3(A^n)$ decays like $n^{-2}$. Our first objective is to describe the term of order $\log n$ for every matrix, and our second is to identify the bounded term that follows it in the expansion of $\log|A^n|$.

For the singular values, a refinement of Yamamoto's theorem which captures these polynomial factors is due to Gohberg, Kaashoek and Kos \cite[Theorem 2.3]{GohbergKaashoekKos96}. If $r=\operatorname{rank}A^m$, then $s_i(A^n)=0$ for $i>r$ and $n\ge m$, whereas each $s_i(A^n)$ with $i\le r$ is bounded above and below by positive multiples of $|\lambda_i(A)|^nn^w$, for an integer $w$ determined by the Jordan form of $A$. For matrices in Jordan form, they also determined the constant factors, with relative error $O(1/n)$ \cite[Theorems 2.1 and 2.2]{GohbergKaashoekKos96}. We give an operator-valued strengthening of the first result, and extend the second to arbitrary matrices.

To state our results, let $A=D+N$ be the Jordan--Chevalley decomposition of $A$, where $D$ is diagonalizable, $N$ is nilpotent and $DN=ND$ (see \cite[\S4.2]{Humphreys72}). Let $0\le a_1<\cdots<a_\ell$ be the distinct moduli of the eigenvalues of $A$. For $1\le j\le\ell$, let $\Vsp_j$ be the sum of the eigenspaces of $D$ for the eigenvalues of modulus at most $a_j$, let $E_j$ be the orthogonal projection onto $\Vsp_j$, and put $E_0:=0$. By \cite[Theorem 3.8]{Nayak23}, the limit of the normalized power sequence of $A$ is
\[
H(A):=\sum_{j=1}^\ell a_j(E_j-E_{j-1}).
\]
Similarly, let $\Gsp_j$ be the sum of the eigenspaces of $D$ for the eigenvalues of modulus $a_j$. As $N$ commutes with $D$, it leaves $\Gsp_j$ invariant, and we let $N_j\colon\Gsp_j\to\Gsp_j$ be the restriction of $N$.

We assign to the vectors of a Jordan chain $v,Nv,\ldots,N^{p-1}v$ the \emph{weights}
\[
p-1,p-3,\ldots,1-p,
\]
that is, $N^iv$ has weight $p-1-2i$. For $w\in\Z$, let $M_w(N_j)$ be the span of the vectors of weight at most $w$ in a Jordan basis of $N_j$. This subspace does not depend on the choice of the Jordan basis (Lemma~\ref{lem:weight}), and the increasing filtration $\{M_w(N_j)\}_{w\in\Z}$ is the \emph{weight filtration} of $N_j$. A pair $L=(a_j,w)$ with $a_j>0$ and
\[
m_w(N_j):=\dim M_w(N_j)-\dim M_{w-1}(N_j)>0
\]
is called a \emph{growth type} of $A$, as the singular values of $A^n$ belonging to it are of the order of $a_j^nn^w$ (Corollary~\ref{cor:singular}). Growth types are ordered lexicographically.

Let $P_A$ be the orthogonal projection onto $(\ker A^m)^\perp$. For a growth type $L=(a_j,w)$, let $F_L$ be the orthogonal projection onto $\Vsp_{j-1}\oplus M_w(N_j)$, and put $\Pi_L:=F_L-F_{L^-}$, where $L^-$ is the preceding growth type, and $F_{L^-}:=I-P_A$ if $L$ is the smallest growth type. The projections $\Pi_L$ are mutually orthogonal, and their sum is $P_A$. Writing $L=(a_L,w_L)$, we have $H(A)=\sum_La_L\Pi_L$, and we define the \emph{weight operator}
\[
W(A):=\sum_Lw_L\Pi_L.
\]
The span of the right singular vectors of $A^n$ belonging to the singular values of the order $a_L^nn^{w_L}$ converges to $\ran\Pi_L$ (Lemma~\ref{lem:moving-flag}).

\begin{restated}[invertible case]{Theorem}{thm:second}
Let $A\in M_m(\C)$ be invertible. Then
\[
\log|A^n|=n\log H(A)+(\log n)W(A)+R_n,\qquad \sup_n\norm{R_n}<\infty.
\]
In particular, $(\log|A^n|-n\log H(A))/\log n\to W(A)$ in norm.
\end{restated}

For singular $A$, the same assertion holds on $(\ker A^m)^\perp$ for $n\ge m$, with the logarithm $\log_{P_A}$ of the restriction to this subspace (Section~\ref{subsec:fun}). Dividing by $n$ and exponentiating, we obtain
\[
|A^n|^{1/n}=H(A)+\frac{\log n}{n}H(A)W(A)+O\Bigl(\frac1n\Bigr).
\]
Consequently, the rate of convergence is $O(1/n)$ if $N_j=0$ for every $j$ with $a_j>0$, and otherwise $\norm{|A^n|^{1/n}-H(A)}=(\log n/n)\norm{H(A)W(A)}+O(1/n)$ (Corollary~\ref{cor:rate}).

To interpret this for the singular values, list the growth types in decreasing order as $(\alpha_1,w_1)\ge\cdots\ge(\alpha_r,w_r)$, each growth type $(a_j,w)$ being repeated $m_w(N_j)$ times. Then
\begin{equation}\label{eq:sv-second}
\log s_i(A^n)=n\log\alpha_i+w_i\log n+O(1)\qquad(1\le i\le r),
\end{equation}
which is the estimate of Gohberg, Kaashoek and Kos, with the exponents read off from the weight filtration. Dividing by $n$, we get
\begin{equation}\label{eq:yamamoto-rate}
s_i(A^n)^{1/n}=|\lambda_i(A)|\Bigl(1+w_i\frac{\log n}{n}+O\Bigl(\frac1n\Bigr)\Bigr)\qquad(1\le i\le r).
\end{equation}
Unlike \eqref{eq:sv-second}, Theorem~\ref{thm:second} also identifies the subspaces $\ran\Pi_L$ to which the spans of the right singular vectors of $A^n$ converge.

Our arguments are based on a factorization suggested by the elementary identity
\begin{equation}\label{eq:2x2}
\begin{pmatrix}1&n\\0&1\end{pmatrix}
=\begin{pmatrix}0&1\\-1&0\end{pmatrix}
\begin{pmatrix}1&-1/n\\0&1\end{pmatrix}
\begin{pmatrix}n^{-1}&0\\0&n\end{pmatrix}
\begin{pmatrix}1&0\\1/n&1\end{pmatrix}.
\end{equation}
Here the powers $n^{\pm1}$ appear only in the diagonal factor, the first two factors and their inverses are uniformly bounded in $n$, and the last factor is $I+O(1/n)$. In general, we have the following factorization.

\begin{restated}[invertible case]{Theorem}{thm:normal}
Let $A\in M_m(\C)$ be invertible. There are $n_0\in\N$ and invertible matrices $\Theta_n,T_n$, $n\ge n_0$, such that
\[
A^n=\Theta_n e^{n\log H(A)+(\log n)W(A)}T_n,
\]
where $\Theta_n$ and $\Theta_n^{-1}$ are uniformly bounded and $\norm{T_n-I}=O(1/n)$.
\end{restated}

To construct these factors, we write $A=A_eA_he^{\Nh}$ on $\ran A^m$, where $A_e$ is diagonalizable with eigenvalues of modulus $1$, $A_h$ is diagonalizable with positive eigenvalues, $\Nh$ is nilpotent, and the three operators commute. An $\slt$-triple $(\Nh,Z,\Nh^+)$ attached to a Jordan basis of $\Nh$ gives
\[
e^{n\Nh}=\Omega e^{-\Nh/n}n^Ze^{\Nh^+/n},\qquad \Omega:=e^{\Nh}e^{-\Nh^+}e^{\Nh}.
\]
The powers of $n$ in Theorem~\ref{thm:second} come from the factor $n^Z$. In general, the diagonalizable matrix $A_h^nn^Z$ is not Hermitian, and a version of Gram--Schmidt orthogonalization for the flag of subspaces $\Vsp_{j-1}\oplus M_w(N_j)$ replaces it by $e^{\Psi_n}$, where $\Psi_n:=n\log_{P_A}H(A)+(\log n)W(A)$, up to a left factor which is uniformly bounded together with its inverse. Comparing the singular subspaces of $A^n$ with this flag, we obtain Theorem~\ref{thm:second}, and a Schur complement computation identifies the bounded terms in \eqref{eq:sv-second} and in Theorem~\ref{thm:second}. The weight filtration of a nilpotent operator, and an $\slt$-triple adapted to it, play a similar role in Schmid's norm estimates for degenerating variations of Hodge structure, where they govern the polynomial growth of Hodge norms (see \cite{Schmid73,CattaniKaplanSchmid86}).

We call the term $O(1)$ in \eqref{eq:sv-second} and the remainder $R_n$ in Theorem~\ref{thm:second} the \emph{bounded terms} in the expansions of $\log s_i(A^n)$ and of $\log|A^n|$, respectively. They need not converge, but they are asymptotically almost periodic. Let $\tau$ be the tuple of the phases $\lambda/|\lambda|$ of the distinct nonzero eigenvalues $\lambda$ of $A$. In Section~\ref{sec:bounded}, we construct continuous functions $R$ and $f_1,\ldots,f_r$ on a torus such that
\[
\log s_i(A^n)=n\log\alpha_i+w_i\log n+\log f_i(\tau^n)+O(1/n)
\]
and, on $(\ker A^m)^\perp$,
\[
\log_{P_A}|A^n|=n\log_{P_A}H(A)+(\log n)W(A)+R(\tau^n)+O\Bigl(\frac{\log n}{n}\Bigr).
\]
Although the construction uses a Jordan basis, the values of these functions on the closed subgroup generated by $\tau$ do not depend on it. If no growth type arises from two distinct eigenvalues, the terms $\log f_i(\tau^n)$ and $R(\tau^n)$ do not depend on $n$, and otherwise they may oscillate (Example~\ref{ex:third}). The functions $f_i$ extend the constant factors of \cite[Theorems 2.1 and 2.2]{GohbergKaashoekKos96} to matrices which are not in Jordan form.

For an element $g$ of a noncompact connected real semisimple Lie group, the same method gives
\[
\log|g^n|=n\Lambda(g)+(\log n)W(g)+O(1)
\]
and identifies the coefficient of $\log n$ in the Cartan projection of $g^n$ (Theorems~\ref{thm:lie} and~\ref{thm:lie-cartan}). For the latter, we use an $\slt$-triple which commutes with the hyperbolic part of $g$, together with a choice of Weyl chamber corresponding to the lexicographic order of growth types. This recovers the extension of Yamamoto's theorem by Tam and Huang \cite{TamHuang06}, the case $g_1=g_2=1$ of the operator-valued extension due to Huang and Tam \cite[Theorem 3.1]{HuangTam}, and the coefficient of $\log n$ computed in \cite[Lemma 3.5]{KimOhPan26} for elements whose hyperbolic part is trivial. Here, both the hyperbolic and the unipotent part of $g$ may be nontrivial.

The convergence of the normalized power sequence has also been studied for compact, spectral and Riesz operators on Hilbert space \cite{BhatBala24,NayakShekhawatSpectral,NayakShekhawatRiesz}, and in finite von Neumann algebras \cite{HaagerupSchultz09,BowenHayesLin21}. For Riesz operators, this gives an operator-valued strengthening of the extension of Yamamoto's theorem to compact operators, due to Yamamoto and Davis \cite{Yamamoto68,Davis70}. In finite von Neumann algebras, the term of order $\log n$ is studied in the companion paper \cite{NayakVNA}.

The article is organized as follows. In Section~\ref{sec:prelim}, we collect the tools from matrix analysis that we need, and in Section~\ref{sec:weight}, we define the weight operator. The factorization of $A^n$ is proved in Section~\ref{sec:normal}, and it is used in Section~\ref{sec:second} to derive the terms of order $n$ and $\log n$ in the expansions of $\log s_i(A^n)$ and $\log|A^n|$, and in Section~\ref{sec:bounded} to determine the bounded terms in these expansions. Section~\ref{sec:lie} contains the results for Lie groups, and the structure theory needed there is collected in Appendix~\ref{app:lie-background}. In Appendix~\ref{app:complements}, we show that the matrices $H(A-\lambda_0)$ and $W(A-\lambda_0)$ determine the Jordan form of $A$, and we interpret Theorem~\ref{thm:second} geometrically. For the convenience of the reader, we summarize below the notation used in Sections~\ref{sec:prelim}--\ref{sec:bounded}.
\medskip

{\small
\begin{list}{}{\setlength{\leftmargin}{0.3\textwidth}\setlength{\labelwidth}{0.28\textwidth}\setlength{\labelsep}{0.02\textwidth}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\renewcommand{\makelabel}[1]{#1\hfil}}
\item[$0\le a_1<\cdots<a_\ell$] distinct moduli of the eigenvalues of $A$
\item[$\Vsp_j$, $E_j$] sum of the eigenspaces of $D$ for the eigenvalues of modulus at most $a_j$, and its orthogonal projection
\item[$\Gsp_j$, $N_j$] sum of the eigenspaces of $D$ for the eigenvalues of modulus $a_j$, and the restriction of $N$ to it
\item[$M_w(N)$, $m_w(N)$] weight filtration of a nilpotent operator $N$, and its multiplicities (Definition~\ref{def:weight})
\item[$L=(a_L,w_L)$] growth type, that is, a pair $(a_j,w)$ with $a_j>0$ and $m_w(N_j)>0$ (Section~\ref{subsec:nps})
\item[$(\alpha_i,w_i)$] the growth types in decreasing order, each $(a_j,w)$ repeated $m_w(N_j)$ times
\item[$F_L$, $\Pi_L$] projection onto $\Vsp_{j-1}\oplus M_w(N_j)$ for $L=(a_j,w)$, and $F_L-F_{L^-}$
\item[$P_A$, $\log_{P_A}$] projection onto $(\ker A^m)^\perp$, and the logarithm on its range (Section~\ref{subsec:fun})
\item[$H(A)$, $W(A)$] $\sum_La_L\Pi_L$ and $\sum_Lw_L\Pi_L$
\item[$\varphi_L(n)$, $\Psi_n$] $n\log a_L+w_L\log n$ and $\sum_L\varphi_L(n)\Pi_L$
\item[$\Zsp_L$, $i_L$, $r_L$] span of the Jordan basis vectors with growth type $L$, number of those with larger growth type, and $\dim\Zsp_L$ (Section~\ref{subsec:setup})
\item[$\Omega$] Weyl element of the $\slt$-triple attached to a Jordan basis (Sections~\ref{subsec:weight} and~\ref{subsec:setup})
\item[$\Gamma_L(n)$, $\tau$] matrix whose singular values give the bounded terms in the expansions of $\log s_i(A^n)$ with $(\alpha_i,w_i)=L$, and tuple of phases of the distinct nonzero eigenvalues (Section~\ref{subsec:gamma})
\end{list}
}
\medskip

\section{Preliminaries from matrix analysis}\label{sec:prelim}

In this section, we document notation, and some basic concepts and lemmas from matrix analysis needed in the rest of the article. Our general reference for matrix analysis is \cite{Bhatia97}.

\subsection{Singular values and singular subspaces}\label{subsec:sv}
We identify linear operators on $\C^m$ with matrices in $M_m(\C)$, and equip $M_m(\C)$ with the operator norm $\norm{\cdot}$. We write $\Tr$ for the usual trace on $M_m(\C)$, and $\kappa(G):=\norm{G}\norm{G^{-1}}$ for an invertible matrix $G$. Asymptotic statements refer to $n\to\infty$. All implicit constants, in the symbol $O(\cdot)$ and in assertions that a quantity is bounded above and below by positive multiples of another, are independent of $n$, but may depend on $A$ and on auxiliary choices fixed once and for all, such as the Jordan basis chosen in Section~\ref{subsec:setup}.

For $X\in M_m(\C)$ and $i\in\N$, let
\[
s_i(X):=\inf\big\{\norm{X|_{\mathcal L^\perp}}:\ \mathcal L\subseteq\C^m\text{ is a subspace with }\dim\mathcal L<i\big\},
\]
and put $s_0(X):=+\infty$. If $X$ has a singular value decomposition $X=\sum_{i=1}^m\sigma_iu_iv_i^*$, with $\sigma_1\ge\cdots\ge\sigma_m\ge0$ and orthonormal bases $(u_i)$ and $(v_i)$ of $\C^m$, then $s_i(X)=\sigma_i$ for $i\le m$, $s_i(X)=0$ for $i>m$, and $|X|=\sum_is_i(X)\,v_iv_i^*$. We call $v_i$ a \emph{right singular vector} of $X$ belonging to $s_i(X)$.

If $s_k(X)>s_{k+1}(X)$, then the span $\Usp_k(X)$ of the right singular vectors belonging to $s_1(X),\ldots,s_k(X)$ does not depend on their choice. We call it the \emph{leading right singular subspace} of $X$ of dimension $k$. Then $\norm{X\xi}\ge s_k(X)\norm\xi$ for $\xi\in\Usp_k(X)$, $\norm{X\xi}\le s_{k+1}(X)\norm\xi$ for $\xi\perp\Usp_k(X)$, and $X$ maps $\Usp_k(X)$ and its orthogonal complement into orthogonal subspaces. For $0\le d\le m$ with $s_{m-d}(X)>s_{m-d+1}(X)$, the subspace $\Bcal_d(X):=\Usp_{m-d}(X)^\perp$ is spanned by the right singular vectors belonging to the $d$ smallest singular values, and we call it the \emph{trailing right singular subspace} of $X$ of dimension $d$. As $s_0(X)=+\infty$, we have $\Bcal_m(X)=\C^m$.

Directly from the definition, we have
\begin{equation}\label{eq:svineq}
s_i(XY)\le\norm{X}\,s_i(Y),\qquad s_i(XY)\le s_i(X)\,\norm{Y}
\end{equation}
(for the second inequality, replace $\mathcal L$ by $Y^*\mathcal L$). The same definition and the same proof apply to rectangular matrices. In particular, if $Q$ and $R$ are invertible, then $s_i(QYR)\le\norm Q\norm R\,s_i(Y)$ and $s_i(Y)\le\norm{Q^{-1}}\norm{R^{-1}}\,s_i(QYR)$. Moreover,
\begin{equation}\label{eq:svop}
|s_i(X)-s_i(Y)|\le\norm{X-Y}\qquad(i\in\N).
\end{equation}

For subspaces $\Vsp,\Vsp'$ of $\C^m$ with orthogonal projections $P,P'$, we use the distance $\norm{P-P'}$, which is also the distance $\norm{(I-P)-(I-P')}$ between their orthogonal complements. If $\dim\Vsp=\dim\Vsp'$, then
\begin{equation}\label{eq:gap}
\norm{P-P'}=\norm{(I-P')P}=\norm{(I-P)P'}
\end{equation}
(see \cite[Theorem I.6.34]{Kato}). For a subspace $\Vsp\subseteq\C^m$, we also write $P_\Vsp$ for the orthogonal projection onto $\Vsp$. If $T\in M_m(\C)$ is invertible with $\norm{T-I}\le\frac12$, then, for every subspace $\Vsp$,
\begin{equation}\label{eq:moving}
\norm{P_{T\Vsp}-P_\Vsp}\le2\norm{T-I}.
\end{equation}
Indeed, for a unit vector $v\in\Vsp$, we have $\norm{Tv}\ge\frac12$, whence the unit vector $Tv/\norm{Tv}$ lies at distance at most $\norm{Tv-v}/\norm{Tv}\le2\norm{T-I}$ from $\Vsp$. As $\dim T\Vsp=\dim\Vsp$, \eqref{eq:moving} follows from \eqref{eq:gap}.

The following lemma locates a trailing right singular subspace by means of a single norm estimate. It is an elementary bound of the same type as the $\sin\Theta$ theorems of Davis and Kahan \cite{DavisKahan70} and of Wedin \cite{Wedin72}, which bound the distance between an approximate and an exact spectral (respectively, singular) subspace by the norm of a residual divided by a gap between eigenvalues (respectively, singular values). In the lemma, the residual is $\norm{X|_\Vsp}$, and the gap is replaced by $s_{m-d}(X)$. We need no other perturbation bound for singular subspaces.

\begin{lemma}\label{lem:bottom}
Let $X\in M_m(\C)$, let $\Vsp\subseteq\C^m$ be a subspace of dimension $d$, and suppose that $s_{m-d}(X)>0$ and $\norm{X|_\Vsp}\le\varepsilon\,s_{m-d}(X)$, where $0\le\varepsilon<1$. Then $s_{m-d+1}(X)\le\varepsilon\,s_{m-d}(X)$, so that the trailing right singular subspace $\Bcal_d(X)$ is defined, and the orthogonal projections onto $\Bcal_d(X)$ and $\Vsp$ lie at distance at most $\varepsilon$.
\end{lemma}

\begin{proof}
Taking $\mathcal L=\Vsp^\perp$ in the definition of $s_{m-d+1}(X)$, we get $s_{m-d+1}(X)\le\norm{X|_\Vsp}\le\varepsilon\,s_{m-d}(X)$. Let $v\in\Vsp$ be a unit vector, and write $v=b+u$ with $b\in\Bcal_d(X)$ and $u\perp\Bcal_d(X)$. As $X$ maps $\Bcal_d(X)$ and its orthogonal complement into orthogonal subspaces, and $u\in\Usp_{m-d}(X)$, we have $\norm{Xv}\ge\norm{Xu}\ge s_{m-d}(X)\norm u$, whence $\norm u\le\varepsilon$. Thus the orthogonal projection onto $\Bcal_d(X)^\perp$, restricted to $\Vsp$, has norm at most $\varepsilon$, and the assertion follows from \eqref{eq:gap}.
\end{proof}

\subsection{Functions of Hermitian matrices}\label{subsec:fun}
Let $X$ be a Hermitian matrix with spectrum $\mathrm{sp}(X)$ and spectral decomposition $X=\sum_{t\in\mathrm{sp}(X)}t\,P_{\ker(X-t)}$. For a function $f$ defined on $\mathrm{sp}(X)$, we put $f(X):=\sum_{t\in\mathrm{sp}(X)}f(t)\,P_{\ker(X-t)}$. For a positive semidefinite matrix $X$ and an orthogonal projection $P$ which commutes with $X$, such that the restriction of $X$ to $\ran P$ is invertible, we denote by $\log_PX$ the logarithm of this restriction, extended by $0$ on $\ran(I-P)$. Thus $\log_IX=\log X$ for invertible $X$, and $e^{\log_PX}=XP+I-P$.

For $X,Y\in M_m(\C)$, Duhamel's formula, $e^Y-e^X=\int_0^1e^{(1-s)Y}(Y-X)e^{sX}\,ds$, which follows by differentiating $s\mapsto e^{(1-s)Y}e^{sX}$, gives
\begin{equation}\label{eq:duhamel}
\norm{e^Y-e^X}\le\norm{Y-X}\,e^{\max(\norm X,\norm Y)} .
\end{equation}
For Hermitian matrices, the following lemma extends this estimate to functions which are holomorphic near the spectra. We apply it with $f=\log$, and with a function which equals $\frac12\log$ on an interval $[a,b]\subseteq(0,\infty)$ and vanishes near the origin.

\begin{lemma}\label{lem:lipschitz}
Let $K\subseteq\R$ be the union of finitely many disjoint compact intervals, some of which may be single points, and let $f$ be a holomorphic function on an open subset of $\C$ containing $K$. Then there is a constant $c_f$, depending only on $K$ and $f$, such that
\[
\norm{f(X)-f(Y)}\le c_f\,\norm{X-Y}
\]
for every $m\in\N$ and all Hermitian $X,Y\in M_m(\C)$ whose spectra lie in $K$.
\end{lemma}

\begin{proof}
Let $K=[\alpha_1,\beta_1]\cup\cdots\cup[\alpha_k,\beta_k]$ with $\beta_s<\alpha_{s+1}$, and choose $\delta>0$ such that $2\delta<\alpha_{s+1}-\beta_s$ for $1\le s<k$ and $f$ is holomorphic on a neighbourhood of the closed rectangles $\mathcal R_s:=[\alpha_s-\delta,\beta_s+\delta]\times[-\delta,\delta]$, which are mutually disjoint. Let $\gamma$ be the sum of their positively oriented boundaries. For $t\in[\alpha_s,\beta_s]$, Cauchy's integral formula on $\mathcal R_s$, and Cauchy's theorem on the other rectangles, give $f(t)=\frac1{2\pi i}\int_\gamma f(\zeta)(\zeta-t)^{-1}\,d\zeta$. Applying this to the eigenvalues of a Hermitian matrix $X$ with spectrum in $K$, we get
\[
f(X)=\frac1{2\pi i}\int_\gamma f(\zeta)\,(\zeta-X)^{-1}\,d\zeta .
\]
For $\zeta$ on $\gamma$, the distance from $\zeta$ to $K$ is at least $\delta$, so $\norm{(\zeta-X)^{-1}}\le\delta^{-1}$, as $\zeta-X$ is normal. Since $(\zeta-X)^{-1}-(\zeta-Y)^{-1}=(\zeta-X)^{-1}(X-Y)(\zeta-Y)^{-1}$, the assertion holds with $c_f:=\ell(\gamma)\max_\gamma|f|/(2\pi\delta^2)$, where $\ell(\gamma)$ is the length of $\gamma$.
\end{proof}

\subsection{Almost periodic sequences}\label{subsec:ap}
The bounded terms in our expansions of $\log s_i(A^n)$ and $\log|A^n|$ (Theorems~\ref{thm:third} and~\ref{thm:remainder}) depend on $n$ through the powers of the phases of the eigenvalues of $A$, and they are asymptotically almost periodic in the following sense (cf.\ \cite{Corduneanu68}).

\begin{definition}\label{def:ap}
Let $\mathscr X$ be a finite-dimensional normed space. A sequence $(x_n)_{n\in\N}$ in $\mathscr X$ is \emph{almost periodic} (in the sense of Bohr) if for every $\varepsilon>0$, there is $M\in\N$ such that every set of $M$ consecutive positive integers contains an integer $p$ with $\sup_{n\in\N}\norm{x_{n+p}-x_n}\le\varepsilon$. It is \emph{asymptotically almost periodic} if $x_n=x'_n+o(1)$ for an almost periodic sequence $(x'_n)_{n\in\N}$.
\end{definition}

For instance, every periodic sequence is almost periodic. Let $\T$ be the unit circle in $\C$. For $k\in\N$, we regard the torus $\T^k$ as a compact group under coordinatewise multiplication, with the metric $d(u,v):=\max_s|u_s-v_s|$, which satisfies $d(wu,wv)=d(u,v)$, and we form the powers $z^n$ of $z\in\T^k$ coordinatewise.

\begin{lemma}\label{lem:ap}
Let $\mathscr X$ be a finite-dimensional normed space, let $F\colon\T^k\to\mathscr X$ be continuous, and let $z\in\T^k$. Then the sequence $(F(z^n))_{n\in\N}$ is almost periodic.
\end{lemma}

\begin{proof}
Let $\varepsilon>0$. Since $F$ is uniformly continuous, there is $\delta>0$ such that $\norm{F(u)-F(v)}\le\varepsilon$ whenever $d(u,v)<\delta$. Let $\mathcal H$ be the closure of $\{z^j:j\in\Z\}$ in $\T^k$, a compact subgroup, and for $j\in\Z$, let $\mathcal O_j:=\{u\in\mathcal H:d(z^ju,1)<\delta\}$, an open subset of $\mathcal H$. As $\{z^j:j\in\Z\}$ is dense in $\mathcal H$, and $d(z^ju,1)=d(z^j,u^{-1})$, the sets $\mathcal O_j$ cover $\mathcal H$, and by compactness, $\mathcal H=\mathcal O_{j_1}\cup\cdots\cup\mathcal O_{j_t}$ for some $j_1<\cdots<j_t$. Let $b\in\N$. Then $z^{b-j_1}\in\mathcal O_{j_s}$ for some $s$, that is, $p:=b-j_1+j_s$ satisfies $d(z^p,1)<\delta$, and $b\le p\le b+j_t-j_1$. Hence every set of $j_t-j_1+1$ consecutive positive integers contains an integer $p$ with $d(z^p,1)<\delta$. For such $p$, we have $d(z^{n+p},z^n)=d(z^p,1)<\delta$, and hence $\norm{F(z^{n+p})-F(z^n)}\le\varepsilon$, for every $n$.
\end{proof}

Thus a sequence of the form $F(z^n)+o(1)$, with $F$ and $z$ as in Lemma~\ref{lem:ap}, is asymptotically almost periodic. We also need the following lemma, which we use to show that these bounded terms do not depend on the choice of a Jordan basis (Corollary~\ref{cor:canonical}).

\begin{lemma}\label{lem:phase-density}
Let $F\colon\T^k\to\mathscr X$ be continuous, let $z\in\T^k$, and let $\mathcal H$ be the closure of $\{z^j:j\in\Z\}$. If $F(z^n)\to0$ as $n\to\infty$, then $F=0$ on $\mathcal H$.
\end{lemma}

\begin{proof}
Let $u\in\mathcal H$, $\delta>0$ and $b\in\N$. Choose $j\in\Z$ with $d(z^j,u)<\delta/2$. By the proof of Lemma~\ref{lem:ap}, there is an integer $p\ge b+|j|$ with $d(z^p,1)<\delta/2$. Then $n:=j+p\ge b$ and $d(z^n,u)<\delta$. Hence $u$ is the limit of a sequence $z^{n_k}$ with $n_k\to\infty$, and continuity gives $F(u)=\lim_kF(z^{n_k})=0$.
\end{proof}

\section{The weight filtration and the weight operator}\label{sec:weight}

In this section, we define the weight operator $W(A)$ of a matrix $A$. To this end, we recall the weight filtration of a nilpotent operator and the $\slt$-triple attached to a Jordan basis, and we introduce a version of Gram--Schmidt orthogonalization for flags of subspaces, which relates $W(A)$ to the semisimple element of such a triple (Remark~\ref{rem:natural}).

\subsection{Weight filtrations and \texorpdfstring{$\slt$}{sl2}-triples}\label{subsec:weight}
Let $\mathcal V$ be a finite-dimensional complex vector space, and let $N$ be a nilpotent linear operator on $\mathcal V$. Recall that a Jordan basis of $N$ is a basis of the form $\{N^iv_l:1\le l\le q,\ 0\le i<p_l\}$, where $N^{p_l}v_l=0$, and the vectors $v_l,Nv_l,\ldots,N^{p_l-1}v_l$ form a \emph{Jordan chain} of length $p_l$.

\begin{definition}\label{def:weight}
Let $N$ be a nilpotent linear operator on a finite-dimensional complex vector space $\Vsp$, and let $\{N^iv_l\}$ be a Jordan basis of $N$. We assign the \emph{weight} $p_l-1-2i$ to the vector $N^iv_l$, so that the weights along a Jordan chain of length $p$ are $p-1,p-3,\ldots,1-p$. For $w\in\Z$, let $M_w(N)$ be the span of the basis vectors of weight at most $w$. We call $\{M_w(N)\}_{w\in\Z}$ the \emph{weight filtration} of $N$ (cf.\ \cite[\S1.6]{Deligne80}).
\end{definition}

The following lemma shows that $M_w(N)$ does not depend on the choice of the Jordan basis.

\begin{lemma}\label{lem:weight}
Let $N$ and $\{N^iv_l\}$ be as in Definition~\ref{def:weight}. For every $w\in\Z$, we have
\[
M_w(N)=\sum_{i\ge\max(0,-w)}\ker N^{w+i+1}\cap\ran N^i ,
\]
where the sum is finite, since $\ran N^i=0$ for large $i$. In particular, $M_w(N)$ does not depend on the choice of the Jordan basis. Moreover, the following assertions hold:
\begin{enumerate}
\item[\textup{(a)}] $M_{w-1}(N)\subseteq M_w(N)$, $M_w(N)=0$ for $w<-\dim\mathcal V$, and $M_w(N)=\mathcal V$ for $w\ge\dim\mathcal V$;
\item[\textup{(b)}] the number $m_w(N):=\dim M_w(N)-\dim M_{w-1}(N)$ equals the number of basis vectors of weight $w$, and $m_w(N)=m_{-w}(N)$;
\item[\textup{(c)}] for $w\ge0$, the number of Jordan chains of length $w+1$ equals $m_w(N)-m_{w+2}(N)$;
\item[\textup{(d)}] $M_w(SNS^{-1})=S\,M_w(N)$ for every invertible linear map $S\colon\mathcal V\to\mathcal V'$ onto another vector space $\mathcal V'$, and $M_w(N\oplus N')=M_w(N)\oplus M_w(N')$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\mathcal C_l$ be the span of the $l^{\mathrm{th}}$ chain. Each $\mathcal C_l$ is invariant under $N$, and $\mathcal V=\bigoplus_l\mathcal C_l$, whence $\ker N^a=\bigoplus_l(\ker N^a\cap\mathcal C_l)$ and $\ran N^i=\bigoplus_l N^i\mathcal C_l$. Intersections and sums of subspaces which are direct sums of subspaces of the $\mathcal C_l$ are computed summand by summand, and so is the span of the basis vectors of weight at most $w$. Hence it suffices to consider a single chain $u_i:=N^iv$, $0\le i<p$. Here $\ker N^a=\operatorname{span}\{u_i:i\ge p-a\}$ and $\ran N^i=\operatorname{span}\{u_t:t\ge i\}$, so that
\[
\ker N^{w+i+1}\cap\ran N^i=\operatorname{span}\{u_t:\ t\ge\max(i,\,p-1-w-i)\}.
\]
If $w\ge 1-p$, the minimum of $\max(i,p-1-w-i)$ over the integers $i\ge\max(0,-w)$ is $\lceil (p-1-w)/2\rceil$ when $w\le p-1$, and $0$ when $w\ge p-1$. If $w<1-p$, then $i\ge -w>p-1$ and $\ran N^i=0$. In all cases, the right-hand side of the displayed formula is the span of the $u_t$ with $t\ge(p-1-w)/2$, that is, with $p-1-2t\le w$, which is $M_w(N)$. This proves the displayed formula.

Assertion (a) is now clear, and so is the first part of (b). The weights of a chain of length $p$ are $p-1,p-3,\ldots,1-p$, which is symmetric about $0$, whence $m_w=m_{-w}$. For $w\ge0$, a chain of length $p$ contributes a vector of weight $w$ if and only if $p\ge w+1$ and $p\equiv w+1\pmod 2$, so $m_w-m_{w+2}$ counts the chains of length exactly $w+1$, which is (c). Finally, (d) follows from the displayed formula, since $\ker$ and $\ran$ of $(SNS^{-1})^a$ are the images under $S$ of those of $N^a$, and since $\ker$ and $\ran$ of powers of $N\oplus N'$ split accordingly.
\end{proof}

For $p\ge1$, let $e_1,\ldots,e_p$ be the standard basis of $\C^p$, and let $N_p:=\sum_{t=1}^{p-1}e_te_{t+1}^*$ be the nilpotent Jordan block of size $p$, with $N_pe_{t+1}=e_t$ and $N_pe_1=0$. In the Jordan basis $\{N_p^ie_p\}_{0\le i<p}$, the vector $e_t=N_p^{p-t}e_p$ has weight $2t-p-1$. Figure~\ref{fig:weights} shows the weights for the operator $N_3\oplus0$ on $\C^3\oplus\C$, which reappears in Example~\ref{ex:running} and Remark~\ref{rem:depth}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.45cm,y=1cm,>=stealth,vec/.style={circle,fill,inner sep=1.4pt}]
\foreach \w in {-2,-1,0,1,2}{\draw[gray!35] (\w,-1.45)--(\w,0.5); \node[below] at (\w,-1.45) {$\w$};}
\node[below] at (2.75,-1.45) {$w$};
\node[vec,label=above:{$e_3$}] (e3) at (2,0) {};
\node[vec,label=above:{$e_2$}] (e2) at (0,0) {};
\node[vec,label=above:{$e_1$}] (e1) at (-2,0) {};
\node[vec,label=above:{$f$}] (f) at (0,-1) {};
\draw[->,shorten >=3pt,shorten <=3pt] (e3) -- node[below]{$N$} (e2);
\draw[->,shorten >=3pt,shorten <=3pt] (e2) -- node[below]{$N$} (e1);
\draw (e1) circle (5pt); \draw (f) circle (5pt);
\draw[dashed] (-1.5,-1.45)--(-1.5,0.75) node[above]{$M_{-2}$};
\draw[dashed] (0.5,-1.45)--(0.5,0.75) node[above]{$M_0$};
\end{tikzpicture}
\caption{Weights of the Jordan basis $e_3,e_2,e_1,f$ of $N=N_3\oplus0$. Each row is a Jordan chain, and $N$ maps each vector to the one on its left, or to $0$. The subspace $M_w(N)$ is spanned by the vectors to the left of the dashed line marked $M_w$. The circled vectors span $\ker N$, which is not of the form $M_w(N)$.}\label{fig:weights}
\end{figure}

Given a Jordan basis $\{N^iv_l\}$ of $N$, we define linear operators $Z$ and $N^+$ on $\Vsp$ by
\begin{equation}\label{eq:triple}
Z\,N^iv_l:=(p_l-1-2i)\,N^iv_l,\qquad N^+N^iv_l:=i(p_l-i)\,N^{i-1}v_l\qquad(0\le i<p_l),
\end{equation}
so that $Z$ multiplies each basis vector by its weight, and $N^+v_l=0$. A computation on each Jordan chain shows that
\begin{equation}\label{eq:sl2rel}
[Z,N]=-2N,\qquad [Z,N^+]=2N^+,\qquad [N^+,N]=Z .
\end{equation}
For instance, $[N^+,N]N^iv_l=\big((i+1)(p_l-1-i)-i(p_l-i)\big)N^iv_l=(p_l-1-2i)N^iv_l$. We call $(N,Z,N^+)$ the \emph{$\slt$-triple attached to the Jordan basis} $\{N^iv_l\}$, and $Z$ its \emph{semisimple element}. In the usual notation, in which the nilpositive element $E$ and the semisimple element $H$ satisfy $[H,E]=2E$, the triple $(N,-Z,N^+)$ is an $\slt$-triple with nilpositive element $N$. By Definition~\ref{def:weight}, $M_w(N)$ is the sum of the eigenspaces of $Z$ for the eigenvalues at most $w$. For the Jordan basis $\{N_p^ie_p\}$ of $N_p$, we have $Ze_t=(2t-p-1)e_t$ and $N^+e_t=t(p-t)e_{t+1}$. More generally, we call a triple $(N,Z,N^+)$ of linear operators on $\Vsp$ satisfying \eqref{eq:sl2rel} an \emph{$\slt$-triple}, with \emph{semisimple element} $Z$.

The description of $M_w(N)$ in terms of $Z$ remains valid for every $\slt$-triple.

\begin{remark}\label{rem:sl2}
Let $(N,Z,N^+)$ be an $\slt$-triple of linear operators on $\Vsp$. Then $N$ is nilpotent, and $M_w(N)$ is the sum of the eigenspaces of $Z$ for the eigenvalues at most $w$. Indeed, by the representation theory of $\slt$ (see \cite[Chapter 3]{CollingwoodMcGovern93}), the space $\Vsp$ is the direct sum of irreducible submodules, and an irreducible submodule of dimension $p$ has a basis $v,Nv,\ldots,N^{p-1}v$ with $N^+v=0$ and $ZN^iv=(p-1-2i)N^iv$, which is a Jordan chain of $N$ whose weights are the eigenvalues of $Z$.
\end{remark}

The following identity extends \eqref{eq:2x2} to every $\slt$-triple. With $t=n$, its factor $t^Z$ produces the term of order $\log n$ in our results. For $t>0$ and a linear operator $Y$, we write $t^Y:=e^{(\log t)Y}$.

\begin{lemma}\label{lem:sl2}
Let $N$, $Z$ and $N^+$ be linear operators on a finite-dimensional real or complex vector space $\Vsp$ satisfying \eqref{eq:sl2rel}, and put $\Omega:=e^Ne^{-N^+}e^N$. Then the following assertions hold:
\begin{enumerate}
\item[\textup{(a)}] $\Omega Z\Omega^{-1}=-Z$ and $\Omega N\Omega^{-1}=-N^+$;
\item[\textup{(b)}] for every $t>0$,
\[
e^{tN}=\Omega\,e^{-N/t}\,t^{Z}\,e^{N^+/t}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Let $E:=\left(\begin{smallmatrix}0&1\\0&0\end{smallmatrix}\right)$, $F:=\left(\begin{smallmatrix}0&0\\1&0\end{smallmatrix}\right)$ and $H:=\diag(1,-1)$. By \eqref{eq:sl2rel}, the linear map $\varrho\colon\slt(\R)\to\operatorname{End}(\Vsp)$ with $\varrho(E)=N$, $\varrho(F)=N^+$ and $\varrho(H)=-Z$ is a homomorphism of Lie algebras. For $Y,U\in\slt(\R)$, we have, with $\ad Y:=[Y,\cdot\,]$, $e^{\varrho(Y)}\varrho(U)e^{-\varrho(Y)}=e^{\ad\varrho(Y)}\varrho(U)=\varrho(e^{\ad Y}U)$. Applying this three times, with $w:=e^Ee^{-F}e^E=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$, we get $\Omega\varrho(U)\Omega^{-1}=\varrho(wUw^{-1})$ for $U\in\slt(\R)$. As $wHw^{-1}=-H$ and $wEw^{-1}=-F$, this proves (a).

By \eqref{eq:sl2rel}, we have $e^{sZ}Ne^{-sZ}=e^{-2s}N$ and $e^{sZ}N^+e^{-sZ}=e^{2s}N^+$ for $s\in\R$, and in particular $t^{-Z/2}Nt^{Z/2}=tN$ and $t^{-Z/2}N^+t^{Z/2}=t^{-1}N^+$. By (a), $t^{-Z/2}\Omega=\Omega\,t^{Z/2}$. As $e^N=\Omega e^{-N}e^{N^+}$, by the definition of $\Omega$, conjugation by $t^{-Z/2}$ gives
\[
e^{tN}=t^{-Z/2}\Omega\,e^{-N}e^{N^+}t^{Z/2}=\Omega\,\big(t^{Z/2}e^{-N}t^{-Z/2}\big)\,t^{Z}\,\big(t^{-Z/2}e^{N^+}t^{Z/2}\big)=\Omega\,e^{-N/t}\,t^Z\,e^{N^+/t}. \qedhere
\]
\end{proof}

The triple attached to the Jordan basis $\{N_2^ie_2\}$ of $N_2$ is $(N_2,\diag(-1,1),N_2^*)$, and for this triple, Lemma~\ref{lem:sl2}(b) with $t=n$ reduces to the identity \eqref{eq:2x2}. We call $\Omega$ the \emph{Weyl element} of the triple. For the triple attached to a Jordan basis, the nonzero matrix entries of $\Omega$ in this basis are, up to sign, ratios of factorials.

\begin{lemma}\label{lem:weylentries}
Let $(N,Z,N^+)$ be the $\slt$-triple attached to a Jordan basis $\{N^iv_l\}$ of a nilpotent operator $N$ by \eqref{eq:triple}, and let $\Omega:=e^Ne^{-N^+}e^N$ be its Weyl element. For a Jordan chain $v,Nv,\ldots,N^{p-1}v$ of this basis, put $u_t:=N^{p-t}v$ for $1\le t\le p$. Then
\[
\Omega\,u_t=(-1)^{p-t}\,\frac{(p-t)!}{(t-1)!}\,u_{p+1-t}\qquad(1\le t\le p).
\]
\end{lemma}

\begin{proof}
The operators $N$, $N^+$ and $Z$ leave the span of the chain invariant, and so does $\Omega$. By Lemma~\ref{lem:sl2}(a), $\Omega$ maps the eigenspace of $Z$ for the eigenvalue $2t-p-1$ into that for $p+1-2t$, so $\Omega u_t=c_tu_{p+1-t}$ for some $c_t\in\C$. As $u_t=N^{p-t}u_p$ and $\Omega N=-N^+\Omega$, we get $\Omega u_t=c_p(-N^+)^{p-t}u_1$. By \eqref{eq:triple}, $N^+u_s=s(p-s)u_{s+1}$, whence $(N^+)^ku_1=\frac{k!\,(p-1)!}{(p-1-k)!}\,u_{k+1}$, and
\[
c_t=(-1)^{p-t}\,\frac{(p-t)!\,(p-1)!}{(t-1)!}\,c_p .
\]
To determine $c_p$, we apply the identity $e^N=\Omega e^{-N}e^{N^+}$ to $u_1$. As $Nu_1=0$, the left-hand side is $u_1$. On the right-hand side, $e^{N^+}u_1$ is $(p-1)!\,u_p$ plus a combination of $u_1,\ldots,u_{p-1}$, and so is $e^{-N}e^{N^+}u_1$, as $e^{-N}u_s-u_s$ is a combination of $u_1,\ldots,u_{s-1}$. Since $\Omega u_s$ is a multiple of $u_{p+1-s}$, comparing the coefficients of $u_1$ gives $(p-1)!\,c_p=1$, and the assertion follows.
\end{proof}

\subsection{Orthogonalization along a flag}\label{subsec:orth}
The next construction is a version of Gram--Schmidt orthogonalization for flags of subspaces. We use it to replace a diagonalizable operator with positive eigenvalues by a positive operator, at the cost of a factor $B\Upsilon$, where $B$ depends only on the eigenspaces, and $\Upsilon$ is close to $I$ when the ratios of consecutive eigenvalues are large.

Let $\C^m=\mathcal U_0\oplus\mathcal U_1\oplus\cdots\oplus\mathcal U_g$ be a direct sum decomposition, which need not be orthogonal, and let $Q_i$ be the idempotent with range $\mathcal U_i$ and kernel $\bigoplus_{i'\ne i}\mathcal U_{i'}$. Put $\mathcal W_i:=\mathcal U_0\oplus\cdots\oplus\mathcal U_i$ and $\mathcal W_{-1}:=0$, and let $\Pi_i$ be the orthogonal projection onto $\mathcal W_i\ominus\mathcal W_{i-1}$. For real numbers $\mu_1,\ldots,\mu_g$, we call
\[
\Big(\sum_{i=1}^g\mu_iQ_i\Big)^\natural:=\sum_{i=1}^g\mu_i\Pi_i
\]
the \emph{orthogonalization} of $\sum_i\mu_iQ_i$ with respect to the decomposition $\C^m=\mathcal U_0\oplus\cdots\oplus\mathcal U_g$. It is a Hermitian operator with the same eigenvalues as $\sum_i\mu_iQ_i$, counted with multiplicity, and both operators leave every subspace $\mathcal W_i$ invariant. The following lemma compares a diagonalizable operator $\Delta$ with positive eigenvalues on $\mathcal U_1,\ldots,\mathcal U_g$ with its orthogonalization $\Delta^\natural$.

\begin{lemma}\label{lem:orth}
Let $\C^m=\mathcal U_0\oplus\cdots\oplus\mathcal U_g$, and let $Q_i$, $\mathcal W_i$ and $\Pi_i$ be as above. Put $B:=\sum_{i=0}^gQ_i\Pi_i$. Then $B$ is invertible, with $B\ran\Pi_i=\mathcal U_i$ and $B\mathcal W_i=\mathcal W_i$ for $0\le i\le g$. Moreover, let $0<\delta_1\le\cdots\le\delta_g$, and put $\Delta:=\sum_{i\ge1}\delta_iQ_i$ and $\Delta^\natural:=\sum_{i\ge1}\delta_i\Pi_i$. Then
\[
\Delta=B\,\Upsilon\,\Delta^\natural,\qquad \Upsilon:=\Pi_0+\sum_{1\le i'\le i\le g}\frac{\delta_{i'}}{\delta_i}\,\Pi_{i'}B^{-1}\Pi_i ,
\]
and there is a constant $c_B\ge1$, depending only on the decomposition, such that $\norm\Upsilon\le c_B$, $\norm{\Upsilon^{-1}}\le c_B$ and $\norm{\Upsilon-I}\le c_B\max_{2\le i\le g}\delta_{i-1}/\delta_i$, where the maximum of the empty set is $0$.
\end{lemma}

\begin{proof}
Let $v\in\ran\Pi_i$. Then $Bv=Q_iv\in\mathcal U_i$, and as $v\in\mathcal W_i$, we have $\sum_{i'\le i}Q_{i'}v=v$, whence $Bv-v\in\mathcal W_{i-1}$. Thus $B\mathcal W_i\subseteq\mathcal W_i$, and $B$ induces the identity on $\mathcal W_i/\mathcal W_{i-1}$. Hence $B$ is invertible, $B\ran\Pi_i=\mathcal U_i$ by a dimension count, $B^{-1}\mathcal W_i=\mathcal W_i$, $\Pi_iB^{-1}\Pi_i=\Pi_i$, and $\Pi_{i'}B^{-1}\Pi_i=0$ for $i'>i$. Since $Q_iQ_{i'}=0$ for $i\ne i'$, we have $\Delta B=\sum_{i\ge1}\delta_iQ_i\Pi_i=B\Delta^\natural$, that is, $\Delta=B\Delta^\natural B^{-1}$. Moreover,
\[
\Delta^\natural B^{-1}=\sum_{1\le i'\le i}\delta_{i'}\Pi_{i'}B^{-1}\Pi_i=\Upsilon\,\Delta^\natural ,
\]
as $\Pi_0\Delta^\natural=0$, whence $\Delta=B\Upsilon\Delta^\natural$. With respect to the orthogonal decomposition given by $\Pi_0,\dots,\Pi_g$, the operator $\Upsilon$ is block upper triangular with identity diagonal blocks, and its off-diagonal blocks have norm at most $\norm{B^{-1}}\delta_{i'}/\delta_i$ with $i'<i$. Since $(\Upsilon-I)^{g+1}=0$, the assertions about $\Upsilon$ follow.
\end{proof}

For instance, let $A=e^Y$, where $Y=\sum_{i=1}^g\mu_iQ_i$, $\mathcal U_0=0$ and $\mu_1<\cdots<\mu_g$. Lemma~\ref{lem:orth}, applied with $\delta_i:=e^{n\mu_i}$, shows that $A^n=B\Upsilon_ne^{nY^\natural}$, where $\Upsilon_n$ and $\Upsilon_n^{-1}$ are uniformly bounded. By Proposition~\ref{prop:graded-log} below, $\log|A^n|=nY^\natural+O(1)$, which sharpens \cite[Theorem 3.8]{Nayak23} for such $A$.

\subsection{Growth types and the weight operator}\label{subsec:nps}
Let $A\in M_m(\C)$, and let $A=D+N$ be its Jordan--Chevalley decomposition, that is, $D$ is diagonalizable, $N$ is nilpotent, and $DN=ND$. Such a decomposition exists and is unique, and $D$ and $N$ are polynomials in $A$ (see \cite[\S4.2]{Humphreys72}). Let $0\le a_1<\cdots<a_\ell$ be the distinct moduli of the eigenvalues of $A$. For $1\le j\le\ell$, let $\Vsp_j$ be the sum of the eigenspaces of $D$ for the eigenvalues of modulus at most $a_j$, and $\Gsp_j$ the sum of those for the eigenvalues of modulus $a_j$. Let $E_j$ be the orthogonal projection onto $\Vsp_j$, and put $\Vsp_0:=0$ and $E_0:=0$. Then $\Vsp_j=\Gsp_1\oplus\cdots\oplus\Gsp_j$, and $\Gsp_j$ is the sum of the generalized eigenspaces $\ker(A-\lambda)^m$ of $A$ over the eigenvalues $\lambda$ with $|\lambda|=a_j$. Since $N$ commutes with $D$, it leaves each $\Gsp_j$ invariant, and we let $N_j\colon\Gsp_j\to\Gsp_j$ be the restriction of $N$, a nilpotent operator. Put
\[
H(A):=\sum_{j=1}^\ell a_j\,(E_j-E_{j-1}).
\]
By \cite[Theorem 3.8]{Nayak23}, the normalized power sequence of $A$ converges in norm to $H(A)$. We do not use this fact, and recover it in Corollary~\ref{cor:rate}.

Let $P_A$ be the orthogonal projection onto $(\ker A^m)^\perp$. Note that $\ker A^m=\Vsp_1$ if $a_1=0$, and $\ker A^m=0$ otherwise, that is, $I-P_A$ is $E_1$ or $0$. For $1\le j\le\ell$ and $w\in\Z$, let $\Fsp_{j,w}:=\Vsp_{j-1}\oplus M_w(N_j)$, and let $F_{j,w}$ be its orthogonal projection. By Lemma~\ref{lem:weight}(a), we have $E_{j-1}\le F_{j,w-1}\le F_{j,w}\le E_j$, with $F_{j,w}=E_{j-1}$ for $w<-m$ and $F_{j,w}=E_j$ for $w\ge m$, and $F_{j,w}=F_{j,w-1}$ unless $m_w(N_j)>0$.

A \emph{growth type} of $A$ is a pair $L=(a_j,w)$ with $a_j>0$ and $m_w(N_j)>0$. We order growth types lexicographically, write $L=(a_L,w_L)$, and put $F_L:=F_{j,w}$ and $\Fsp_L:=\Fsp_{j,w}$. List the distinct growth types as $L_1<\cdots<L_g$, put $F_{L_0}:=I-P_A$, and let
\[
\Pi_{L_i}:=F_{L_i}-F_{L_{i-1}}\qquad(1\le i\le g).
\]
By the above, $\Pi_{L_i}=F_{j,w}-F_{j,w-1}$ if $L_i=(a_j,w)$, so the projections $\Pi_L$ are mutually orthogonal, their sum is $P_A$, and the sum of those with first coordinate $a_j$ is $E_j-E_{j-1}$. Hence $H(A)=\sum_La_L\Pi_L$, and the \emph{weight operator}
\begin{equation}\label{eq:W}
W(A):=\sum_Lw_L\,\Pi_L=\sum_{j:\,a_j>0}\ \sum_{w\in\Z}w\,\big(F_{j,w}-F_{j,w-1}\big)
\end{equation}
is a Hermitian matrix commuting with $H(A)$. Both $H(A)$ and $W(A)$ commute with $P_A$, the restriction of $H(A)$ to $\ran P_A$ is invertible, and $H(A)(I-P_A)=W(A)(I-P_A)=0$. In particular, $\log_{P_A}H(A)$ is defined (Section~\ref{subsec:fun}), and it commutes with $W(A)$. The eigenvalues of $W(A)$ on $\ran(E_j-E_{j-1})$ are the weights $w$ of $N_j$, with multiplicity $m_w(N_j)$, whence $\Tr\big(W(A)(E_j-E_{j-1})\big)=\sum_w w\,m_w(N_j)=0$ for each $j$ with $a_j>0$, by Lemma~\ref{lem:weight}(b). Moreover, $W(A)=0$ if and only if $N_j=0$ for every $j$ with $a_j>0$.

In the language of Hodge theory, a semisimple operator $Y$ on a finite-dimensional vector space with an increasing filtration $\{\mathcal X_w\}_{w\in\Z}$ is said to \emph{grade}, or \emph{split}, the filtration if $\mathcal X_w=\ker(Y-w)\oplus\mathcal X_{w-1}$ for every $w\in\Z$ (cf.\ \cite{CattaniKaplanSchmid86}). For $j$ with $a_j>0$, the restriction of $W(A)$ to $\ran(E_j-E_{j-1})$ is the unique Hermitian operator grading the filtration $\{(I-E_{j-1})M_w(N_j)\}_{w\in\Z}$, whence the name \emph{weight operator}. The restriction to $\Gsp_j$ of the semisimple element $Z$ of the $\slt$-triple in Section~\ref{subsec:setup} also grades the weight filtration of $N_j$, but it is not Hermitian in general, and Remark~\ref{rem:natural} shows that $W(A)$ is obtained from $Z$ by orthogonalization.

Let $r$ be the rank of $A^m$, that is, the dimension of $\ran P_A$, and list the growth types, each repeated $m_w(N_j)$ times, in decreasing order as $(\alpha_1,w_1)\ge\cdots\ge(\alpha_r,w_r)$. For a growth type $L$ and $n\in\N$, put $\varphi_L(n):=n\log a_L+w_L\log n$, so that $e^{\varphi_L(n)}=a_L^nn^{w_L}$. Then
\begin{equation}\label{eq:Pi}
\Psi_n:=n\log_{P_A}H(A)+(\log n)\,W(A)=\sum_L\varphi_L(n)\,\Pi_L .
\end{equation}

\section{\texorpdfstring{A factorization of $A^n$}{A factorization of A\textasciicircum n}}\label{sec:normal}

In this section, we prove the factorization of $A^n$ announced in the introduction. To this end, we combine Lemma~\ref{lem:sl2}, applied to the $\slt$-triple attached to a Jordan basis of the logarithm of the unipotent part of $A$, with Lemma~\ref{lem:orth}.

\subsection{The multiplicative Jordan decomposition and an adapted Jordan basis}\label{subsec:setup}
On a first reading, the reader may assume that $A$ is invertible, in which case $\ker A^m=0$, $P_A=I$, and the summand $\ker A^m$ in the construction below is absent. We include this summand from the outset, so that the same argument applies to singular matrices.

Let $A\in M_m(\C)$, and let $a_j$, $\Vsp_j$, $\Gsp_j$, $N_j$, $\Fsp_{j,w}$, $F_{j,w}$ and $P_A$ be as in Section~\ref{subsec:nps}. Then $\C^m=\ker A^m\oplus\ran A^m$, a direct sum which need not be orthogonal. Here $\ker A^m$ is the generalized eigenspace of $A$ for the eigenvalue $0$, and $\ran A^m$ is the sum of the generalized eigenspaces $\mathcal E_\lambda:=\ker(A-\lambda)^m$, $\lambda\ne0$. Let $Q_0$ be the idempotent with range $\ker A^m$ and kernel $\ran A^m$. On each $\mathcal E_\lambda$ with $\lambda\ne0$, we put
\[
A_e:=\frac{\lambda}{|\lambda|}\,I,\qquad A_h:=|\lambda|\,I,\qquad \Nh:=\log(\lambda^{-1}A)=\sum_{k=1}^{m}\frac{(-1)^{k+1}}{k}\,(\lambda^{-1}A-I)^k ,
\]
and on $\ker A^m$ we put $A_e:=I$, $A_h:=I$ and $\Nh:=0$. We call $A_e$ and $A_h$ the \emph{elliptic} and \emph{hyperbolic parts} of $A$, and $\Nh$ the \emph{logarithm of its unipotent part}. These operators are polynomials in $A$, so they commute with $A$ and with one another, and $\Nh$ is nilpotent. As $\lambda^{-1}A-I$ is nilpotent on $\mathcal E_\lambda$, we have $\lambda^{-1}A=e^{\Nh}$ there, and as $A^n$ vanishes on $\ker A^m$ for $n\ge m$, we get
\begin{equation}\label{eq:mjd}
A^n=A_e^nA_h^n\,e^{n\Nh}\,(I-Q_0)\qquad(n\ge m).
\end{equation}
On $\mathcal E_\lambda$, the operator $\lambda^{-1}A-I=\lambda^{-1}N$ is nilpotent, and $\Nh$ is the product of $\lambda^{-1}N$ and an invertible operator commuting with it. Hence, on each $\Gsp_j$ with $a_j>0$, the powers of $\Nh$ and of $N_j$ have the same kernels and ranges, and Lemma~\ref{lem:weight} gives
\begin{equation}\label{eq:sameM}
M_w\big(\Nh|_{\Gsp_j}\big)=M_w(N_j)\qquad(w\in\Z).
\end{equation}

Since $\Nh$ leaves each $\mathcal E_\lambda$ invariant, we may fix a Jordan basis of $\Nh|_{\ran A^m}$ consisting of Jordan chains $v_l,\Nh v_l,\ldots,\Nh^{p_l-1}v_l$, $1\le l\le q$, with $v_l\in\mathcal E_{\lambda_l}$. Recall that $r$ is the rank of $A^m$, and write $\C^m=\C^{p_1}\oplus\cdots\oplus\C^{p_q}\oplus\C^{m-r}$, with standard basis vectors $e^{(l)}_1,\ldots,e^{(l)}_{p_l}$ of the summand $\C^{p_l}$. Let $S\in M_m(\C)$ be the invertible matrix with
\[
Se^{(l)}_t:=\Nh^{p_l-t}v_l\qquad(1\le l\le q,\ 1\le t\le p_l),
\]
which maps the standard basis of the last summand $\C^{m-r}$ onto a fixed basis of $\ker A^m$. Let $(\Nh,Z,\Nh^+)$ be the $\slt$-triple attached to the Jordan basis $\{\Nh^iv_l\}$ by \eqref{eq:triple}, extended by $Z:=0$ and $\Nh^+:=0$ on $\ker A^m$, and let $\Omega:=e^{\Nh}e^{-\Nh^+}e^{\Nh}$ be its Weyl element. The operators $Z$, $\Nh^+$ and $\Omega$ leave each $\mathcal E_\lambda$ and $\ker A^m$ invariant, so they commute with $A_e$ and $A_h$, which are scalar on these subspaces.

We assign the \emph{growth type} $(|\lambda_l|,\,2t-p_l-1)$ to the standard basis vector $e^{(l)}_t$ and to the vector $Se^{(l)}_t$. Its second coordinate is the eigenvalue of $Z$ associated with the eigenvector $Se^{(l)}_t$, that is, the weight of $Se^{(l)}_t$ in the Jordan basis. For a growth type $L=(a_j,w)$, let $\Zsp_L$ be the span of the vectors $Se^{(l)}_t$ with growth type $L$, that is, $\Zsp_L=\Gsp_j\cap\ker(Z-w)$, and recall that $\Fsp_L=\Fsp_{j,w}$ is the range of $F_L$. By \eqref{eq:sameM} and Definition~\ref{def:weight},
\begin{equation}\label{eq:FG}
\C^m=\ker A^m\oplus\bigoplus_L\Zsp_L,\qquad \Fsp_L=\ker A^m\oplus\bigoplus_{L'\le L}\Zsp_{L'},
\end{equation}
and $\dim\Zsp_L=m_w(N_j)$. In particular, the growth types, listed with multiplicity in decreasing order, are the pairs $(\alpha_1,w_1)\ge\cdots\ge(\alpha_r,w_r)$ of Section~\ref{subsec:nps}.

For a growth type $L$, let $i_L$ be the number of standard basis vectors $e^{(l)}_t$ whose growth type exceeds $L$, let $C_L$ be the set of pairs $(l,t)$ for which $e^{(l)}_t$ has growth type $L$, and let $r_L:=|C_L|=\dim\Zsp_L$. As distinct vectors of one Jordan chain have distinct weights, each chain contributes at most one pair to $C_L$. For the growth types $L_1<\cdots<L_g$ of Section~\ref{subsec:nps}, put $d_0:=\dim\ker A^m$ and $d_i:=\dim\Fsp_{L_i}$, whence $i_{L_i}=m-d_i$, and let $\Pi_0:=I-P_A$ and $\Pi_i:=\Pi_{L_i}$ for $1\le i\le g$, with $\Pi_{L_i}$ as in Section~\ref{subsec:nps}. Then $\Pi_0,\ldots,\Pi_g$ are mutually orthogonal projections with sum $I$, and $\Psi_n=\sum_{i\ge1}\varphi_{L_i}(n)\,\Pi_i$ by \eqref{eq:Pi}.

\begin{remark}\label{rem:natural}
The operators $\log A_h$ and $Z$ are diagonalizable with real eigenvalues, but they are not Hermitian in general. For every $\varepsilon\in\R$, \eqref{eq:FG} and \eqref{eq:Pi} show that
\[
\log_{P_A}H(A)+\varepsilon\,W(A)=\big((\log A_h+\varepsilon Z)(I-Q_0)\big)^\natural ,
\]
the orthogonalization being taken with respect to the decomposition $\C^m=\ker A^m\oplus\Zsp_{L_1}\oplus\cdots\oplus\Zsp_{L_g}$. For small $\varepsilon>0$, the eigenvalues $\log a_j+\varepsilon w$ of $\log A_h+\varepsilon Z$ on the spaces $\Zsp_{(a_j,w)}$ are ordered in the same way as the growth types, that is, the summands $\Zsp_{L_1},\ldots,\Zsp_{L_g}$ of this decomposition are listed in increasing order of these eigenvalues. Thus $\log_{P_A}H(A)$ and $W(A)$ are obtained from $\log A_h$ and $Z$ by orthogonalization along the flag of $A$-invariant subspaces $\Fsp_{j,w}$.
\end{remark}

\subsection{The factorization theorem}
For growth types $L<L'$ with first coordinates $a<a'$, we have $\varphi_{L'}(n)-\varphi_L(n)\ge n\log(a'/a)-2m\log n$, as weights lie between $-m$ and $m$, whereas for growth types $L<L'$ with equal first coordinates, $\varphi_{L'}(n)-\varphi_L(n)\ge\log n$. We fix $n_0\ge m$ such that
\begin{equation}\label{eq:gaps}
\varphi_{L_{i+1}}(n)-\varphi_{L_i}(n)\ge\log n\qquad(1\le i<g,\ n\ge n_0).
\end{equation}

\begin{theorem}\label{thm:normal}
Let $A\in M_m(\C)$, with the notation of Sections~\ref{subsec:nps} and~\ref{subsec:setup}, and let $n_0$ be as in \eqref{eq:gaps}. Let $B$ be the operator of Lemma~\ref{lem:orth} for the decomposition $\C^m=\ker A^m\oplus\Zsp_{L_1}\oplus\cdots\oplus\Zsp_{L_g}$, and put $T_n:=e^{\Nh^+/n}$. There is a constant $c\ge1$ such that, for every $n\ge n_0$,
\[
A^n=\Theta_n\,e^{\Psi_n}P_A\,T_n ,
\]
where $\Theta_n$ is an invertible matrix with $\norm{\Theta_n}\le c$, $\norm{\Theta_n^{-1}}\le c$ and $\norm{\Theta_n-A_e^n\Omega B}\le c/n$. Moreover, $\norm{T_n-I}\le c/n$, and $T_n$ leaves $\ker A^m$ and each $\Vsp_j$ invariant.
\end{theorem}

\begin{proof}
Let $n\ge n_0$. By Lemma~\ref{lem:sl2}(b), $e^{n\Nh}=\Omega e^{-\Nh/n}n^{Z}T_n$. Keeping in mind that $A_h$ commutes with $\Omega$, $\Nh$, $\Nh^+$ and $Z$, and that $Q_0$ commutes with all the operators involved, we note that \eqref{eq:mjd} gives
\[
A^n=A_e^n\,\Omega\,e^{-\Nh/n}\,\big(A_h^n\,n^Z(I-Q_0)\big)\,T_n .
\]
Let $Q_i$ be the idempotent onto $\Zsp_{L_i}$ of the decomposition $\C^m=\ker A^m\oplus\Zsp_{L_1}\oplus\cdots\oplus\Zsp_{L_g}$. As $A_h^nn^Z$ acts on $\Zsp_L$ as multiplication by $a_L^nn^{w_L}=e^{\varphi_L(n)}$, the middle factor equals $\sum_{i\ge1}e^{\varphi_{L_i}(n)}Q_i$. By \eqref{eq:gaps} and Lemma~\ref{lem:orth}, applied with $\delta_i:=e^{\varphi_{L_i}(n)}$, it equals $B\Upsilon_ne^{\Psi_n}P_A$, where $\norm{\Upsilon_n}$ and $\norm{\Upsilon_n^{-1}}$ are at most $c_B$, and $\norm{\Upsilon_n-I}\le c_B/n$. Indeed, $\sum_{i\ge1}e^{\varphi_{L_i}(n)}\Pi_i=e^{\Psi_n}P_A$, by \eqref{eq:Pi}. Put
\[
\Theta_n:=A_e^n\,\Omega\,e^{-\Nh/n}\,B\,\Upsilon_n .
\]
Since $A_e$ is diagonalizable with eigenvalues of modulus $1$, the powers $A_e^{n}$, $n\in\Z$, are uniformly bounded, and the assertions about $\Theta_n$ follow. Finally, $\Nh^+$ leaves $\ker A^m$ and each $\Gsp_j$ invariant, and hence each $\Vsp_j$, which is the sum of $\ker A^m$ and the spaces $\Gsp_{j'}$, $j'\le j$, $a_{j'}>0$.
\end{proof}

Since $A_e^n=Q_0+\sum_{\lambda\ne0}(\lambda/|\lambda|)^nQ_\lambda$, where $Q_\lambda$ is the spectral idempotent of $A$ with range $\mathcal E_\lambda$, and $\Theta_n=A_e^n\Omega B+O(1/n)$, the factor $\Theta_n$ is asymptotically almost periodic in $n$ by Lemma~\ref{lem:ap}. It is the only factor in which the phases of the eigenvalues of $A$ appear. The factors $\Theta_n$ and $T_n$ are not unique, as they may be replaced by $\Theta_nC_n^{-1}$ and $C_nT_n$ for any invertible matrices $C_n$ which commute with $\Pi_0,\ldots,\Pi_g$ and satisfy $\norm{C_n-I}=O(1/n)$. However, the factor $T_n$ cannot be omitted in general, as Remark~\ref{rem:depth} shows.

\begin{example}\label{ex:running}
Let $A:=I+(N_3\oplus0)$ on $\C^3\oplus\C$, which we also consider in Remark~\ref{rem:depth}. Let $f$ span the second summand. Here $\ker A^m=0$, $A_e=A_h=I$, and $\Nh=N_3-\frac12N_3^2$ on $\C^3$, with $\Nh f=0$. The Jordan chains $e_3,\ \Nh e_3=e_2-\frac12e_1,\ \Nh^2e_3=e_1$ and $f$ give the vectors $Se^{(1)}_3=e_3$, $Se^{(1)}_2=e_2-\frac12e_1$, $Se^{(1)}_1=e_1$ and $Se^{(2)}_1=f$, with the growth types $(1,2)$, $(1,0)$, $(1,-2)$ and $(1,0)$, respectively. In the ordered Jordan basis $(e_1,e_2-\frac12e_1,e_3,f)$, we therefore have $Z=\diag(-2,0,2,0)$.

For $L=(1,0)$, we have $i_L=1$, $C_L=\{(1,2),(2,1)\}$ and $r_L=2$. The subspaces $\Fsp_{(1,-2)}=\operatorname{span}\{e_1\}$ and $\Fsp_{(1,0)}=\operatorname{span}\{e_1,e_2,f\}$ are the same as for the Jordan basis of $N_3\oplus0$, in accordance with \eqref{eq:sameM}, and $W(A)=\diag(-2,0,2)\oplus0$. Theorem~\ref{thm:normal} reads $A^n=\Omega e^{-\Nh/n}B\Upsilon_n\,n^{W(A)}\,T_n$, and by Corollary~\ref{cor:singular}, the singular values of $A^n$ are of the orders $n^2$, $1$, $1$ and $n^{-2}$.
\end{example}

\section{\texorpdfstring{The terms of order $n$ and $\log n$ in the expansions of $\log s_i(A^n)$ and $\log|A^n|$}{The terms of order n and log n in the expansions of log s\_i(A\textasciicircum n) and log|A\textasciicircum n|}}\label{sec:second}

In this section, we determine the terms of order $n$ and $\log n$ in the expansions of $\log s_i(A^n)$ and $\log|A^n|$ (Corollary~\ref{cor:singular} and Theorem~\ref{thm:second}), and prove Corollary~\ref{cor:rate}. In view of Theorem~\ref{thm:normal}, it remains to understand products of the form $G\Delta C$, where $\Delta$ is a positive semidefinite matrix whose distinct positive eigenvalues are separated by large ratios, and $G$ and $C$ are invertible.

\subsection{\texorpdfstring{Singular values and singular subspaces of $G\Delta C$}{Singular values and singular subspaces of G Delta C}}
\begin{lemma}\label{lem:graded}
Let $\Pi_0,\ldots,\Pi_g$ be mutually orthogonal projections with sum $I$, where $\Pi_0$ may be $0$, let $\varphi_1<\cdots<\varphi_g$ be real numbers, put $\varphi_0:=-\infty$ and $\Delta:=\sum_{i\ge1}e^{\varphi_i}\Pi_i$, and let $X:=G\Delta C$ with $G,C\in M_m(\C)$ invertible. Put
\[
c_+:=\norm G\norm C,\qquad c_-:=\norm{G^{-1}}\norm{C^{-1}},\qquad \kappa:=c_+c_-=\kappa(G)\kappa(C),
\]
and let $d_i:=\operatorname{rank}(\Pi_0+\cdots+\Pi_i)$ and $\Phi_i:=C^{-1}\ran(\Pi_0+\cdots+\Pi_i)$ for $0\le i\le g$. Then the following assertions hold:
\begin{enumerate}
\item[\textup{(a)}] $c_-^{-1}e^{\varphi_i}\le s_t(X)\le c_+e^{\varphi_i}$ for $1\le i\le g$ and $m-d_i<t\le m-d_{i-1}$, and $s_t(X)=0$ for $t>m-d_0$;
\item[\textup{(b)}] if $0\le i<g$ and $\varepsilon_i:=\kappa\,e^{\varphi_i-\varphi_{i+1}}<1$, then the trailing right singular subspace $\Bcal_{d_i}(X)$ is defined, and its orthogonal projection lies at distance at most $\varepsilon_i$ from that onto $\Phi_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
The singular values of $\Delta$ are the numbers $e^{\varphi_i}$, with multiplicity $\operatorname{rank}\Pi_i$, together with $d_0$ zeros. Thus \eqref{eq:svineq} gives $s_t(X)\le c_+s_t(\Delta)$ and $s_t(\Delta)\le c_-s_t(X)$, which proves (a). For (b), let $v\in\Phi_i$. Then $Cv\in\ran(\Pi_0+\cdots+\Pi_i)$, whence $\norm{Xv}\le c_+e^{\varphi_i}\norm v$, whereas $s_{m-d_i}(X)\ge c_-^{-1}e^{\varphi_{i+1}}$ by (a). The ratio of these bounds is $\varepsilon_i=\kappa e^{\varphi_i-\varphi_{i+1}}$. As $\dim\Phi_i=d_i$, Lemma~\ref{lem:bottom} gives the assertion.
\end{proof}

\begin{proposition}\label{prop:graded-log}
Let $\Pi_0,\ldots,\Pi_g$ be mutually orthogonal projections with sum $I$, put $P:=I-\Pi_0$ and $d_i:=\operatorname{rank}(\Pi_0+\cdots+\Pi_i)$, and let $n_0\in\N$. For $n\ge n_0$, let $X_n:=G_n\Delta_nC_n$, where $\Delta_n:=\sum_{i\ge1}e^{\varphi_i(n)}\Pi_i$ with real numbers $\varphi_i(n)$, and $G_n,C_n\in M_m(\C)$ are invertible. Suppose that $\norm{G_n}$ and $\norm{G_n^{-1}}$ are bounded, $\norm{C_n-I}=O(1/n)$, $C_n\ran\Pi_0=\ran\Pi_0$, $\varphi_i(n)=O(n)$, and $\varphi_{i+1}(n)-\varphi_i(n)\ge\log n-c$ for $1\le i<g$ and some constant $c$. Then $\ker X_n=\ran\Pi_0$, and for large $n$, the trailing right singular subspaces $\Bcal_{d_i}(X_n)$ are defined. Let $\Pi_i(n)$ be the difference of the orthogonal projections onto $\Bcal_{d_i}(X_n)$ and $\Bcal_{d_{i-1}}(X_n)$. Then $\norm{\Pi_i(n)-\Pi_i}=O(1/n)$ and
\[
\log_P|X_n|=\sum_{i=1}^g\varphi_i(n)\,\Pi_i(n)+O(1)
=\sum_{i=1}^g\varphi_i(n)\,\Pi_i+O(1).
\]
\end{proposition}

\begin{proof}
By the hypotheses on $G_n$ and $C_n$, the constants $c_+$, $c_-$ and $\kappa$ of Lemma~\ref{lem:graded}, for $G=G_n$ and $C=C_n$, are uniformly bounded for large $n$. As $C_n\ran\Pi_0=\ran\Pi_0$, we have $\ker X_n=\ran\Pi_0$, whence $|X_n|$ commutes with $P$ and is invertible on $\ran P$, and $\Bcal_{d_0}(X_n)=\ran\Pi_0$. For $1\le i<g$ and large $n$, Lemma~\ref{lem:graded}(b) shows that $\Bcal_{d_i}(X_n)$ is defined, and that its orthogonal projection lies at distance $O(1/n)$ from that onto $\Phi_i=C_n^{-1}\ran(\Pi_0+\cdots+\Pi_i)$, and hence, by \eqref{eq:moving}, from $\Pi_0+\cdots+\Pi_i$. The projections $\Pi_i(n)$ therefore satisfy $\norm{\Pi_i(n)-\Pi_i}=O(1/n)$. By Lemma~\ref{lem:graded}(a), the singular values $s_t(X_n)$ with $m-d_i<t\le m-d_{i-1}$ satisfy $\log s_t(X_n)=\varphi_i(n)+O(1)$, and the corresponding right singular vectors span $\ran\Pi_i(n)$. Hence
\[
\log_P|X_n|=\sum_{i=1}^g\varphi_i(n)\,\Pi_i(n)+O(1),
\]
and as $\varphi_i(n)=O(n)$, the assertion follows.
\end{proof}

\subsection{\texorpdfstring{Singular values and singular subspaces of $A^n$}{Singular values and singular subspaces of A\textasciicircum n}}

\begin{corollary}[{\cite[Theorem 2.3]{GohbergKaashoekKos96}}]\label{cor:singular}
Let $A\in M_m(\C)$, with the notation of Section~\ref{subsec:nps}, and let $r$ be the rank of $A^m$. List the pairs $(a_j,w)$, with $a_j>0$, each repeated $m_w(N_j)$ times, in decreasing lexicographic order as $(\alpha_1,w_1)\ge\cdots\ge(\alpha_r,w_r)$. Then $s_i(A^n)=0$ for $i>r$ and $n\ge m$, and
\[
\log s_i(A^n)=n\log\alpha_i+w_i\log n+O(1)\qquad(1\le i\le r).
\]
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:normal}, $A^n=\Theta_n(e^{\Psi_n}P_A)T_n$ for $n\ge n_0$. By \eqref{eq:Pi} and Lemma~\ref{lem:graded}(a), $s_t(A^n)$ is bounded above and below by positive multiples of $e^{\varphi_{L_i}(n)}$ for $m-d_i<t\le m-d_{i-1}$, and vanishes for $t>m-d_0=r$. As noted in Section~\ref{subsec:setup}, the indices $t$ with $m-d_i<t\le m-d_{i-1}$ are those with $(\alpha_t,w_t)=L_i$. Since $A^n$ has rank $r$ for $n\ge m$, and rank at least $r$ for every $n$, the finitely many $n<n_0$ do not affect the assertion.
\end{proof}

\begin{lemma}\label{lem:flags}
Let $A\in M_m(\C)$, with the notation of Sections~\ref{subsec:nps} and~\ref{subsec:setup}, and let $L=L_i=(a_j,w)$ be a growth type. Then the following assertions hold:
\begin{enumerate}
\item[\textup{(a)}] for large $n$, the trailing right singular subspace $\Bcal_{d_i}(A^n)$ is defined, and its orthogonal projection lies at distance $O(1/n)$ from $F_L$;
\item[\textup{(b)}] if $w$ is the largest weight of $N_j$ and $a_j<a_\ell$, so that $\Fsp_L=\Vsp_j$, then this distance is $O\big(n^{2m}(a_j/a_{j+1})^n\big)$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $i=g$, then $\Fsp_L=\C^m=\Bcal_m(A^n)$, and there is nothing to prove. Otherwise, we apply Lemma~\ref{lem:graded} to $A^n=\Theta_n(e^{\Psi_n}P_A)T_n$, $n\ge n_0$, with the projections $\Pi_0,\ldots,\Pi_g$ of Section~\ref{subsec:setup} and $\varphi_{i'}:=\varphi_{L_{i'}}(n)$. Here $\kappa$ is bounded, and $\Phi_i=T_n^{-1}\Fsp_L$. In (a), $\varepsilon_i=O(1/n)$ by \eqref{eq:gaps}, and the assertion follows from \eqref{eq:moving}, as $\norm{T_n-I}=O(1/n)$. In (b), $L_{i+1}$ is the smallest growth type with first coordinate $a_{j+1}$, and $\varphi_{L_{i+1}}(n)-\varphi_{L_i}(n)\ge n\log(a_{j+1}/a_j)-2m\log n$, whence $\varepsilon_i=O\big(n^{2m}(a_j/a_{j+1})^n\big)$. Moreover, $\Phi_i=T_n^{-1}\Vsp_j=\Vsp_j$ by Theorem~\ref{thm:normal}, and the assertion follows.
\end{proof}

The following lemma compares the projections $\Pi_i(n)$ with $\Pi_i$. In assertion (b), the coefficients $\varphi_{L_i}(n)$ grow linearly in $n$, but the terms of order $n$ cancel up to an exponentially small error, and the weighted sum is only $O(\log n/n)$.

\begin{lemma}\label{lem:moving-flag}
Let $A\in M_m(\C)$, with the notation of Sections~\ref{subsec:nps} and~\ref{subsec:setup}. For large $n$, let $\Pi_i(n)$ be the projections of Proposition~\ref{prop:graded-log} for $X_n=A^n$. Then the following assertions hold:
\begin{enumerate}
\item[\textup{(a)}] $\norm{\Pi_i(n)-\Pi_i}=O(1/n)$ for $1\le i\le g$;
\item[\textup{(b)}] $\displaystyle\sum_{i=1}^g\varphi_{L_i}(n)\bigl(\Pi_i(n)-\Pi_i\bigr)=O\Bigl(\frac{\log n}{n}\Bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Assertion (a) is contained in Proposition~\ref{prop:graded-log}. For (b), we group the terms according to the first coordinate $a_{L_i}$ of $L_i$ to obtain
\[
n\sum_{j:\,a_j>0}\log a_j\,\bigl(\Pi^{(j)}(n)-(E_j-E_{j-1})\bigr)
+\log n\sum_{i=1}^gw_{L_i}\bigl(\Pi_i(n)-\Pi_i\bigr),
\]
where $\Pi^{(j)}(n):=\sum_{i:\,a_{L_i}=a_j}\Pi_i(n)$. The second sum is $O(\log n/n)$ by (a). For the first, note that $\Pi^{(j)}(n)$ is the difference of the orthogonal projections onto the trailing right singular subspaces of $A^n$ of dimensions $\dim\Vsp_j$ and $\dim\Vsp_{j-1}$. Each is either $\ran(I-P_A)$, $\C^m$, or a trailing right singular subspace covered by Lemma~\ref{lem:flags}(b). Hence the first sum has norm $O(n^{2m+1}\delta^n)$, where $\delta<1$ is the largest ratio $a_j/a_{j+1}$ with $0<a_j<a_\ell$. If there is no such ratio, the first sum vanishes.
\end{proof}

\subsection{\texorpdfstring{The expansion of $\log|A^n|$}{The expansion of log|A\textasciicircum n|}}

\begin{theorem}\label{thm:second}
Let $A\in M_m(\C)$, with $P_A$, $H(A)$ and $W(A)$ as in Section~\ref{subsec:nps}, and let $n\ge m$. Then $\ker|A^n|=\ker A^m$, so that $|A^n|$ commutes with $P_A$ and is invertible on $\ran P_A$. Moreover,
\[
\log_{P_A}|A^n|=n\log_{P_A}H(A)+(\log n)\,W(A)+R_n,\qquad\sup_{n\ge m}\norm{R_n}<\infty .
\]
In particular, $\big(\log_{P_A}|A^n|-n\log_{P_A}H(A)\big)/\log n\to W(A)$ in norm. If $A$ is invertible, then $P_A=I$, and the assertion holds with $\log$ in place of $\log_{P_A}$ for all $n\in\N$.
\end{theorem}
\begin{proof}
For $n\ge m$, we have $\ker|A^n|=\ker A^n=\ker A^m$. By Theorem~\ref{thm:normal}, $A^n=\Theta_n(e^{\Psi_n}P_A)T_n$ for $n\ge n_0$, where $T_n$ leaves $\ker A^m=\ran(I-P_A)$ invariant. In view of \eqref{eq:Pi}, \eqref{eq:gaps} and the uniform bounds for $\Theta_n$ and $\Theta_n^{-1}$, Proposition~\ref{prop:graded-log} applies with $\Pi_0=I-P_A$ and $\varphi_i(n)=\varphi_{L_i}(n)$, and gives $\log_{P_A}|A^n|=\sum_i\varphi_{L_i}(n)\Pi_i+O(1)=\Psi_n+O(1)$. Thus $R_n$ is bounded for $n\ge n_0$, and hence for $n\ge m$. If $A$ is invertible, then $R_n$ is also defined for the finitely many $n<m$.
\end{proof}

\begin{corollary}\label{cor:rate}
Let $A\in M_m(\C)$, with the notation of Section~\ref{subsec:nps}. Then
\[
|A^n|^{1/n}=H(A)+\frac{\log n}{n}\,H(A)W(A)+O\Big(\frac1n\Big).
\]
Consequently, $\norm{|A^n|^{1/n}-H(A)}=O(1/n)$ if $N_j=0$ for every $j$ with $a_j>0$. Otherwise, $H(A)W(A)\ne0$, and
\[
\norm{|A^n|^{1/n}-H(A)}=\frac{\log n}{n}\,\norm{H(A)W(A)}+O\Big(\frac1n\Big).
\]
\end{corollary}

\begin{proof}
Let $n\ge m$, and put $X:=\log_{P_A}H(A)+\frac{\log n}{n}W(A)$ and $Y:=\frac1n\log_{P_A}|A^n|=X+\frac1nR_n$, by Theorem~\ref{thm:second}. Since $X$ and $Y$ are uniformly bounded in $n$, \eqref{eq:duhamel} gives $\norm{e^Y-e^X}=O(1/n)$. Here $e^Y=|A^n|^{1/n}+I-P_A$, and since $H(A)$ and $W(A)$ commute and $W(A)(I-P_A)=0$,
\[
e^X=\big(H(A)+I-P_A\big)e^{\frac{\log n}{n}W(A)}=H(A)+I-P_A+\frac{\log n}{n}H(A)W(A)+O\Big(\frac{(\log n)^2}{n^2}\Big).
\]
This proves the first assertion. The remaining assertions follow from the description of $W(A)$ in Section~\ref{subsec:nps}, since $H(A)$ is injective on the range of $W(A)$, which lies in $\ran P_A$.
\end{proof}

\begin{remark}\label{rem:weyl}
For every $A\in M_m(\C)$, the eigenvalues of $|A^n|^{1/n}$ and $H(A)$, in decreasing order, are the numbers $s_i(A^n)^{1/n}$ and $|\lambda_i(A)|$, respectively, and the eigenvalues of $H(A)W(A)$ are the numbers $\alpha_iw_i$, $1\le i\le r$, together with zeros. By Weyl's perturbation theorem (see \cite[\S III.2]{Bhatia97}) and \eqref{eq:yamamoto-rate}, we have
\[
\norm{|A^n|^{1/n}-H(A)}\ge\max_{1\le i\le m}\big|s_i(A^n)^{1/n}-|\lambda_i(A)|\big|=\frac{\log n}{n}\,\norm{H(A)W(A)}+O\Big(\frac1n\Big)
\]
for $n\ge m$. Thus the lower bound in Corollary~\ref{cor:rate} already follows from Corollary~\ref{cor:singular}, whereas the upper bound depends on the location of the singular subspaces of $A^n$, which is determined in Proposition~\ref{prop:graded-log} by means of Lemma~\ref{lem:graded}(b).
\end{remark}

\begin{remark}\label{rem:depth}
The growth of $\norm{A^nx}$ for an individual vector $x$ is governed by a different filtration. Let $j$ be an index with $a_j>0$. If $x=y+z$ with $y\in\Vsp_{j-1}$ and $0\ne z\in\Gsp_j$, then an elementary computation with the Jordan form shows that $\norm{A^nx}$ is bounded above and below by positive multiples of $a_j^n n^{s}$, where $s$ is the least integer with $N_j^{s+1}z=0$. Consequently, the vectors $x$ with $\norm{A^nx}=O(a_j^nn^s)$ form the subspace $\Vsp_{j-1}\oplus\ker N_j^{s+1}$. By the proof of Lemma~\ref{lem:weight}, $\ker N_j^{s+1}$ is spanned by the vectors $N^iv$ of the Jordan chains with $i\ge p-s-1$, where $p$ is the length of the chain, that is, by vectors of weights at most $2s+1-p$. Hence, if all Jordan chains of $N_j$ have the same length $p$, then $\ker N_j^{s+1}=M_{2s+1-p}(N_j)$ for $s\ge0$, and the families of subspaces $\{\ker N_j^s\}_{s\ge0}$ and $\{M_w(N_j)\}_{w\in\Z}$ coincide. Otherwise, let $p$ be the largest length of a Jordan chain of $N_j$. The subspace $M_{1-p}(N_j)$ is spanned by the eigenvectors of $N_j$ in the chains of length $p$, so it is nonzero, but it does not contain the eigenvectors in the shorter chains, and hence it is not of the form $\ker N_j^s$, $s\ge0$. Every subspace $\ker N_j^s$ may nevertheless be of the form $M_w(N_j)$, as for $N_2\oplus0$ on $\C^2\oplus\C$, whose weight filtration consists of the subspaces $0$, $\C e_1$, $\ker(N_2\oplus0)$ and $\C^2\oplus\C$. By contrast, $\ker(N_3\oplus0)$ is not of the form $M_w(N_3\oplus0)$ (see Figure~\ref{fig:weights}). For instance, for the matrix $A=I+(N_3\oplus 0)$ of Example~\ref{ex:running}, we have $\norm{A^ne_1}=\norm{A^nf}=1$ for all $n$, whereas, by Theorem~\ref{thm:second}, $\ip{\log|A^n|\,e_1}{e_1}=-2\log n+O(1)$ and $\ip{\log|A^n|\,f}{f}=O(1)$. Thus $\norm{A^ne_1}$ and $\norm{A^nf}$ behave in the same way, but $e_1$ and $f$ are distinguished by the quadratic form of $\log|A^n|$, through their weights $-2$ and $0$.

Theorem~\ref{thm:normal} explains this discrepancy. As the matrices $\Theta_n$ and their inverses are uniformly bounded, $\norm{A^nx}$ is bounded above and below by positive multiples of $\norm{e^{\Psi_n}P_AT_nx}$, whereas the weight filtration governs $\norm{A^nT_n^{-1}x}$, and hence $\norm{e^{\Psi_n}P_Ax}$. Thus the two filtrations differ because of the factor $T_n=e^{\Nh^+/n}$, which differs from $I$ by $O(1/n)$ and raises weights. The components of higher weight added to $x$ by $T_n$ are amplified by a power of $n$ under $e^{\Psi_n}$. In \eqref{eq:2x2}, for instance, the last factor maps $e_1$ to $e_1+n^{-1}e_2$, and the diagonal factor maps this vector to $n^{-1}e_1+e_2$, which keeps $\norm{A^ne_1}$ from decaying, although $e_1$ has weight $-1$.
\end{remark}

\begin{remark}\label{rem:scale}
The rate $\log n/n$ comes from taking the $n^{\mathrm{th}}$ root of a polynomial factor. Indeed, if $x_n=C\rho^nn^w(1+O(1/n))$ with $C,\rho>0$, then $x_n^{1/n}=\rho\big(1+w\frac{\log n}{n}+O(\frac1n)\big)$. For the powers of a matrix, the polynomial factors come from the poles of the generating function $\sum_{n\ge0}A^nz^n=(I-zA)^{-1}$. For a Jordan block, $\big(I-z(\lambda I_p+N_p)\big)^{-1}=\sum_{t=0}^{p-1}z^tN_p^t/(1-\lambda z)^{t+1}$, so the entries on the $t^{\mathrm{th}}$ superdiagonal have a pole of order $t+1$ at $z=1/\lambda$, and their coefficients $\binom nt\lambda^{n-t}$ grow like $\lambda^nn^t/(\lambda^tt!)$, as in the singularity analysis of generating functions (see \cite{FlajoletOdlyzko90}). In particular, the largest weight of $N_j$ is one less than the largest order of a pole of $(I-zA)^{-1}$ on the circle $|z|=1/a_j$.
\end{remark}

\section{\texorpdfstring{The bounded terms in the expansions of $\log s_i(A^n)$ and $\log|A^n|$}{The bounded terms in the expansions of log s\_i(A\textasciicircum n) and log|A\textasciicircum n|}}\label{sec:bounded}

In this section, we identify the bounded terms in the expansions of $\log s_i(A^n)$ in Corollary~\ref{cor:singular} and of $\log|A^n|$ in Theorem~\ref{thm:second}. By Theorem~\ref{thm:normal}, it suffices to study a product $G\Delta C$ as in Lemma~\ref{lem:graded}, and a Schur complement computation expresses these terms through the matrices $\Gamma_L(n)$ of rank $r_L$ defined in Section~\ref{subsec:gamma}. Stewart \cite{Stewart84} derived asymptotic expressions for the singular value decomposition of a matrix in which a block of columns is multiplied by a small parameter. Lemma~\ref{lem:schur} below treats products $G\Delta C$ in which $\Delta$ has several distinct eigenvalues with large ratios, and it also gives the logarithm of $|G\Delta C|$ on the corresponding singular subspaces.

\subsection{A Schur complement reduction}
In the setting of Lemma~\ref{lem:graded}, fix $1\le i\le g$, put $r_i:=\operatorname{rank}\Pi_i$, $\Pi_>:=\Pi_{i+1}+\cdots+\Pi_g$, $\varphi_{g+1}:=+\infty$ and $c_0:=\max\{c_+,c_-,1\}$, and define
\[
\rho:=\max\big(e^{\varphi_{i-1}-\varphi_i},\,e^{\varphi_i-\varphi_{i+1}}\big),
\]
with $e^{-\infty}:=0$. Let $P$ and $P'$ be the orthogonal projections onto $(G\ran\Pi_>)^\perp$ and $(C^*\ran\Pi_>)^\perp=\Phi_i$, respectively, and put $\Gamma:=PG\Pi_iCP'$. Decompose the domain as $\ran(I-P')\oplus\ran P'$ and the codomain as $\ran(I-P)\oplus\ran P$, and write $X=(X_{ab})_{a,b=1,2}$ accordingly. The first summands have dimension $m-d_i$, and they are absent if $i=g$.

The following lemma splits off the singular values of $X$ of order at least $e^{\varphi_{i+1}}$, and identifies the remaining Schur complement with $e^{\varphi_i}\Gamma$, up to an error of order $\rho\,e^{\varphi_i}$.

\begin{lemma}[Schur complement reduction]\label{lem:schur-reduction}
There are constants $c_1,c_2,c_3,c_4$, depending only on $c_0$ and $m$, such that if $\rho$ is sufficiently small, then $X_{11}$ is invertible,
\begin{equation}\label{eq:blockLU}
X=U_1\begin{pmatrix}X_{11}&0\\0&\Xi\end{pmatrix}U_2,\qquad
U_1:=\begin{pmatrix}I&0\\X_{21}X_{11}^{-1}&I\end{pmatrix},\quad
U_2:=\begin{pmatrix}I&X_{11}^{-1}X_{12}\\0&I\end{pmatrix},
\end{equation}
where $\Xi:=X_{22}-X_{21}X_{11}^{-1}X_{12}$. Moreover,
\[
\norm{X_{11}^{-1}}\le c_1e^{-\varphi_{i+1}},\qquad
\norm{U_1-I}+\norm{U_2-I}\le c_2\rho,
\]
and
\[
\Xi=e^{\varphi_i}(\Gamma+E'),\qquad \norm{E'}\le c_4\rho,
\qquad \norm\Xi\le c_3e^{\varphi_i}<s_{m-d_i}(X_{11}).
\]
The required smallness of $\rho$ depends only on $c_0$ and $m$.
\end{lemma}

\begin{proof}
Since $CP'$ maps into $\ran(I-\Pi_>)$, on which $\Delta\le e^{\varphi_i}$, and $PG\Pi_>=0$, the blocks $X_{12}$, $X_{21}$ and $X_{22}$ have norm at most $c_+e^{\varphi_i}$, and
\[
X_{22}=e^{\varphi_i}\Gamma+E,\qquad \norm E\le c_+e^{\varphi_{i-1}}.
\]
For $v=C^*u$ with $u\in\ran\Pi_>$, we have
\[
\norm{\Pi_>Cv}\,\norm u\ge\ip{CC^*u}{u}\ge\norm{C^{-1}}^{-2}\norm u^2,
\qquad \norm v\le\norm C\norm u.
\]
As $(I-P)G\Pi_>=G\Pi_>$, this gives
\[
\norm{X_{11}v}\ge\Bigl(\frac{e^{\varphi_{i+1}}}{\norm{G^{-1}}\norm{C^{-1}}^2\norm C}-c_+e^{\varphi_i}\Bigr)\norm v.
\]
Moreover, $\norm{G^{-1}}\norm{C^{-1}}^2\norm C=c_-\kappa(C)\le c_-\kappa$. Thus, for $\rho$ sufficiently small depending on $c_0$, $X_{11}$ is invertible and $\norm{X_{11}^{-1}}\le c_1e^{-\varphi_{i+1}}$. The block factorization is \eqref{eq:blockLU}, and the preceding bounds give $\norm{U_1-I}+\norm{U_2-I}\le c_2\rho$. They also give $\norm\Xi\le c_3e^{\varphi_i}<s_{m-d_i}(X_{11})$ after shrinking $\rho$ if necessary. Finally, $\Xi=e^{\varphi_i}(\Gamma+E')$ with $\norm{E'}\le c_4\rho$, because the error in $X_{22}$ is $O(e^{\varphi_{i-1}})$ and the Schur correction $X_{21}X_{11}^{-1}X_{12}$ is $O(\rho e^{\varphi_i})$.
\end{proof}

The singular values of $X$ of order $e^{\varphi_i}$, and the logarithm of $|X|$ on the span of the corresponding right singular vectors, can now be obtained by perturbation.

\begin{lemma}\label{lem:schur}
With the above notation, the following assertions hold:
\begin{enumerate}
\item[\textup{(a)}] there is a constant $c$, depending only on $c_0$ and $m$, such that if $\rho\le1/c$, then
\[
\big|s_{m-d_i+k}(X)-e^{\varphi_i}s_k(\Gamma)\big|\le c\rho e^{\varphi_i}\qquad(1\le k\le r_i);
\]
\item[\textup{(b)}] if $s_{r_i}(\Gamma)\ge\gamma_0>0$, then there is a constant $c'$, depending only on $c_0$, $m$ and $\gamma_0$, such that if $\rho\le1/c'$, then the span $\Ysp$ of the right singular vectors of $X$ belonging to $s_{m-d_i+1}(X),\ldots,s_{m-d_{i-1}}(X)$ is defined, and
\[
\norm{\log_{P_\Ysp}|X|-\varphi_iP_\Ysp-\eta(\Gamma^*\Gamma)}\le c'\rho,
\]
where $P_\Ysp$ is the orthogonal projection onto $\Ysp$, $\eta(0):=0$ and $\eta(t):=\frac12\log t$ for $t>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \eqref{eq:svineq} and Lemma~\ref{lem:schur-reduction}, $s_t(X)=s_t(X_{11}\oplus \Xi)(1+O(\rho))$. Since $\norm\Xi<s_{m-d_i}(X_{11})$, we have $s_{m-d_i+k}(X_{11}\oplus \Xi)=s_k(\Xi)$. The assertion follows from $\Xi=e^{\varphi_i}(\Gamma+E')$ and \eqref{eq:svop}.

(b) Note that $\log_{P_\Ysp}|X|$ is defined, as $|X|$ commutes with $P_\Ysp$ and is invertible on $\Ysp$. In this proof, $c$ denotes a constant that depends only on $c_0$, $m$ and $\gamma_0$ and may change from line to line, and we assume that $\rho$ is sufficiently small. As $\operatorname{rank}\Gamma\le r_i$ and $s_{r_i}(\Gamma)\ge\gamma_0$, the matrix $\Gamma$ has rank $r_i$, and $\ran\Gamma^*\subseteq\ran P'$. By \eqref{eq:svop}, $s_{r_i}(\Xi)\ge e^{\varphi_i}(\gamma_0-c_4\rho)$ and $s_{r_i+1}(\Xi)\le c_4\rho\, e^{\varphi_i}$, so the span $\Ysp_\Xi\subseteq\ran P'$ of the right singular vectors of $\Xi$ belonging to its $r_i$ largest singular values is defined. Applying Lemma~\ref{lem:bottom} to $\Xi$ and to the subspace $\ker\Gamma\cap\ran P'$, on which $\norm{\Xi|_{\ker\Gamma}}\le c_4\rho\, e^{\varphi_i}$, we see that the orthogonal projections onto $\Ysp_\Xi$ and $\ran\Gamma^*$ lie at distance at most $c\rho$.

Put $\mathcal W:=U_2^{-1}\Ysp_\Xi$, $\mathcal W':=U_2^{-1}\ran P'$ and $\mathcal W'':=U_2^{-1}(\ran P'\ominus\Ysp_\Xi)$. As $U_1$ acts as the identity on $\ran P$, \eqref{eq:blockLU} shows that $Xw=\Xi U_2w\in\ran P$ for $w\in\mathcal W'$. In particular, $\norm{X|_{\mathcal W'}}\le ce^{\varphi_i}$ and $\norm{X|_{\mathcal W''}}\le c\rho\,e^{\varphi_i}$. By Lemma~\ref{lem:graded}(a), $s_{m-d_i}(X)\ge c_-^{-1}e^{\varphi_{i+1}}$ and $s_{m-d_{i-1}}(X)\ge c_-^{-1}e^{\varphi_i}$, so Lemma~\ref{lem:bottom} shows that the trailing right singular subspaces $\Bcal_{d_i}(X)$ and $\Bcal_{d_{i-1}}(X)$ are defined, and that their orthogonal projections lie within $c\rho$ of those onto $\mathcal W'$ and $\mathcal W''$, respectively. As $\Bcal_{d_{i-1}}(X)\subseteq\Bcal_{d_i}(X)$ and $\Ysp=\Bcal_{d_i}(X)\ominus\Bcal_{d_{i-1}}(X)$, we have $P_\Ysp=P_{\Bcal_{d_i}(X)}-P_{\Bcal_{d_{i-1}}(X)}$, and similarly $P_{\Ysp_\Xi}=P'-P_{\ran P'\ominus\Ysp_\Xi}$. Since $(U_2-I)^2=0$, we have $U_2^{-1}=2I-U_2$, so $\norm{U_2^{-1}-I}\le c\rho$, and \eqref{eq:moving}, applied with $T:=U_2^{-1}$, shows that the orthogonal projections onto $\mathcal W'$, $\mathcal W''$ and $\mathcal W$ lie within $c\rho$ of $P'$, $P_{\ran P'\ominus\Ysp_\Xi}$ and $P_{\Ysp_\Xi}$, respectively. Hence
\[
\norm{P_\Ysp-P_{\Ysp_\Xi}}\le\norm{P_{\Bcal_{d_i}(X)}-P_{\mathcal W'}}+\norm{P_{\mathcal W'}-P'}+\norm{P_{\Bcal_{d_{i-1}}(X)}-P_{\mathcal W''}}+\norm{P_{\mathcal W''}-P_{\ran P'\ominus\Ysp_\Xi}}\le c\rho ,
\]
and together with the estimate for $\Ysp_\Xi$ and $\ran\Gamma^*$ above, the orthogonal projections onto $\Ysp$, $\mathcal W$, $\Ysp_\Xi$ and $\ran\Gamma^*$ lie within $c\rho$ of one another.

Let $\Ysp_>:=\Bcal_{d_i}(X)^\perp$. By Lemma~\ref{lem:graded}(b), applied to $X^*=C^*\Delta G^*$, the trailing right singular subspace $\Bcal_{d_i}(X^*)$, which is the orthogonal complement of $X\Ysp_>$, lies within $\kappa e^{\varphi_i-\varphi_{i+1}}\le\kappa\rho$ of $(G^*)^{-1}\ran(\Pi_0+\cdots+\Pi_i)=\ran P$. Hence $\norm{P_{X\Ysp_>}P}\le\kappa\rho$. Let $w\in\mathcal W$, and write $w=w_>+w_\Ysp+w_<$ with $w_>\in\Ysp_>$, $w_\Ysp\in\Ysp$ and $w_<\in\Bcal_{d_{i-1}}(X)$. As $X$ maps these three subspaces into mutually orthogonal subspaces, and $Xw\in\ran P$, we get $\norm{Xw_>}=\norm{P_{X\Ysp_>}PXw}\le c\rho\,e^{\varphi_i}\norm w$, whereas $\norm{Xw_<}\le s_{m-d_{i-1}+1}(X)\norm w\le c_+e^{\varphi_{i-1}}\norm w\le c_+\rho\, e^{\varphi_i}\norm w$. Thus $\norm{XP_\Ysp w-Xw}\le c\rho\,e^{\varphi_i}\norm w$.

Now let $v\in\Ysp$. For $w\in\mathcal W$, we have $w-P_\Ysp w=(P_{\mathcal W}-P_\Ysp)w$, whence $\norm{w-P_\Ysp w}\le c\rho\norm w$. Thus $P_\Ysp$ maps $\mathcal W$ injectively into $\Ysp$, and as $\dim\mathcal W=\dim\Ysp_\Xi=r_i=\dim\Ysp$, it maps $\mathcal W$ onto $\Ysp$. Let $w\in\mathcal W$ with $P_\Ysp w=v$. Then $\norm w\le2\norm v$ and $\norm{w-v}\le c\rho\norm v$, and the vector $U_2w\in\Ysp_\Xi$ satisfies $\norm{U_2w-v}\le\norm{U_2-I}\norm w+\norm{w-v}\le c\rho\norm v$. Since $Xw=\Xi U_2w=e^{\varphi_i}(\Gamma+E')U_2w$ and $\norm\Gamma\le c_0$, the previous paragraph gives
\begin{equation}\label{eq:XonY}
\norm{Xv-e^{\varphi_i}\Gamma v}\le\norm{XP_\Ysp w-Xw}+e^{\varphi_i}\norm{E'U_2w}+e^{\varphi_i}\norm{\Gamma(U_2w-v)}\le c\rho\,e^{\varphi_i}\norm v .
\end{equation}

Let $\iota\colon\Ysp\to\C^m$ be the inclusion map, so that $\iota\iota^*=P_\Ysp$, and let $J\colon\Ysp\to\ran\Gamma^*$ be the restriction of the orthogonal projection onto $\ran\Gamma^*$. Regarded as maps from $\Ysp$ into $\C^m$, the maps $J$ and $\iota$ satisfy $J-\iota=(P_{\ran\Gamma^*}-P_\Ysp)\iota$, whence $\norm{J-\iota}\le c\rho$. In particular, $\norm{Jv}\ge\frac12\norm v$ for $v\in\Ysp$, and as $\dim\ran\Gamma^*=r_i=\dim\Ysp$, the map $J$ is invertible, with $\norm{J^{-1}}\le2$. Moreover, $J^*J-I_\Ysp=(J-\iota)^*J+\iota^*(J-\iota)$, so $\norm{J^*J-I_\Ysp}\le c\rho$, and as $|t^{1/2}-1|\le|t-1|$ for $t\ge0$, we get $\norm{|J|-I_\Ysp}\le c\rho$. Write $J=V|J|$, where $V\colon\Ysp\to\ran\Gamma^*$ is unitary. Then
\[
\norm{V-\iota}\le\norm{V(I_\Ysp-|J|)}+\norm{J-\iota}\le c\rho .
\]

As $\Gamma$ vanishes on $\ker\Gamma=(\ran\Gamma^*)^\perp$, we have $\Gamma v=\Gamma Jv$ for $v\in\Ysp$, and \eqref{eq:XonY} shows that $X\iota=e^{\varphi_i}(\Gamma J+E'')$ for a linear map $E''\colon\Ysp\to\C^m$ with $\norm{E''}\le c\rho$. Since $\Ysp$ is spanned by right singular vectors of $X$, the operator $|X|$ leaves $\Ysp$ invariant, and its restriction to $\Ysp$ is
\[
(\iota^*X^*X\iota)^{1/2}=e^{\varphi_i}M^{1/2},\qquad M:=(\Gamma J+E'')^*(\Gamma J+E'').
\]
Put $M_1:=V^*\Gamma^*\Gamma V$, an operator on $\Ysp$. The restriction of $\Gamma$ to $\ran\Gamma^*$ is injective, with singular values in $[\gamma_0,c_0]$, and $M_1$ is unitarily equivalent, through $V$, to the restriction of $\Gamma^*\Gamma$ to $\ran\Gamma^*$, so the spectrum of $M_1$ lies in $[\gamma_0^2,c_0^2]$. As $\Gamma J=\Gamma V|J|$, we have $(\Gamma J)^*\Gamma J=|J|M_1|J|$, and the bounds for $E''$ and $|J|-I_\Ysp$ give
\[
\norm{M-M_1}\le\norm{M-|J|M_1|J|}+\norm{|J|M_1|J|-M_1}\le c\rho .
\]
By \eqref{eq:svop}, applied to the positive semidefinite operators $M$ and $M_1$, the spectrum of $M$ lies in $K:=[\gamma_0^2/4,4c_0^2]$ for small $\rho$. As $\log$ is holomorphic on a neighbourhood of $K$, Lemma~\ref{lem:lipschitz} gives $\norm{\frac12\log M-\frac12\log M_1}\le c\rho$. Moreover, $\eta(\Gamma^*\Gamma)$ vanishes on $\ker\Gamma$ and agrees on $\ran\Gamma^*$ with $\frac12\log$ of the restriction of $\Gamma^*\Gamma$, whence $\frac12\log M_1=V^*\eta(\Gamma^*\Gamma)V$. Consequently, the restriction of $\log_{P_\Ysp}|X|-\varphi_iP_\Ysp$ to $\Ysp$, namely $\frac12\log M$, lies within $c\rho$ of $V^*\eta(\Gamma^*\Gamma)V$.

It remains to compare operators on $\C^m$ with different supports. Put $\widehat V:=V\iota^*$, regarded as an operator on $\C^m$, so that $\norm{\widehat V}\le1$ and $\iota V^*\eta(\Gamma^*\Gamma)V\iota^*=\widehat V^*\eta(\Gamma^*\Gamma)\widehat V$. As $\iota\iota^*=P_\Ysp$, we have
\[
\norm{\widehat V-P_{\ran\Gamma^*}}\le\norm{(V-\iota)\iota^*}+\norm{P_\Ysp-P_{\ran\Gamma^*}}\le c\rho .
\]
Since $\eta(\Gamma^*\Gamma)=P_{\ran\Gamma^*}\,\eta(\Gamma^*\Gamma)\,P_{\ran\Gamma^*}$ and $\norm{\eta(\Gamma^*\Gamma)}\le\max(|\log\gamma_0|,|\log c_0|)$, it follows that
\[
\norm{\log_{P_\Ysp}|X|-\varphi_iP_\Ysp-\eta(\Gamma^*\Gamma)}\le\norm{\iota\big(\tfrac12\log M-V^*\eta(\Gamma^*\Gamma)V\big)\iota^*}+\norm{\widehat V^*\eta(\Gamma^*\Gamma)\widehat V-\eta(\Gamma^*\Gamma)}\le c\rho .
\]
This proves (b).
\end{proof}

In Lemma~\ref{lem:schur}(b), the matrix $\eta(\Gamma^*\Gamma)$ is the logarithm of the restriction of $|\Gamma|$ to $\ran\Gamma^*$, extended by $0$ on $\ker\Gamma$.

\subsection{\texorpdfstring{The matrices $\Gamma_L(n)$}{The matrices Gamma\_L(n)}}\label{subsec:gamma}
For each growth type $L$, the bounded terms in the expansions of $\log s_i(A^n)$ with $(\alpha_i,w_i)=L$ are given by the singular values of a matrix $\Gamma_L(n)$, which approximates, up to $O(1/n)$, the matrix $\Gamma$ of Lemma~\ref{lem:schur} for the factorization of $A^n$ in Theorem~\ref{thm:normal} (see the proof of Theorem~\ref{thm:third}). We first define $\Gamma_L(n)$ in terms of the operators of Section~\ref{subsec:setup}, and then compute it in the Jordan basis fixed there.

Let $L=(a,w)$ be a growth type, let $Q_L$ be the idempotent with range $\Zsp_L$ whose kernel is the sum of the other summands of \eqref{eq:FG}, and let $P_L$ be the orthogonal projection onto the orthogonal complement of $\Omega\bigoplus_{L'>L}\Zsp_{L'}$. For $n\ge0$, put
\begin{equation}\label{eq:Gammaop}
\Gamma_L(n):=P_L\,A_e^n\,\Omega\,Q_L\,F_L .
\end{equation}
As $Q_LF_L=Q_L\Pi_L$, the matrix $\Gamma_L(n)$ vanishes on the orthogonal complement of $\ran\Pi_L$. On $\ran\Pi_L$, the idempotent $Q_L$ projects onto $\Zsp_L$ along the remaining summands of \eqref{eq:FG}. The Weyl element $\Omega$ reverses each Jordan chain and exchanges the weights $w$ and $-w$ (Lemmas~\ref{lem:sl2}(a) and~\ref{lem:weylentries}), and $A_e^n$ multiplies each generalized eigenspace $\mathcal E_\lambda$ by $(\lambda/|\lambda|)^n$. Lastly, $P_L$ removes the components along the images under $\Omega$ of the subspaces $\Zsp_{L'}$ with $L'>L$. Below, we write $\Gamma_L(n)$ in terms of the Jordan basis, which shows that it depends on $n$ only through the numbers $(\lambda/|\lambda|)^n$.

Let $S$ be as in Section~\ref{subsec:setup}. To the basis vector $e^{(l)}_t$ we attach the vectors
\[
x^{(l)}_t:=S\,e^{(l)}_{p_l+1-t},\qquad y^{(l)}_t:=(S^{-1})^*e^{(l)}_t .
\]
The vector $y^{(l)}_t$ is dual to the Jordan basis vector $Se^{(l)}_t$, in the sense that $\ip{Se^{(l')}_{t'}}{y^{(l)}_t}$ equals $1$ if $(l',t')=(l,t)$, and $0$ otherwise, and it is orthogonal to $\ker A^m$. Hence $Q_L=\sum_{(l,t)\in C_L}\big(Se^{(l)}_t\big)\big(y^{(l)}_t\big)^*$. By Lemma~\ref{lem:weylentries},
\[
\Omega\,Se^{(l)}_t=(-1)^{p_l-t}\frac{(p_l-t)!}{(t-1)!}\,x^{(l)}_t ,
\]
so $P_L$ is the orthogonal projection onto the orthogonal complement of the span of the vectors $x^{(l')}_{t'}$ over the pairs $(l',t')$ whose growth type exceeds $L$. Let $P'_L$ be the orthogonal projection onto the orthogonal complement of the span of the vectors $y^{(l')}_{t'}$ over these pairs. By \eqref{eq:FG}, $P'_L=F_L$.

Let $\lambda'_1,\ldots,\lambda'_{q'}$ be the distinct nonzero eigenvalues of $A$, and let $\tau\in\T^{q'}$ be the tuple of their phases, that is, $\tau_s:=\lambda'_s/|\lambda'_s|$ for $1\le s\le q'$. For $z\in\T^{q'}$ and $1\le l\le q$, let $z_{(l)}:=z_s$, where $\lambda_l=\lambda'_s$, so that $(\tau^n)_{(l)}=(\lambda_l/|\lambda_l|)^n$. For $z\in\T^{q'}$, define
\begin{equation}\label{eq:Gammaz}
\widetilde\Gamma_L(z):=\sum_{(l,t)\in C_L}(-1)^{p_l-t}z_{(l)}\,\frac{(p_l-t)!}{(t-1)!}\,\big(P_Lx^{(l)}_t\big)\big(P'_Ly^{(l)}_t\big)^* .
\end{equation}
As $A_e^n\Omega$ acts on $Se^{(l)}_t$ as $(\lambda_l/|\lambda_l|)^n\Omega$, and $F_L=P'_L$, the above expressions for $Q_L$ and $\Omega Se^{(l)}_t$ give
\[
\Gamma_L(n)=\widetilde\Gamma_L(\tau^n)\qquad(n\ge0).
\]

In Example~\ref{ex:running}, let $L=(1,0)$. The only basis vector with growth type larger than $L$ is $e^{(1)}_3$, so $P_L$ and $P'_L$ are the orthogonal projections onto the orthogonal complements of $x^{(1)}_3=Se^{(1)}_1=e_1$ and $y^{(1)}_3=e_3$, respectively. As $P_Lx^{(1)}_2=P_L(e_2-\frac12e_1)=e_2$, $y^{(1)}_2=e_2$ and $x^{(2)}_1=y^{(2)}_1=f$, we get $\Gamma_L(n)=-e_2e_2^*+ff^*$, whose two nonzero singular values are equal to $1$. Theorem~\ref{thm:third} below will therefore give $s_2(A^n)=1+O(1/n)$ and $s_3(A^n)=1+O(1/n)$.

\begin{lemma}\label{lem:gamma}
Let $L$ be a growth type, and let $\widetilde\Gamma_L$ be as in \eqref{eq:Gammaz}. Then the following assertions hold:
\begin{enumerate}
\item[\textup{(a)}] for every $z\in\T^{q'}$, the matrix $\widetilde\Gamma_L(z)$ has rank $r_L$, and the product of its $r_L$ nonzero singular values does not depend on $z$;
\item[\textup{(b)}] the functions $z\mapsto s_k(\widetilde\Gamma_L(z))$, $1\le k\le r_L$, are continuous on $\T^{q'}$, and there is $c>0$ with $s_{r_L}(\widetilde\Gamma_L(z))\ge c$ for every $z\in\T^{q'}$.
\end{enumerate}
\end{lemma}

\begin{proof}
The vectors $x^{(l)}_t$ over the pairs $(l,t)$ with growth type at least $L$ are the images under $S$ of distinct standard basis vectors, so the vectors $P_Lx^{(l)}_t$, $(l,t)\in C_L$, are linearly independent, and so are the vectors $P'_Ly^{(l)}_t$. Let $X_L,Y_L\colon\C^{C_L}\to\C^m$ be the injective linear maps which send the standard basis vector indexed by $(l,t)$ to $P_Lx^{(l)}_t$ and $P'_Ly^{(l)}_t$, respectively, and let $D_L(z)$ be the diagonal operator on $\C^{C_L}$ whose entry at $(l,t)$ is the coefficient of the $(l,t)$ term in \eqref{eq:Gammaz}. Then $\widetilde\Gamma_L(z)=X_LD_L(z)Y_L^*$. Write $X_L=U|X_L|$ and $Y_L=V|Y_L|$ with isometries $U,V\colon\C^{C_L}\to\C^m$. Then $\widetilde\Gamma_L(z)=U\big(|X_L|D_L(z)|Y_L|\big)V^*$, so the nonzero singular values of $\widetilde\Gamma_L(z)$ are the singular values of the invertible operator $|X_L|D_L(z)|Y_L|$, whose product is $\det|X_L|\,|\det D_L(z)|\det|Y_L|$. Since $|\det D_L(z)|$ does not depend on $z$, this completes the proof of (a).

The diagonal entries of $D_L(z)$ have moduli $(p_l-t)!/(t-1)!$, which do not depend on $z$. If $\delta_L>0$ is the least of them, then $\delta_L=s_{r_L}(D_L(z))\le\norm{|X_L|^{-1}}\norm{|Y_L|^{-1}}\,s_{r_L}(\widetilde\Gamma_L(z))$ by \eqref{eq:svineq}, which gives the lower bound in (b). The continuity follows from \eqref{eq:svop}.
\end{proof}

In particular, as $\Gamma_L(n)=\widetilde\Gamma_L(\tau^n)$, we have $s_{r_L}(\Gamma_L(n))\ge c$ for every $n$.

\subsection{\texorpdfstring{The singular values of $A^n$ up to a relative error $O(1/n)$}{The singular values of A\textasciicircum n up to a relative error O(1/n)}}
Combining Theorem~\ref{thm:normal} with Lemma~\ref{lem:schur}(a), we determine the constant factors in the asymptotics of the singular values of $A^n$.

\begin{theorem}\label{thm:third}
Let $A\in M_m(\C)$, with the notation of Sections~\ref{subsec:nps}, \ref{subsec:setup} and~\ref{subsec:gamma}. For all sufficiently large $n$, and for every growth type $L=(a,w)$,
\[
s_{i_L+k}(A^n)=a^nn^w\big(s_k(\Gamma_L(n))+O(1/n)\big)\qquad(1\le k\le r_L).
\]
In particular, there are continuous functions $f_1,\ldots,f_r\colon\T^{q'}\to(0,\infty)$, namely $f_{i_L+k}(z):=s_k(\widetilde\Gamma_L(z))$ for every growth type $L$ and $1\le k\le r_L$, with
\[
\log s_i(A^n)=n\log\alpha_i+w_i\log n+\log f_i(\tau^n)+O(1/n)\qquad(1\le i\le r).
\]
\end{theorem}
\begin{proof}
Let $L=L_i$, and let $\Pi_>:=\Pi_{i+1}+\cdots+\Pi_g$. By Theorem~\ref{thm:normal}, $A^n=\Theta_n(e^{\Psi_n}P_A)T_n$ for $n\ge n_0$, and we apply Lemma~\ref{lem:schur} with $G:=\Theta_n$, $C:=T_n$ and $\varphi_{i'}:=\varphi_{L_{i'}}(n)$. The uniform bounds for $\Theta_n^{\pm1}$ and $T_n^{\pm1}$ show that $c_0$ is bounded, and $\rho\le1/n$ by \eqref{eq:gaps}. Thus, for large $n$,
\[
s_{i_L+k}(A^n)=a^nn^w\big(s_k(\Gamma_n)+O(1/n)\big)\qquad(1\le k\le r_L),
\]
where $\Gamma_n:=P_n\Theta_n\Pi_iT_nP'_n$, and $P_n$ and $P'_n$ are the orthogonal projections onto $(\Theta_n\ran\Pi_>)^\perp$ and $(T_n^*\ran\Pi_>)^\perp$. By Theorem~\ref{thm:normal}, $\Theta_n=A_e^n\Omega B+O(1/n)$, where the matrices $A_e^{\pm n}$ are uniformly bounded, and $T_n=I+O(1/n)$. Applying \eqref{eq:moving} with $T:=\Theta_n(A_e^n\Omega B)^{-1}$, we see that the projection $P_n$ lies within $O(1/n)$ of the orthogonal projection onto $(A_e^n\Omega B\ran\Pi_>)^\perp$. As $B\ran\Pi_>=\bigoplus_{L'>L}\Zsp_{L'}$ by Lemma~\ref{lem:orth}, and $A_e^n$ leaves $\Omega\bigoplus_{L'>L}\Zsp_{L'}$ invariant, the latter projection is $P_L$. Similarly, $P'_n$ lies within $O(1/n)$ of the orthogonal projection onto $(\ran\Pi_>)^\perp=\Fsp_L$, that is, of $F_L$. Since $B\Pi_i=Q_L\Pi_i$ and $Q_LF_L=Q_L\Pi_i$, we get $\Gamma_n=P_LA_e^n\Omega Q_LF_L+O(1/n)=\Gamma_L(n)+O(1/n)$, by \eqref{eq:Gammaop}, and \eqref{eq:svop} gives the main assertion.

Every index $t\le r$ satisfies $i_L<t\le i_L+r_L$ for exactly one growth type $L$, namely $L=(\alpha_t,w_t)$, so the functions $f_t$ are well defined, and they are continuous and positive by Lemma~\ref{lem:gamma}(b). Since $\Gamma_L(n)=\widetilde\Gamma_L(\tau^n)$, and each $f_t$ is bounded below by a positive constant, the main assertion gives the formula for $\log s_i(A^n)$.
\end{proof}

\begin{corollary}\label{cor:third-special}
For every growth type $L=(a,w)$, the following assertions hold:
\begin{enumerate}
\item[\textup{(a)}] $\prod_{k=1}^{r_L}s_{i_L+k}(A^n)=(a^nn^w)^{r_L}\big(c_L+O(1/n)\big)$, where $c_L:=\prod_{k=1}^{r_L}s_k(\Gamma_L(n))>0$ does not depend on $n$;
\item[\textup{(b)}] if the eigenvalues $\lambda_l$, $(l,t)\in C_L$, coincide, then $\log s_{i_L+k}(A^n)-n\log a-w\log n$ converges for $1\le k\le r_L$, at the rate $O(1/n)$;
\item[\textup{(c)}] if $C_L=\{(l,t)\}$, then $s_{i_L+1}(A^n)=a^nn^w\big(\gamma_L+O(1/n)\big)$, where
\[
\gamma_L:=\frac{(p_l-t)!}{(t-1)!}\,\norm{P_Lx^{(l)}_t}\,\norm{P'_Ly^{(l)}_t}.
\]
\end{enumerate}
\end{corollary}
\begin{proof}
For (a), the product of the nonzero singular values of $\Gamma_L(n)$ is independent of $n$ by Lemma~\ref{lem:gamma}(a), so the assertion follows from Theorem~\ref{thm:third}. If the eigenvalues in (b) coincide, then $\Gamma_L(n)$ is a unimodular multiple of $\Gamma_L(0)$, and its singular values are independent of $n$. In (c), $\Gamma_L(n)$ has rank one and norm $\gamma_L$.
\end{proof}

Theorem~\ref{thm:third} sharpens \cite[Theorem 2.3]{GohbergKaashoekKos96} from two-sided bounds to asymptotics with relative error $O(1/n)$, for every $A\in M_m(\C)$. When $A$ is a direct sum of Jordan blocks, such asymptotics are due to Gohberg, Kaashoek and Kos \cite[Theorem 2.2]{GohbergKaashoekKos96}, and in that case, the matrices $\widetilde\Gamma_L(z)$ are direct sums of matrices acting on the individual blocks, so the constants do not depend on the phases of the eigenvalues. For a single Jordan block, Corollary~\ref{cor:third-special}(c) gives the following result of Gohberg, Kaashoek and Kos.

\begin{corollary}[{\cite[Theorem 2.1]{GohbergKaashoekKos96}}]\label{cor:block-constants}
Let $\lambda\in\C\setminus\{0\}$, let $N_p$ be the nilpotent Jordan block of size $p$, and let $1\le k\le p$. Then
\[
s_k\big((\lambda I_p+N_p)^n\big)=|\lambda|^n\Big(\frac{n}{|\lambda|}\Big)^{p+1-2k}\frac{(k-1)!}{(p-k)!}\,\big(1+O(1/n)\big).
\]
\end{corollary}
\begin{proof}
Here $\ker A^m=0$, $r_L=1$ for every growth type $L$, the growth type of $e^{(1)}_t$ is $L=(|\lambda|,2t-p-1)$, and $i_L=p-t$. The Jordan basis of $\Nh=\log(I+\lambda^{-1}N_p)$ is $u_t:=\Nh^{p-t}e_p$, $1\le t\le p$, and $Se^{(1)}_t=u_t$. As $\Nh$ is $\lambda^{-1}N_p$ plus a polynomial in $N_p$ without constant or linear term, $u_t$ is $\lambda^{-(p-t)}e_t$ plus a combination of $e_1,\ldots,e_{t-1}$. Thus $S$ is upper triangular with diagonal entries $\lambda^{-(p-t)}$, and $(S^{-1})^*$ is lower triangular with diagonal entries $\bar\lambda^{\,p-t}$.

Hence $x^{(1)}_t=u_{p+1-t}$ is $\lambda^{-(t-1)}e_{p+1-t}$ plus a combination of $e_1,\ldots,e_{p-t}$. As $S$ is upper triangular with nonzero diagonal entries, the vectors $x^{(1)}_{t'}=u_{p+1-t'}$, $t'>t$, span the same subspace as $e_1,\ldots,e_{p-t}$, whence $P_Lx^{(1)}_t=\lambda^{-(t-1)}e_{p+1-t}$. Similarly, $y^{(1)}_t$ is $\bar\lambda^{\,p-t}e_t$ plus a combination of $e_{t+1},\ldots,e_p$, and the vectors $y^{(1)}_{t'}$, $t'>t$, span the same subspace as $e_{t+1},\ldots,e_p$, so that $P'_Ly^{(1)}_t=\bar\lambda^{\,p-t}e_t$. Consequently, $\gamma_L=|\lambda|^{-(2t-p-1)}(p-t)!/(t-1)!$, and putting $k:=p+1-t$, Corollary~\ref{cor:third-special}(c) gives the assertion.
\end{proof}

Thus, by Lemma~\ref{lem:flags}, the right singular vectors belonging to the singular value $s_{p+1-t}((\lambda I_p+N_p)^n)$ span lines which converge to the line spanned by $e_t$, and this singular value is of the order $|\lambda|^nn^{2t-p-1}$, that is, $|\lambda|^n$ times $n$ raised to the weight of $e_t$.

\begin{remark}\label{rem:yamamoto}
By Theorem~\ref{thm:third} and Lemma~\ref{lem:ap}, the bounded term $\log f_i(\tau^n)+O(1/n)$ in the expansion of $\log s_i(A^n)$ is asymptotically almost periodic. Dividing the expansion in Theorem~\ref{thm:third} by $n$, we obtain the term of order $1/n$ in \eqref{eq:yamamoto-rate}, namely
\[
s_i(A^n)^{1/n}=|\lambda_i(A)|\Big(1+\frac{w_i\log n+\log s_{i-i_L}(\Gamma_L(n))}{n}+O\Big(\frac{(\log n)^2}{n^2}\Big)\Big),
\]
where $L$ is the growth type with $i_L<i\le i_L+r_L$, and the error term is $O(1/n^2)$ when $w_i=0$. For the matrix $I_3+N_3$ of the introduction, which is the case $\lambda=1$, $p=3$ of Corollary~\ref{cor:block-constants}, the index $2$ has the growth type $L=(1,0)$ and $\gamma_L=1$. Hence $s_2(A^n)^{1/n}-1=O(1/n^2)$, whereas $s_1(A^n)^{1/n}-1$ and $1-s_3(A^n)^{1/n}$ are asymptotic to $2\log n/n$.
\end{remark}

\begin{example}\label{ex:twoblock}
Let $S\in M_3(\C)$ be invertible, let $\mu,\lambda_1,\lambda_2\in\C$ with $|\mu|>|\lambda_1|=|\lambda_2|=1$ and $\lambda_1\ne\lambda_2$, and let $A:=S\diag(\mu,\lambda_1,\lambda_2)S^{-1}$. Let $e_0,e_1,e_2$ be the standard basis of $\C^3$, and put $x_l:=Se_l$ and $y_l:=(S^{-1})^*e_l$ for $l=0,1,2$. Then
\[
A^n=\mu^nx_0y_0^*+\lambda_1^nx_1y_1^*+\lambda_2^nx_2y_2^*.
\]
Since $|\mu|>1$, we have $s_1(A^n)=|\mu|^n\norm{x_0}\norm{y_0}(1+o(1))$, and by Lemma~\ref{lem:flags}, the lines spanned by the corresponding right singular vectors converge to the line spanned by $y_0$. The two remaining singular values both belong to the growth type $(1,0)$, and in general they are not asymptotically equal. By Theorem~\ref{thm:third}, they are, up to $O(1/n)$, the singular values of the matrix
\[
\Gamma(n):=\lambda_1^n\,(Px_1)(P'y_1)^*+\lambda_2^n\,(Px_2)(P'y_2)^*
\]
of rank two, where $P$ and $P'$ are the orthogonal projections onto the orthogonal complements of $x_0$ and $y_0$, respectively. The singular values of $\Gamma(n)$ depend on $n$ only through $(\lambda_2/\lambda_1)^n$. Thus the bounded terms $\log f_2(\tau^n)$ and $\log f_3(\tau^n)$ in Theorem~\ref{thm:third} are almost periodic, but in general they do not converge.
\end{example}

This dependence on $n$ already occurs in dimension $2$, in the singular values as well as in the remainder $R_n$ of Theorem~\ref{thm:second}.

\begin{example}\label{ex:third}
For $A=\left(\begin{smallmatrix}1&1\\0&-1\end{smallmatrix}\right)$, we have $A^2=I$, $H(A)=I$ and $W(A)=0$, while $\log|A^n|$ equals $\log|A|\ne0$ for odd $n$ and $0$ for even $n$. Thus the remainder $R_n=\log|A^n|$ in Theorem~\ref{thm:second} is bounded, but it does not converge. Both eigenvalues have the growth type $L=(1,0)$, and $\Gamma_L(n)=A^n$ alternates between $I$ and $A$. Accordingly, the singular values of $A^n$ alternate between $1,1$ and $\frac{\sqrt5\pm1}2$.
\end{example}

\subsection{\texorpdfstring{The operator $\log|A^n|$ up to an error $O(\log n/n)$}{The operator log|A\textasciicircum n| up to an error O(log n/n)}}
We now identify the remainder $R_n$ in Theorem~\ref{thm:second}, using Lemma~\ref{lem:schur}(b). For $z\in\T^{q'}$, let
\begin{equation}\label{eq:Rz}
R(z):=\sum_L\log_{\Pi_L}\bigl|\widetilde\Gamma_L(z)\bigr|
=\sum_L\eta\big(\widetilde\Gamma_L(z)^*\widetilde\Gamma_L(z)\big),
\end{equation}
the sum being over all growth types, with $\eta$ as in Lemma~\ref{lem:schur}. For $(l,t)\in C_L$, the vector $y^{(l)}_t$ is orthogonal to $\ran F_{L^-}$, and hence $P'_Ly^{(l)}_t=F_Ly^{(l)}_t$ lies in $\ran\Pi_L$. Thus $\widetilde\Gamma_L(z)$ vanishes on $\ker\Pi_L$, and as its rank is $r_L=\operatorname{rank}\Pi_L$ by Lemma~\ref{lem:gamma}(a), we get $\ran\widetilde\Gamma_L(z)^*=\ran\Pi_L$. Consequently, $|\widetilde\Gamma_L(z)|$ commutes with $\Pi_L$ and is invertible on $\ran\Pi_L$, so both expressions in \eqref{eq:Rz} are defined and agree. The matrix $R(z)$ commutes with every $\Pi_L$, vanishes on $\ker A^m$, and agrees on $\ran\Pi_L$ with the logarithm of the restriction of $|\widetilde\Gamma_L(z)|$ to $\ran\Pi_L$. In particular, $R(z)$ commutes with $H(A)$ and $W(A)$, and its eigenvalues on $\ran\Pi_L$ are the numbers $\log f_{i_L+k}(z)$, $1\le k\le r_L$, of Theorem~\ref{thm:third}. By Lemma~\ref{lem:gamma}(b) and the compactness of $\T^{q'}$, the spectrum of $\widetilde\Gamma_L(z)^*\widetilde\Gamma_L(z)$ lies in the fixed set $\{0\}\cup[c^2,c^{-2}]$ for some $c\in(0,1]$ and all $z$. As $\eta$ agrees on this set with a function holomorphic on a neighbourhood of it, Lemma~\ref{lem:lipschitz} shows that $R$ is continuous on $\T^{q'}$.

\begin{theorem}\label{thm:remainder}
Let $A\in M_m(\C)$, with the notation of Section~\ref{subsec:nps}, let $\tau$ be as in Section~\ref{subsec:gamma}, and let $R$ be as in \eqref{eq:Rz}. Then, for all sufficiently large $n$,
\[
\log_{P_A}|A^n|=n\log_{P_A}H(A)+(\log n)\,W(A)+R(\tau^n)+O\Big(\frac{\log n}{n}\Big).
\]
\end{theorem}

\begin{proof}
Let $1\le i\le g$, and let $L:=L_i$. In the proof of Theorem~\ref{thm:third}, Lemma~\ref{lem:schur}(a) was applied to $A^n=\Theta_n(e^{\Psi_n}P_A)T_n$ with $\rho\le1/n$, and the corresponding matrices $\Gamma_n$ were shown to satisfy $\norm{\Gamma_n-\Gamma_L(n)}=O(1/n)$. Let $c\in(0,1]$ be as in the definition of $R$. By \eqref{eq:svop}, $s_{r_L}(\Gamma_n)\ge c/2$ for large $n$, so Lemma~\ref{lem:schur}(b) applies. For large $n$, the subspace $\Ysp$ of Lemma~\ref{lem:schur}(b) is the range of the projection $\Pi_i(n)$ of Lemma~\ref{lem:moving-flag}, and we get
\[
\norm{\log_{\Pi_i(n)}|A^n|-\varphi_L(n)\,\Pi_i(n)-\eta(\Gamma_n^*\Gamma_n)}=O(1/n).
\]
As $\Gamma_n$ has rank at most $r_L$, the spectra of $\Gamma_n^*\Gamma_n$ and $\Gamma_L(n)^*\Gamma_L(n)$ lie in $\{0\}\cup[c^2/4,2c^{-2}]$ for large $n$, and $\eta$ agrees on this set with a function holomorphic on a neighbourhood of it, so Lemma~\ref{lem:lipschitz} gives $\norm{\eta(\Gamma_n^*\Gamma_n)-\eta(\Gamma_L(n)^*\Gamma_L(n))}=O(1/n)$. Since $|A^n|$ commutes with the projections $\Pi_i(n)$, whose sum is $P_A$ for large $n$, we obtain
\[
\log_{P_A}|A^n|=\sum_{i=1}^g\varphi_{L_i}(n)\,\Pi_i(n)+R(\tau^n)+O(1/n).
\]
Lemma~\ref{lem:moving-flag}(b) now replaces $\sum_i\varphi_{L_i}(n)\Pi_i(n)$ by $\Psi_n+O(\log n/n)$, which completes the proof.
\end{proof}

In particular, the remainder $R_n$ of Theorem~\ref{thm:second} satisfies $R_n=R(\tau^n)+O(\log n/n)$, and it is asymptotically almost periodic by Lemma~\ref{lem:ap}. For the matrix of Example~\ref{ex:third}, we have $\Pi_L=I$ and $\Gamma_L(n)=A^n$ for the only growth type $L=(1,0)$, so $R(\tau^n)=\log|A^n|$ for every $n$, without error term.

The error term $O(\log n/n)$ in Theorem~\ref{thm:remainder} cannot be replaced by $O(1/n)$ in general. For $A:=I_2+N_2$, we have $\Nh=N_2$, $S=I$, $W(A)=\diag(-1,1)$, $\Gamma_{(1,1)}(n)=e_1e_2^*$ and $\Gamma_{(1,-1)}(n)=-e_2e_1^*$, whence $R=0$. On the other hand, $|A^n|^2=\left(\begin{smallmatrix}1&n\\n&1+n^2\end{smallmatrix}\right)$ has determinant $1$ and trace $n^2+2$, and a direct computation gives
\[
\ip{\log|A^n|\,e_2}{e_1}=\frac{2\log s_1(A^n)}{\sqrt{n^2+4}}\ge\frac{\log n}{n}\qquad(n\in\N).
\]
As $(\log n)W(A)$ is diagonal, the error term has norm at least $\log n/n$. The same computation shows that the estimate in Lemma~\ref{lem:moving-flag}(a) is sharp.

The function $R$ is defined through the Jordan basis fixed in Section~\ref{subsec:setup}, whereas $\log_{P_A}|A^n|-\Psi_n$ is determined by $A$. The following corollary shows that the values of $R$ which enter Theorem~\ref{thm:remainder} do not depend on this choice.

\begin{corollary}\label{cor:canonical}
Let $\mathcal H$ be the closure of $\{\tau^j:j\in\Z\}$ in $\T^{q'}$, and let $R'$ and $f'_1,\ldots,f'_r$ be the functions obtained as in \eqref{eq:Rz} and Theorem~\ref{thm:third} from another choice of the Jordan basis in Section~\ref{subsec:setup}. Then $R'=R$ and $f'_i=f_i$ on $\mathcal H$ for $1\le i\le r$.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:remainder}, applied with both choices, $R(\tau^n)-R'(\tau^n)=O(\log n/n)$, and by Theorem~\ref{thm:third}, $\log f_i(\tau^n)-\log f'_i(\tau^n)=O(1/n)$. Lemma~\ref{lem:phase-density}, applied to $F:=R-R'$ and to $F:=\log f_i-\log f'_i$, gives the assertion.
\end{proof}

\begin{corollary}\label{cor:third-operator}
Let $A\in M_m(\C)$, let $R$ be as in \eqref{eq:Rz}, and let $R_n$ be as in Theorem~\ref{thm:second}. Then
\[
|A^n|^{1/n}=H(A)\Big(I+\frac{\log n}{n}\,W(A)+\frac1n\,R(\tau^n)\Big)+O\Big(\frac{(\log n)^2}{n^2}\Big).
\]
If, for every growth type $L$, the eigenvalues $\lambda_l$, $(l,t)\in C_L$, coincide, then $R(\tau^n)=R_\infty:=\sum_L\eta\big(\Gamma_L(0)^*\Gamma_L(0)\big)$ for every $n$, and hence $\norm{R_n-R_\infty}=O(\log n/n)$. In particular, if $r_L=1$ for every growth type $L$, then $R_\infty=\sum_L\log\gamma_L\,\Pi_L$, with $\gamma_L$ as in Corollary~\ref{cor:third-special}(c).
\end{corollary}

\begin{proof}
Put $X:=\log_{P_A}H(A)+\frac{\log n}{n}W(A)+\frac1nR(\tau^n)$ and $Y:=\frac1n\log_{P_A}|A^n|$. Then $\norm{Y-X}=O(\log n/n^2)$ by Theorem~\ref{thm:remainder}. By \eqref{eq:duhamel}, $\norm{e^Y-e^X}=O(\log n/n^2)$. As in the proof of Corollary~\ref{cor:rate}, $e^Y=|A^n|^{1/n}+I-P_A$, and since the three summands of $X$ commute and vanish on $\ran(I-P_A)$,
\[
e^X=H(A)\Big(I+\frac{\log n}{n}W(A)+\frac1nR(\tau^n)\Big)+I-P_A+O\Big(\frac{(\log n)^2}{n^2}\Big).
\]
This proves the first assertion. Under the hypothesis of the second assertion, $\Gamma_L(n)$ is a unimodular multiple of $\Gamma_L(0)$ for every $L$ and $n$, so $\Gamma_L(n)^*\Gamma_L(n)=\Gamma_L(0)^*\Gamma_L(0)$, and the second assertion follows from Theorem~\ref{thm:remainder}. If $r_L=1$, then $\Gamma_L(0)$ has rank one and norm $\gamma_L$, and its support is $\ran\Pi_L$, whence the last assertion.
\end{proof}

\begin{remark}\label{rem:similarity}
The three terms behave differently under similarity. The eigenvalues of $H(A)$ and $W(A)$, counted with multiplicity, depend only on the Jordan form of $A$. They are the moduli of the eigenvalues of $A$ and the weights of the nilpotent operators $N_j$ with $a_j>0$, together with zeros on $\Vsp_1$ if $a_1=0$. The matrices $H(A)$ and $W(A)$ themselves are not similarity invariants. They are covariant under unitary similarity, that is, $H(UAU^*)=UH(A)U^*$ and $W(UAU^*)=UW(A)U^*$ for unitary $U$, since $U$ maps the subspaces $\Vsp_j$ and $\Fsp_{j,w}$ for $A$ onto those for $UAU^*$ (Lemma~\ref{lem:weight}(d)).

For the singular values, if $A'=XAX^{-1}$ with $X$ invertible, then \eqref{eq:svineq} gives $|\log s_i(A'^n)-\log s_i(A^n)|\le\log\kappa(X)$ for $1\le i\le r$. Consequently, a similarity changes the bounded term $\log f_i(\tau^n)$ in Theorem~\ref{thm:third} by at most $\log\kappa(X)+O(1/n)$, and it can change it. For $b\ne0$, the matrices $A_b:=\left(\begin{smallmatrix}1&b\\0&1\end{smallmatrix}\right)$ are similar to one another, and $A_b^n=\left(\begin{smallmatrix}1&nb\\0&1\end{smallmatrix}\right)$, whence $s_1(A_b^n)=|b|\,n+O(1/n)$. In terms of Corollary~\ref{cor:third-special}(c), with $S=\diag(b,1)$, the constant $\gamma_L$ for the growth type $L=(1,1)$ is $\norm{Se_1}\norm{(S^{-1})^*e_2}=|b|$. In general, $\gamma_L$ and the matrices $\Gamma_L(n)$ depend on the components of the vectors $x^{(l)}_t$ and $y^{(l)}_t$ orthogonal to the vectors of higher growth type, that is, on the angles between the Jordan chains of $A$, which a similarity can change. As $s_i(UXU^*)=s_i(X)$ for unitary $U$, a unitary similarity does not change the singular values of $A^n$, and by the argument in the proof of Corollary~\ref{cor:canonical}, it does not change the values of the functions $f_i$ on the closure of $\{\tau^j:j\in\Z\}$. Thus the terms of order $n$ and $\log n$ in the expansion \eqref{eq:sv-second} of $\log s_i(A^n)$ are similarity invariants, whereas the bounded term is invariant under unitary similarity but not under general similarity.
\end{remark}

\section{Powers of elements of real semisimple Lie groups}\label{sec:lie}

In this section, we extend Theorems~\ref{thm:normal} and~\ref{thm:second} to real semisimple Lie groups, in the setting in which Tam and Huang extended Yamamoto's theorem \cite{TamHuang06}, and Huang and Tam extended its operator-valued strengthening \cite{HuangTam}. The analogy between the two settings is summarized in the following table.
\[
\begin{array}{c|c}
\text{Matrix setting}&\text{Lie-group setting}\\ \hline
A&\Ad(g)\\
|A|&\Ad(|g|)\\
\log H(A)&\ad\Lambda(g)\\
W(A)&\ad W(g)\\
\text{logarithms of singular values}&\text{Cartan projection}\\
\text{orthogonalization}&\text{Iwasawa decomposition}.
\end{array}
\]
Through the adjoint representation, the results of Sections~\ref{sec:normal} and~\ref{sec:second} apply to $\Ad(g)$. In addition, we use Kostant's convexity theorem to pass from absolute values to Cartan projections, and the Iwasawa decomposition in place of the orthogonalization of Section~\ref{subsec:orth}. Throughout this section, $G$ is a noncompact connected real semisimple Lie group. We freely use the definitions and standard structural results collected in Appendix~\ref{app:lie-background}.

Tam and Huang \cite{TamHuang06} proved that $a(g^n)^{1/n}\to b(g)$, that is, $\frac1n\log a(g^n)\to\log b(g)$. Huang and Tam \cite[Theorem 3.1]{HuangTam} studied the sequences $\{|g_1g^ng_2|^{1/n}\}_{n\in\N}$ with $g_1,g_2\in G$, and in the case $g_1=g_2=1$, their theorem asserts that $|g^n|^{1/n}$ converges to a $K$-conjugate of $b(g)$. For $G=SL_m(\C)$, these two results are Yamamoto's theorem and its operator-valued strengthening \cite[Theorem 3.8]{Nayak23} for matrices of determinant $1$.

\subsection{The adjoint representation and Weyl chambers}\label{subsec:lie-lemmas}
We begin with three lemmas concerning the absolute value, the Cartan projection and the Weyl group.

\begin{lemma}\label{lem:ad}
For $g\in G$, we have $|\Ad(g)|=\Ad(|g|)=\exp(\ad\log|g|)$. In particular, $\log|\Ad(g^n)|=\ad(\log|g^n|)$ for $n\in\N$.
\end{lemma}

\begin{proof}
We have $\Ad(g)=\Ad(k(g))\exp(\ad\log|g|)$, where $\Ad(k(g))$ is orthogonal and $\exp(\ad\log|g|)$ is positive definite, as $\ad\log|g|$ is self-adjoint. By the uniqueness of the polar decomposition of an invertible operator, $|\Ad(g)|=\exp(\ad\log|g|)$, whose logarithm is $\ad\log|g|$.
\end{proof}

The following lemma is an analogue of the Hoffman--Wielandt inequality. For $G=SL_m(\C)$, the norm on $\pf$ is a multiple of the Hilbert--Schmidt norm, and the lemma is the Hoffman--Wielandt inequality for Hermitian matrices (see \cite{Bhatia97}).

\begin{lemma}\label{lem:lip}
For $X,Y\in\pf$, with $X^+,Y^+$ as in Lemma~\ref{lem:chamber}(b), we have $\norm{X^+-Y^+}\le\norm{X-Y}$.
\end{lemma}

\begin{proof}
As $\norm X=\norm{X^+}$ and $\norm Y=\norm{Y^+}$, it suffices to show that $\ip XY_\theta\le\ip{X^+}{Y^+}_\theta$, and replacing $X$ and $Y$ by $\Ad(k)X$ and $\Ad(k)Y$ for a suitable $k\in K$, we may assume that $X=X^+$. Let $\mathrm{pr}$ be as in Theorem~\ref{thm:convexity}. As $Y\in\Ad(K)Y^+$, Kostant's convexity theorem shows that $\mathrm{pr}(Y)$ lies in the convex hull of $\mathfrak WY^+$, whence $\ip XY_\theta=\ip X{\mathrm{pr}(Y)}_\theta\le\max_{\sigma\in\mathfrak W}\ip X{\sigma Y^+}_\theta$. It remains to note that $\ip X{\sigma Y^+}_\theta\le\ip X{Y^+}_\theta$ for $\sigma\in\mathfrak W$, by Lemma~\ref{lem:chamber}(c).
\end{proof}

\begin{lemma}\label{lem:weyl}
Let $X,Y\in\af$. Then there are $\sigma\in\mathfrak W$ and $\varepsilon_0>0$ such that $\sigma(X+\varepsilon Y)\in\af^+$ for $0\le\varepsilon\le\varepsilon_0$. In particular, $\sigma X=X^+$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:chamber}(a), for each $\varepsilon>0$, there is $\sigma\in\mathfrak W$ with $\sigma(X+\varepsilon Y)\in\af^+$, and as $\mathfrak W$ is finite, a single $\sigma$ works for a sequence $\varepsilon_i\to0$. By the convexity of $\af^+$, the set of $\varepsilon>0$ with $\sigma(X+\varepsilon Y)\in\af^+$ is an interval, so it contains $(0,\varepsilon_0]$ for some $\varepsilon_0>0$, and letting $\varepsilon\to0$, we get $\sigma X\in\af^+$, as $\af^+$ is closed.
\end{proof}

\subsection{\texorpdfstring{A factorization of $g^n$}{A factorization of g\textasciicircum n}}\label{subsec:lie-factorization}
In the next lemma, we conjugate $X_g$ and the semisimple element $Z_g$ of a suitable $\slt$-triple simultaneously into $\af$, and choose a positive system of restricted roots adapted to the lexicographic order of the pairs $(\alpha(X_0),\alpha(Z_0))$.

\begin{lemma}\label{lem:position}
Let $g\in G$, and let $X_g$, $N_g$ and $b(g)$ be as in Appendix~\ref{app:lie-background}. Then the following assertions hold:
\begin{enumerate}
\item[\textup{(a)}] $[X_g,N_g]=0$, and there are $N_g^+,Z_g\in\g$ commuting with $X_g$ such that
\[
[Z_g,N_g^+]=2N_g^+,\qquad [Z_g,N_g]=-2N_g,\qquad [N_g^+,N_g]=Z_g ,
\]
and for every such choice, $Z_g=0$ if and only if $u(g)=1$;
\item[\textup{(b)}] for every such choice, there is $x\in G$ such that $X_0:=\Ad(x)^{-1}X_g$ and $Z_0:=\Ad(x)^{-1}Z_g$ lie in $\af$;
\item[\textup{(c)}] for every such $x$, we have $X_0^+=\log b(g)$, and there are a positive system $\Sigma'$ of restricted roots and $n_1\in\N$ such that $\alpha(nX_0+(\log n)Z_0)\le0$ for every $\alpha\in\Sigma'$ and every $n\ge n_1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) As $h(g)$ and $u(g)$ commute, so do $\Ad(h(g))=\exp(\ad X_g)$ and $\Ad(u(g))=\exp(\ad N_g)$. Since $\ad X_g$ is diagonalizable over $\R$, it is a polynomial in $\exp(\ad X_g)$, and $\ad N_g=\log\exp(\ad N_g)$ is a polynomial in $\exp(\ad N_g)$. Hence $\ad X_g$ and $\ad N_g$ commute, and $[X_g,N_g]=0$, as $\ad$ is injective. Lemma~\ref{lem:centralizer}, applied to $X_g$ and $N_g$, gives $N_g^+$ and $Z_g$. If $N_g\ne0$, then $[Z_g,N_g]\ne0$, so $Z_g\ne0$, and if $N_g=0$, then $Z_g=[N_g^+,N_g]=0$. Finally, since $\ad N_g$ is nilpotent and $\ad$ is injective,
\[
u(g)=1\iff\exp(\ad N_g)=I\iff\ad N_g=0\iff N_g=0 .
\]

(b) As $Z_g$ is the semisimple element of an $\slt$-triple, $\ad Z_g$ is diagonalizable with integer eigenvalues, and it commutes with $\ad X_g$. Thus $\ad X_g$ and $\ad Z_g$ are simultaneously diagonalizable with real eigenvalues, and for all but finitely many $\varepsilon\in\R$, the eigenspaces of $\ad(X_g+\varepsilon Z_g)$ are the joint eigenspaces of $\ad X_g$ and $\ad Z_g$. Fix such an $\varepsilon$, and put $Y:=X_g+\varepsilon Z_g$, a hyperbolic element. Then $\ad X_g=f_1(\ad Y)$ and $\ad Z_g=f_2(\ad Y)$ for real polynomials $f_1,f_2$. By \eqref{eq:hyperbolic}, there is $x\in G$ with $\Ad(x)^{-1}Y\in\af$. Then $\ad\big(\Ad(x)^{-1}X_g\big)=\Ad(x)^{-1}(\ad X_g)\Ad(x)=f_1\big(\ad\Ad(x)^{-1}Y\big)$ is self-adjoint, so $\Ad(x)^{-1}X_g\in\pf$, and similarly $\Ad(x)^{-1}Z_g\in\pf$. These two elements commute, so they lie in a maximal abelian subspace of $\pf$, which is $\Ad(K)$-conjugate to $\af$, by Theorem~\ref{thm:roots}(a). Replacing $x$ by $xk'$ for a suitable $k'\in K$, we obtain (b).

(c) Choose $\varepsilon>0$ so small that the order of the numbers $c+\varepsilon w'$, over the pairs $(c,w')=(\alpha(X_0),\alpha(Z_0))$ with $\alpha\in\Sigma\cup\{0\}$, is the lexicographic order of the pairs, and put $Y_0:=X_0+\varepsilon Z_0\in\af$.

Choose $\delta>0$ with $\delta|\alpha(\varpi)|<|\alpha(Y_0)|$ for every $\alpha\in\Sigma$ with $\alpha(Y_0)\ne0$. Then $\alpha(-Y_0+\delta\varpi)\ne0$ for every $\alpha\in\Sigma$, so $\Sigma':=\{\alpha\in\Sigma:\alpha(-Y_0+\delta\varpi)>0\}$ is a positive system. For $\alpha\in\Sigma'$, we have $\alpha(Y_0)<\delta\alpha(\varpi)\le\delta|\alpha(\varpi)|$, whence $\alpha(Y_0)\le0$ by the choice of $\delta$. By the choice of $\varepsilon$, the pair $(\alpha(X_0),\alpha(Z_0))$ is then lexicographically at most $(0,0)$, that is, $\alpha(X_0)<0$, or $\alpha(X_0)=0$ and $\alpha(Z_0)\le0$. In either case, $\alpha(nX_0+(\log n)Z_0)\le0$ for large $n$, and as $\Sigma$ is finite, there is $n_1$ as asserted.

Finally, $\exp X_0=x^{-1}h(g)x$ is conjugate to $h(g)$, and $\exp X_0^+\in A_+$ is conjugate to $\exp X_0$, as $X_0^+\in\mathfrak WX_0$ by Lemma~\ref{lem:chamber}(b) and $\mathfrak W$ acts through $\Ad(K)$. By the uniqueness of $b(g)$, we get $\exp X_0^+=b(g)$, that is, $X_0^+=\log b(g)$.
\end{proof}

In the following lemma, we replace the conjugate $\Ad(x)(nX_0+(\log n)Z_0)$ by an $\Ad(K)$-conjugate, and introduce a left factor $\ell_n$ such that $\Ad(\ell_n)$ and its inverse are uniformly bounded.

\begin{lemma}\label{lem:iwasawa-gs}
Let $g$, $x$, $X_0$, $Z_0$, $\Sigma'$ and $n_1$ be as in Lemma~\ref{lem:position}, let $\mathscr N$ be the analytic subgroup of $G$ with Lie algebra $\nf:=\bigoplus_{\alpha\in\Sigma'}\g_\alpha$, and write $x=ka'\nu$ with $k\in K$, $a'\in\exp\af$ and $\nu\in\mathscr N$ (Theorem~\ref{thm:iwasawa}). For $n\ge n_1$, put $Y_{0,n}:=nX_0+(\log n)Z_0$. Then
\[
\exp\big(\Ad(x)Y_{0,n}\big)=\ell_n\exp\big(\Ad(k)Y_{0,n}\big),
\]
where $\ell_n:=ka'\nu \nu_na'^{-1}k^{-1}$ and $\nu_n:=\exp(Y_{0,n})\nu^{-1}\exp(-Y_{0,n})$, and the operators $\Ad(\ell_n)$, $n\ge n_1$, and their inverses are uniformly bounded.
\end{lemma}

\begin{proof}
Since $a'$ and $\exp(Y_{0,n})$ commute, we have
\begin{align*}
\exp\big(\Ad(x)Y_{0,n}\big)&=x\exp(Y_{0,n})x^{-1}=ka'\nu\exp(Y_{0,n})\nu^{-1}a'^{-1}k^{-1}\\
&=ka'\nu \nu_na'^{-1}k^{-1}\cdot k\exp(Y_{0,n})k^{-1},
\end{align*}
and $k\exp(Y_{0,n})k^{-1}=\exp(\Ad(k)Y_{0,n})$. As $\mathscr N$ is generated by $\exp\nf$, we may write $\nu^{-1}=\exp(V_1)\cdots\exp(V_s)$ with $V_1,\ldots,V_s\in\nf$. Then
\[
\nu_n=\exp\big(\Ad(\exp Y_{0,n})V_1\big)\cdots\exp\big(\Ad(\exp Y_{0,n})V_s\big),
\]
and for each $j$, the operator $\Ad(\exp Y_{0,n})$ multiplies the component of $V_j$ in $\g_\alpha$ by $e^{\alpha(Y_{0,n})}\in(0,1]$. Put $V_{j,n}:=\Ad(\exp Y_{0,n})V_j$. These vectors form a bounded subset of $\nf$, and as $[\g_\alpha,\g_\beta]\subseteq\g_{\alpha+\beta}$, the operator $\ad V_{j,n}$ is nilpotent of degree at most $\dim\g$. Consequently, $\Ad(\exp V_{j,n})=\exp(\ad V_{j,n})$ and its inverse $\exp(-\ad V_{j,n})$ are polynomials of bounded degree in bounded operators. It follows that $\Ad(\nu_n)$ and $\Ad(\nu_n)^{-1}$ are uniformly bounded, and hence so are $\Ad(\ell_n)$ and $\Ad(\ell_n)^{-1}$.
\end{proof}

For $g\in G$, we fix $N_g^+$ and $Z_g$ as in Lemma~\ref{lem:position}(a), $x$ as in (b), $\Sigma'$ and $n_1$ as in (c), and the Iwasawa decomposition $x=ka'\nu$ of Lemma~\ref{lem:iwasawa-gs}.

\begin{proposition}\label{prop:Gnormal}
Let $g\in G$, with $N_g^+$, $Z_g$, $X_0$, $Z_0$, $n_1$, $k$ and $\ell_n$ as fixed above, and let $\Omega_g:=\exp(N_g)\exp(-N_g^+)\exp(N_g)$. For $n\ge n_1$,
\[
g^n=\beta_n\exp\big(n\Ad(k)X_0+(\log n)\Ad(k)Z_0\big)\exp(N_g^+/n),\qquad \beta_n:=e(g)^n\,\Omega_g\exp(-N_g/n)\,\ell_n ,
\]
and the operators $\Ad(\beta_n)$, $n\ge n_1$, and their inverses are uniformly bounded.
\end{proposition}

\begin{proof}
The operators $\ad N_g$, $\ad Z_g$ and $\ad N_g^+$ on $\g$ satisfy \eqref{eq:sl2rel}, and the Weyl element of this triple is $e^{\ad N_g}e^{-\ad N_g^+}e^{\ad N_g}=\Ad(\Omega_g)$. By Lemma~\ref{lem:sl2}(a),
\[
\ad\big(\Ad(\Omega_g)Z_g\big)=\Ad(\Omega_g)\,(\ad Z_g)\,\Ad(\Omega_g)^{-1}=-\ad Z_g ,
\]
whence $\Ad(\Omega_g)Z_g=-Z_g$, as $\ad$ is injective. Hence $\Omega_g\exp(sZ_g)\Omega_g^{-1}=\exp(-sZ_g)$ for $s\in\R$. Moreover, $\Ad(\exp(sZ_g))N_g=e^{s\ad Z_g}N_g=e^{-2s}N_g$, and similarly $\Ad(\exp(sZ_g))N_g^+=e^{2s}N_g^+$. Since $y\exp(U)y^{-1}=\exp(\Ad(y)U)$ for $y\in G$ and $U\in\g$, the computation in the proof of Lemma~\ref{lem:sl2}(b) can be carried out in $G$ and gives
\[
\exp(nN_g)=\Omega_g\exp(-N_g/n)\exp\big((\log n)Z_g\big)\exp(N_g^+/n).
\]
As $e(g)$, $h(g)$ and $u(g)$ commute, and $X_g$ commutes with $N_g$, $N_g^+$ and $Z_g$, we get
\[
g^n=e(g)^n\exp(nX_g)\exp(nN_g)=e(g)^n\,\Omega_g\exp(-N_g/n)\exp\big(nX_g+(\log n)Z_g\big)\exp(N_g^+/n).
\]
As $nX_g+(\log n)Z_g=\Ad(x)Y_{0,n}$, Lemma~\ref{lem:iwasawa-gs} gives the displayed identity. The operators $\Ad(e(g))^n$, $n\in\Z$, are uniformly bounded, as $\Ad(e(g))$ is diagonalizable with eigenvalues of modulus $1$, and the remaining assertion follows from Lemma~\ref{lem:iwasawa-gs}.
\end{proof}

\subsection{Absolute values and Cartan projections of powers}\label{subsec:lie-powers}
We now determine the terms of order $n$ and $\log n$ in the expansions of $\log|g^n|$ and of the Cartan projection $\log a(g^n)$.

\begin{theorem}[Absolute value]\label{thm:lie}
Let $g\in G$, and let $k$, $X_0$ and $Z_0$ be as fixed before Proposition~\ref{prop:Gnormal}. There are unique elements $\Lambda(g),W(g)\in\pf$ such that
\[
\log|g^n|=n\Lambda(g)+(\log n)\,W(g)+O(1).
\]
They are given by $\Lambda(g)=\Ad(k)X_0$ and $W(g)=\Ad(k)Z_0$, they commute, and they satisfy
\[
\ad\Lambda(g)=\log H(\Ad g),\qquad \ad W(g)=W(\Ad g).
\]
Consequently,
\[
\frac1n\log|g^n|=\Lambda(g)+\frac{\log n}{n}W(g)+O\Bigl(\frac1n\Bigr),
\]
and $|g^n|^{1/n}$ converges to $\exp\Lambda(g)=k\exp(X_0)k^{-1}$, a $K$-conjugate of $b(g)$, and in particular, $\Lambda(g)^+=\log b(g)$. The eigenvalues of $\ad W(g)$ are the weights of the restrictions of $\ad N_g$ to the eigenspaces of $\ad X_g$, and $W(g)=0$ if and only if $u(g)=1$.
\end{theorem}

\begin{proof}
Put $\Lambda(g):=\Ad(k)X_0$, $W(g):=\Ad(k)Z_0$ and $\Psi_n:=n\Lambda(g)+(\log n)W(g)=\Ad(k)Y_{0,n}$. The operator $\ad\Psi_n=\Ad(k)\,(\ad Y_{0,n})\,\Ad(k)^{-1}$ on the complexification $\g_\C$ is self-adjoint, and its eigenvalues are the numbers $n\alpha(X_0)+(\log n)\alpha(Z_0)$, $\alpha\in\Sigma\cup\{0\}$, where the numbers $\alpha(Z_0)$ are integers, as $\ad Z_0$ is conjugate to $\ad Z_g$. Hence, for large $n$, these eigenvalues are ordered as the pairs $(\alpha(X_0),\alpha(Z_0))$ in the lexicographic order, and the corresponding spectral projections do not depend on $n$. Moreover, the eigenvalues are $O(n)$, and distinct eigenvalues differ by at least $\log n-c$ for a constant $c$.

By Proposition~\ref{prop:Gnormal}, we have
\[
\Ad(g^n)=\Ad(\beta_n)\exp(\ad\Psi_n)\Ad(\exp(N_g^+/n)),\qquad \norm{\Ad(\exp(N_g^+/n))-I}=O(1/n).
\]
Since Proposition~\ref{prop:Gnormal} bounds both $\Ad(\beta_n)$ and $\Ad(\beta_n)^{-1}$ uniformly, Proposition~\ref{prop:graded-log}, applied on $\g_\C$ with $\Pi_0=0$ and with the spectral projections of $\ad\Psi_n$, listed in increasing order of the corresponding eigenvalues, as $\Pi_1,\Pi_2,\ldots$, gives $\log|\Ad(g^n)|=\ad\Psi_n+O(1)$.

By Lemma~\ref{lem:ad}, $\log|\Ad(g^n)|=\ad(\log|g^n|)$, so $\ad R_n=O(1)$ with $R_n:=\log|g^n|-\Psi_n\in\pf$. As $\ad$ restricts to an injective linear map on the finite-dimensional space $\pf$, the sequence $(R_n)$ is bounded. This proves the expansion. The elements $\Lambda(g)$ and $W(g)$ commute, as $X_0,Z_0\in\af$, and they are unique, since they are the limits of $\frac1n\log|g^n|$ and $\big(\log|g^n|-n\Lambda(g)\big)/\log n$, respectively.

To identify these elements, apply Lemma~\ref{lem:ad} and Theorem~\ref{thm:second} to the invertible operator $\Ad(g)$ on $\g_\C$. This gives
\[
\ad(\log|g^n|)=\log|\Ad(g)^n|=n\log H(\Ad g)+(\log n)W(\Ad g)+O(1).
\]
Taking the difference between this estimate and the expansion just proved, dividing by $n$, and letting $n\to\infty$ gives $\ad\Lambda(g)=\log H(\Ad g)$. Subtracting the resulting linear terms and dividing by $\log n$ then gives $\ad W(g)=W(\Ad g)$.

The normalized expansion follows by dividing by $n$, and the convergence assertion follows by exponentiating. By Lemma~\ref{lem:position}(c), $X_0$ is $\Ad(K)$-conjugate to $X_0^+=\log b(g)$, so $\exp\Lambda(g)$ is a $K$-conjugate of $b(g)$ and $\Lambda(g)^+=\log b(g)$.

Finally, the eigenvalues of $\ad W(g)$ are those of $\ad Z_g$. As $N_g^+$, $Z_g$ and $N_g$ commute with $X_g$, the operators $\ad N_g^+$, $\ad Z_g$ and $\ad N_g$ leave each eigenspace of $\ad X_g$ invariant. By Remark~\ref{rem:sl2}, the eigenvalues of $\ad Z_g$ on such an eigenspace are the weights of the restriction of $\ad N_g$. Since $W(g)$ is conjugate to $Z_g$, Lemma~\ref{lem:position}(a) shows that $W(g)=0$ if and only if $Z_g=0$, that is, if and only if $u(g)=1$.
\end{proof}

\begin{theorem}[Cartan projection]\label{thm:lie-cartan}
Let $g\in G$, with $X_0$ and $Z_0$ as fixed before Proposition~\ref{prop:Gnormal}. Choose $\sigma\in\mathfrak W$ as in Lemma~\ref{lem:weyl}, applied to $X:=X_0$ and $Y:=Z_0$, and put $\omega(g):=\sigma Z_0$. Then
\[
\log a(g^n)=n\log b(g)+(\log n)\,\omega(g)+O(1),
\]
and $\omega(g)$ is the unique element of $\af$ with this property. Moreover, $\norm{\omega(g)}=\norm{W(g)}$.
\end{theorem}

\begin{proof}
Let $\varepsilon_0$ be as in Lemma~\ref{lem:weyl}. As
\[
\Ad(k)^{-1}\big(n\Lambda(g)+(\log n)W(g)\big)=nX_0+(\log n)Z_0,
\]
and $\sigma\big(nX_0+(\log n)Z_0\big)\in\af^+$ for $\log n/n\le\varepsilon_0$, we have
\[
\big(n\Lambda(g)+(\log n)W(g)\big)^+=n\sigma X_0+(\log n)\sigma Z_0=n\log b(g)+(\log n)\,\omega(g)
\]
for large $n$, using $\sigma X_0=X_0^+=\log b(g)$. Put $R_n:=\log|g^n|-n\Lambda(g)-(\log n)W(g)$. Lemma~\ref{lem:lip} and Theorem~\ref{thm:lie} give
\begin{align*}
&\norm{\log a(g^n)-n\log b(g)-(\log n)\omega(g)}\\
&\quad=\norm{(\log|g^n|)^+-\big(n\Lambda(g)+(\log n)W(g)\big)^+}\\
&\quad\le\norm{R_n}=O(1).
\end{align*}
Uniqueness holds because $\omega(g)=\lim_n(\log a(g^n)-n\log b(g))/\log n$. Finally, $\Ad(k)$ and $\sigma$ preserve norms, so $\norm{\omega(g)}=\norm{Z_0}=\norm{W(g)}$.
\end{proof}

\begin{example}\label{ex:lie-chamber}
The following example in $SL_3(\R)$ shows how the choice of $\sigma$ in Theorem~\ref{thm:lie-cartan} depends on $X_0$. Let $\lambda>0$, put $t:=\log\lambda$, and take
\[
g:=\begin{pmatrix}\lambda&1&0\\0&\lambda&0\\0&0&\lambda^{-2}\end{pmatrix}.
\]
With the diagonal matrices as $\af$, and with $\af^+$ consisting of those whose entries decrease, we may choose
\[
X_0=\diag(t,t,-2t),\qquad Z_0=\diag(-1,1,0).
\]
For $\lambda>1$ and small $\varepsilon>0$, the diagonal entries of $X_0+\varepsilon Z_0$, in decreasing order, are $t+\varepsilon,t-\varepsilon,-2t$, so $\sigma$ interchanges the first two coordinates. For $0<\lambda<1$, they are $-2t,t+\varepsilon,t-\varepsilon$, and for $\lambda=1$, they are $\varepsilon,0,-\varepsilon$. Consequently,
\[
\omega(g)=\begin{cases}
\diag(1,-1,0),&\lambda>1,\\[2pt]
\diag(1,0,-1),&\lambda=1,\\[2pt]
\diag(0,1,-1),&0<\lambda<1.
\end{cases}
\]
For $\lambda>1$, the eigenvalue $\lambda$, whose Jordan block carries the weights $1$ and $-1$, has the larger modulus, and for $0<\lambda<1$, the eigenvalue $\lambda^{-2}$, which carries the weight $0$, has the larger modulus. For $\lambda=1$, the element $g$ is unipotent, and $\omega(g)=Z_0^+$ (cf.\ Remark~\ref{rem:lie}(b)). Thus the same $Z_0$ gives three different elements $\omega(g)$, depending on the hyperbolic part of $g$. Figure~\ref{fig:chambers} shows the cases $\lambda\ne1$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.1,>=stealth,pt/.style={circle,fill,inner sep=1.2pt},opt/.style={circle,draw,fill=white,inner sep=1.2pt}]
\foreach \sh/\cap in {0/{(a) $\lambda>1$},6.6/{(b) $0<\lambda<1$}}{
\begin{scope}[xshift=\sh cm]
\fill[gray!18] (0,0)--(30:2) arc (30:90:2)--cycle;
\foreach \a in {30,90,150}{\draw[gray] (\a:2)--(\a+180:2);}
\node[gray,font=\scriptsize,above] at (90:2) {$x_1=x_2$};
\node[gray,font=\scriptsize,right] at (30:2) {$x_2=x_3$};
\node[gray,font=\scriptsize,left] at (150:2) {$x_1=x_3$};
\node at (40:1.75) {$\af^+$};
\node at (0,-2.45) {\cap};
\end{scope}}
\draw[->] (0,1.2)--(-0.5,1.2); \draw[->] (0,1.2)--(0.5,1.2);
\node[pt,label=below:{$X_0$}] at (0,1.2) {};
\node[opt,label=above:{$Y$}] at (-0.5,1.2) {};
\node[pt,label=above:{$\sigma Y$}] at (0.5,1.2) {};
\begin{scope}[xshift=6.6cm]
\draw[->] (0,-1.2)--(-0.5,-1.2);
\draw[->] (1.039,0.6)--(0.789,1.033);
\node[pt,label=right:{$X_0$}] at (0,-1.2) {};
\node[opt,label=left:{$Y$}] at (-0.5,-1.2) {};
\node[pt,label=right:{$\sigma X_0$}] at (1.039,0.6) {};
\node[pt,label=left:{$\sigma Y$}] at (0.789,1.033) {};
\end{scope}
\end{tikzpicture}
\caption{The plane $\af$ of real diagonal matrices $\diag(x_1,x_2,x_3)$ of trace $0$, with the three walls and the closed Weyl chamber $\af^+$ (shaded), for the element $g$ of Example~\ref{ex:lie-chamber}. Here $Y:=X_0+\varepsilon Z_0$ for a small $\varepsilon>0$. In both cases, $X_0$ lies on a wall, $Y$ lies in an adjacent open chamber, and $\sigma$ maps $Y$ into $\af^+$, so that $\omega(g)=\sigma Z_0$ is the direction from $\sigma X_0$ to $\sigma Y$. In (a), $\sigma$ is the reflection in the wall $x_1=x_2$, and in (b), it is the reflection in the wall $x_1=x_3$.}\label{fig:chambers}
\end{figure}
\end{example}

\begin{corollary}\label{cor:lie-rate}
For every $g\in G$, the quantities
\[
\norm{\frac1n\log|g^n|-\Lambda(g)},\qquad
\norm{\frac1n\log a(g^n)-\log b(g)}
\]
are $O(1/n)$ if $u(g)=1$, and are bounded above and below by positive multiples of $\log n/n$ for large $n$ otherwise.
\end{corollary}

\begin{proof}
By Theorems~\ref{thm:lie} and~\ref{thm:lie-cartan}, if $u(g)=1$, then $W(g)=\omega(g)=0$, and otherwise both are nonzero and $\norm{\omega(g)}=\norm{W(g)}$.
\end{proof}

\begin{remark}\label{rem:lie}
(a) For $G=SL_m(\C)$, comparing Theorem~\ref{thm:lie} with Theorem~\ref{thm:second} shows that $\Lambda(g)=\log H(g)$ and that $W(g)$ is the weight operator of the matrix $g$, and comparing Theorem~\ref{thm:lie-cartan} with Corollary~\ref{cor:singular} shows that $\omega(g)$ is the diagonal matrix with entries $w_1,\ldots,w_m$. In this case, the condition on $\sigma$ in Theorem~\ref{thm:lie-cartan}, namely $\sigma(X_0+\varepsilon Z_0)\in\af^+$ for small $\varepsilon\ge0$, corresponds to the decreasing lexicographic order of the growth types. For $g:=i\left(\begin{smallmatrix}1&1\\0&-1\end{smallmatrix}\right)\in SL_2(\C)$, we have $|g^n|=|A^n|$ with $A$ as in Example~\ref{ex:third}, so the remainder $R_n$ need not converge.

(b) Suppose that $h(g)=1$. Then $X_0=0$ and $b(g)=1$, and Theorem~\ref{thm:lie-cartan} reads $\log a(g^n)=(\log n)\,Z_0^++O(1)$, where $Z_0^+$ is the element of $\af^+$ which is conjugate to the semisimple element $Z_g$ of an $\slt$-triple containing $N_g$. This is \cite[Lemma 3.5]{KimOhPan26}, where $N_g$ is the nilpositive element of the $\slt$-triple, and its semisimple element is $-Z_g$ in our notation. As $\Ad(\Omega_g)Z_g=-Z_g$ (see the proof of Proposition~\ref{prop:Gnormal}), the two descriptions agree. For instance, for $g:=\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)\in SL_2(\R)$, we have $X_g=0$ and $N_g=\left(\begin{smallmatrix}0&1\\0&0\end{smallmatrix}\right)$, and we may take $N_g^+=\left(\begin{smallmatrix}0&0\\1&0\end{smallmatrix}\right)$ and $Z_g=\diag(-1,1)$. Then $Z_0^+=\diag(1,-1)$, and Theorem~\ref{thm:lie-cartan} gives $\log a(g^n)=(\log n)\diag(1,-1)+O(1)$, that is, $s_1(g^n)$ grows like $n$. By Example~\ref{ex:lie-chamber}, $\omega(g)$ is not determined by $Z_g$ alone in general, as the choice of $\sigma$ also depends on $X_0$. For a unipotent element $u$, an upper bound of the form $2\log n+O(1)$ for the values of the simple roots on the Cartan projection of $u^n$ is proved in \cite[Claim 2.28]{GueritaudGuichardKasselWienhard17}, by means of a homomorphism from $SL_2(\R)$.
\end{remark}

\appendix
\section{Recovering the Jordan form, and a geometric interpretation}\label{app:complements}

The two remarks in this appendix complement the main results, and are not used elsewhere in the article. By Remark~\ref{rem:similarity}, the spectra of $H(A)$ and $W(A)$ depend only on the Jordan form of $A$, but they do not determine it, as they involve the eigenvalues of $A$ only through their moduli.

\begin{remark}\label{rem:measure}
For an eigenvalue $\lambda$ of $A$, let $N^{(\lambda)}$ be the restriction of $N$ to the generalized eigenspace $\ker(A-\lambda)^m$, and consider the probability measure
\[
\mu^{(2)}_A:=\frac1m\sum_{\lambda\in\mathrm{sp}(A)}\ \sum_{w\in\Z}m_w\big(N^{(\lambda)}\big)\,\delta_{(\lambda,w)}
\]
on $\C\times\Z$. By Lemma~\ref{lem:weight}(c) and (d), two matrices $A,A'\in M_m(\C)$ are similar if and only if $\mu^{(2)}_A=\mu^{(2)}_{A'}$. The measure $\mu^{(2)}_A$ is determined by the matrices $H(A-\lambda_0)$ and $W(A-\lambda_0)$, $\lambda_0\in\C\setminus\mathrm{sp}(A)$. Indeed, let $\tr:=\frac1m\Tr$, and for $w\in\Z$, let $\mu_{A,w}:=\mu^{(2)}_A(\,\cdot\times\{w\})$. The Jordan--Chevalley decomposition of $A-\lambda_0$ is $(D-\lambda_0)+N$, so by \eqref{eq:W} and Lemma~\ref{lem:weight}(d),
\[
\tr\Big(\log H(A-\lambda_0)\,\mathbf 1_{\{w\}}\big(W(A-\lambda_0)\big)\Big)=\int_\C\log|z-\lambda_0|\,d\mu_{A,w}(z),
\]
that is, the logarithmic potential of the finitely supported measure $\mu_{A,w}$, evaluated at $\lambda_0$. As a function of $\lambda_0$, this potential is locally integrable on $\C$, and its distributional Laplacian is $2\pi\mu_{A,w}$, since the distributional Laplacian of $z\mapsto\log|z-\lambda|$ is $2\pi$ times the Dirac measure at $\lambda$ (see \cite[Chapter 3]{Ransford95}). As $\mathrm{sp}(A)$ is finite, the left-hand sides, for $\lambda_0\in\C\setminus\mathrm{sp}(A)$, determine this potential almost everywhere, and hence as an element of $L^1_{\mathrm{loc}}(\C)$. Only these scalar values enter, and no continuity of the matrices $H(A-\lambda_0)$ and $W(A-\lambda_0)$ in $\lambda_0$ is needed. Thus the left-hand sides, for $\lambda_0\in\C\setminus\mathrm{sp}(A)$ and $w\in\Z$, determine $\mu^{(2)}_A$. Summing over $w$, we get $\tr\log H(A-\lambda_0)=\frac1m\log|\det(A-\lambda_0)|$. Thus the matrices $H(A-\lambda_0)$ alone determine the eigenvalue distribution of $A$, whereas the matrices $W(A-\lambda_0)$ are needed for the Jordan form.
\end{remark}

\begin{remark}\label{rem:geometry}
Let $SL_2(\R)$ act on the upper half-plane $\mathbb H$ by M\"obius transformations, and equip $\mathbb H$ with the hyperbolic metric, for which $\cosh d(z,z')=1+|z-z'|^2/(2\operatorname{Im}z\operatorname{Im}z')$ (see \cite{Beardon83}), so that $d(i,g\cdot i)=2\log s_1(g)$. The powers of $\diag(e^{t/2},e^{-t/2})$ move $i$ along a geodesic at linear speed, whereas the unipotent element $u:=\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$ moves $i$ along the horocycle $\{\operatorname{Im}z=1\}$, and $d(i,u^n\cdot i)=2\log n+O(n^{-2})$, in accordance with $\log s_1(u^n)=\log n+O(n^{-2})$.

Similarly, for invertible $A$, the orbit of the identity under the powers of $A^*$, for the action $g\cdot X:=gXg^*$ on the positive definite matrices, a space of nonpositive curvature for the trace metric (see \cite[Chapter 6]{Bhatia07}), consists of the points $|A^n|^2$, and by Theorem~\ref{thm:second}, $2\log|A^n|=2n\log H(A)+2(\log n)W(A)+O(1)$.

Thus, in logarithmic coordinates, the orbit moves away from the identity at linear speed in the direction of $\log H(A)$, which is the point of view of Bowen, Hayes and Lin \cite{BowenHayesLin21} on the limit, and its deviation from this linear motion is $2(\log n)W(A)$, up to a bounded error.
\end{remark}

\section{Structure theory of real semisimple Lie groups}\label{app:lie-background}
We collect the definitions and standard structural results used in Section~\ref{sec:lie}. Our general references are \cite[Chapter VI]{Knapp} and \cite{Kostant73}. Throughout Section~\ref{sec:lie} and this appendix, $G$ is a noncompact connected real semisimple Lie group with Lie algebra $\g$, and we follow the notation of \cite{HuangTam}.

We write $\ad\colon\g\to\operatorname{End}(\g)$ and $\Ad\colon G\to GL(\g)$ for the adjoint representations, so that $\Ad(\exp Y)=\exp(\ad Y)$ for $Y\in\g$, and $\mathrm B(X,Y):=\Tr(\ad X\ad Y)$ for the Killing form of $\g$. Since the centre of $\g$ is trivial, $\ad$ is injective. An element $X\in\g$ is \emph{nilpotent} if $\ad X$ is nilpotent, and \emph{hyperbolic} if $\ad X$ is diagonalizable with real eigenvalues.

A \emph{Cartan involution} of $\g$ is an automorphism $\theta$ of $\g$ with $\theta^2=I$ for which $\ip XY_\theta:=-\mathrm B(X,\theta Y)$ is an inner product on $\g$. Every real semisimple Lie algebra has a Cartan involution, and the Killing form is invariant, that is, $\mathrm B([X,Y],U)=\mathrm B(X,[Y,U])$ for $X,Y,U\in\g$ (see \cite[Chapter VI]{Knapp}). We fix a Cartan involution, and let $\kf$ and $\pf$ be its eigenspaces for the eigenvalues $1$ and $-1$. Then $\g=\kf\oplus\pf$, the \emph{Cartan decomposition} of $\g$, and $[\kf,\kf]\subseteq\kf$ and $[\kf,\pf]\subseteq\pf$.

We regard $\Ad(g)$, $g\in G$, as invertible operators on the real Hilbert space $(\g,\ip\cdot\cdot_\theta)$, and on its complexification $\g_\C$, with the Hermitian extension of $\ip\cdot\cdot_\theta$. Through an orthonormal basis of $\g_\C$, the results for matrices apply to these operators. The invariance of $\mathrm B$ gives $(\ad X)^*=-\ad\theta X$ for $X\in\g$. As $\ad$ is injective, $\ad X$ is self-adjoint if and only if $X\in\pf$, and skew-adjoint if and only if $X\in\kf$. In particular, the elements of $\pf$ are hyperbolic. For $X\in\pf$, we write $\norm{X}:=\ip{X}{X}_\theta^{1/2}$ for the norm induced by the inner product.

Let $K$ be the analytic subgroup of $G$ with Lie algebra $\kf$. As $K$ is generated by $\exp\kf$, and $\ad Y$ is skew-adjoint and leaves $\pf$ invariant for $Y\in\kf$, the operators $\Ad(k)$, $k\in K$, are orthogonal and leave $\pf$ invariant. In particular, the norm on $\pf$ is invariant under $\Ad(K)$.

\begin{theorem}[Global Cartan decomposition {\cite[Theorem 6.31]{Knapp}}]\label{thm:cartan}
The map $K\times\pf\to G$, $(k,X)\mapsto k\exp X$, is a diffeomorphism.
\end{theorem}

Thus every $g\in G$ can be written uniquely as $g=k(g)\,|g|$ with $k(g)\in K$ and $|g|\in\exp\pf$, and we call $|g|$ the \emph{absolute value} of $g$. Moreover, $\exp$ maps $\pf$ diffeomorphically onto $\exp\pf$. We denote the inverse map by $\log\colon\exp\pf\to\pf$, and put $|g|^t:=\exp(t\log|g|)$ for $t\in\R$. If the centre of $G$ is infinite, then $K$ is not compact, and we never use the compactness of $K$. Some of the results quoted below are often stated for groups with finite centre, so we explain why they hold in our setting. Theorems~\ref{thm:cartan} and~\ref{thm:iwasawa} are stated in \cite[Theorems 6.31 and 6.46]{Knapp} for arbitrary semisimple Lie groups, without any assumption on the centre, and \cite[Theorem 6.31(f)]{Knapp} shows that $K$ is compact if and only if the centre of $G$ is finite. Theorem~\ref{thm:kostant} is discussed after its statement. The remaining results, Theorems~\ref{thm:roots} and~\ref{thm:convexity}, concern only $\g$, $\af$ and the group $\Ad(K)$ of operators on $\g$. As $K$ is generated by $\exp\kf$, the group $\Ad(K)$ is generated by the operators $\Ad(\exp X)=\exp(\ad X)$, $X\in\kf$, that is, it is the analytic subgroup of $\Ad(G)$ with Lie algebra $\ad\kf$. Thus $\Ad(K)$ is the same for $G$ and for the adjoint group $\Ad(G)$, the group of inner automorphisms of $\g$. The centre of $\Ad(G)$ is trivial, and by \cite[Theorem 6.31(f)]{Knapp}, applied to $\Ad(G)$, the group $\Ad(K)$ is compact. Hence it suffices to know Theorems~\ref{thm:roots} and~\ref{thm:convexity} for $\Ad(G)$. For $G=SL_m(\C)$ and $\theta(X)=-X^*$, we have $K=SU(m)$, and $|g|=(g^*g)^{1/2}$ is the absolute value of the matrix $g$ in the sense of Section~\ref{sec:intro}.

Let $\af\subseteq\pf$ be a maximal abelian subspace. The operators $\ad H$, $H\in\af$, are self-adjoint and commute, so $\g$ is the orthogonal direct sum of the joint eigenspaces
\[
\g_\alpha:=\{Y\in\g:\ [H,Y]=\alpha(H)\,Y\text{ for every }H\in\af\},\qquad\alpha\in\af^*,
\]
and the Jacobi identity gives $[\g_\alpha,\g_\beta]\subseteq\g_{\alpha+\beta}$. The nonzero $\alpha\in\af^*$ with $\g_\alpha\ne0$ are called \emph{restricted roots}, and we denote their finite set by $\Sigma$. For $\alpha\in\Sigma$, let $H_\alpha\in\af$ be given by $\alpha(H)=\ip{H_\alpha}H_\theta$ for $H\in\af$, and let $s_\alpha$ be the orthogonal reflection of $\af$ in $\ker\alpha$, namely $s_\alpha H:=H-2\alpha(H)H_\alpha/\alpha(H_\alpha)$. If $\varpi\in\af$ satisfies $\alpha(\varpi)\ne0$ for every $\alpha\in\Sigma$, then we call $\{\alpha\in\Sigma:\alpha(\varpi)>0\}$ a \emph{positive system} of restricted roots. We fix such an element $\varpi$, with positive system $\Sigma^+$, and call
\[
\af^+:=\{H\in\af:\ \alpha(H)\ge0\text{ for every }\alpha\in\Sigma^+\}
\]
the \emph{closed Weyl chamber}. The \emph{Weyl group} $\mathfrak W$ is the group of the restrictions to $\af$ of the operators $\Ad(k)$, where $k\in K$ satisfies $\Ad(k)\af=\af$.

\begin{theorem}[Maximal abelian subspaces and the Weyl group {\cite[Theorems 6.51 and 6.57]{Knapp}}]\label{thm:roots}
The following assertions hold:
\begin{enumerate}
\item[\textup{(a)}] for every maximal abelian subspace $\af'$ of $\pf$, there is $k\in K$ with $\Ad(k)\af'=\af$;
\item[\textup{(b)}] $\mathfrak W$ is the finite group generated by the reflections $s_\alpha$, $\alpha\in\Sigma$.
\end{enumerate}
\end{theorem}

An element $e\in G$ is \emph{elliptic} if $\Ad(e)$ is diagonalizable over $\C$ with eigenvalues of modulus $1$. An element $h\in G$ is \emph{hyperbolic} if $h=\exp X$ for a hyperbolic element $X\in\g$, and $u\in G$ is \emph{unipotent} if $u=\exp N$ for a nilpotent element $N\in\g$. Put $A_+:=\exp\af^+$.

\begin{theorem}[Kostant's multiplicative Jordan decomposition {\cite[Propositions 2.1 and 2.4, and Remark 3.2]{Kostant73}}]\label{thm:kostant}
The following assertions hold:
\begin{enumerate}
\item[\textup{(a)}] every $g\in G$ can be written uniquely as $g=e(g)h(g)u(g)$, where $e(g)$, $h(g)$ and $u(g)$ commute, $e(g)$ is elliptic, $h(g)$ is hyperbolic and $u(g)$ is unipotent;
\item[\textup{(b)}] every hyperbolic element of $\g$ is $\Ad(G)$-conjugate to a unique element of $\af^+$, and every hyperbolic element of $G$ is conjugate to a unique element of $A_+$.
\end{enumerate}
\end{theorem}

The decomposition in (a) is called the \emph{complete multiplicative Jordan decomposition} of $g$, or simply its multiplicative Jordan decomposition. Kostant proves these assertions for an arbitrary Lie group with Lie algebra $\g$, without any assumption on its centre. The first part of (b) is \cite[Remark 3.2]{Kostant73}, and the second part follows from it and \cite[Proposition 2.4]{Kostant73}.

The exponential map is injective on the hyperbolic elements of $\g$. Indeed, if $X,X'\in\g$ are hyperbolic with $\exp X=\exp X'$, then $\exp(\ad X)=\exp(\ad X')$. The operator $\ad X'$ commutes with $\exp(\ad X')$, so it leaves invariant the eigenspaces of $\exp(\ad X)$, which are those of $\ad X$, and it acts on each of them as a diagonalizable operator with real eigenvalues whose exponential is a scalar. Hence $\ad X'=\ad X$, and $X'=X$.

Thus $h(g)=\exp X_g$ for a unique hyperbolic element $X_g\in\g$. Similarly, $u(g)=\exp N_g$ for a unique nilpotent element $N_g\in\g$, as $\ad N_g$ is the logarithm of the unipotent operator $\Ad(u(g))$. By Theorem~\ref{thm:kostant}(b), $h(g)$ is conjugate to a unique element $b(g)\in A_+$. If $Y\in\g$ is hyperbolic, then $\exp Y$ is its own hyperbolic part, and $x^{-1}(\exp Y)x=b(\exp Y)$ for some $x\in G$, whence
\begin{equation}\label{eq:hyperbolic}
\Ad(x)^{-1}Y=\log b(\exp Y)\in\af^+ .
\end{equation}

In the following lemma, we collect the facts about $\af^+$ which we need. They are standard, and we include a proof based on Theorems~\ref{thm:roots} and \ref{thm:kostant}.

\begin{lemma}\label{lem:chamber}
The following assertions hold:
\begin{enumerate}
\item[\textup{(a)}] every $\mathfrak W$-orbit in $\af$ meets $\af^+$ in exactly one point;
\item[\textup{(b)}] every $X\in\pf$ is $\Ad(K)$-conjugate to a unique element $X^+\in\af^+$, which lies in $\mathfrak WX$ if $X\in\af$;
\item[\textup{(c)}] $\ip X{\sigma H}_\theta\le\ip XH_\theta$ for $X,H\in\af^+$ and $\sigma\in\mathfrak W$.
\end{enumerate}
\end{lemma}

\begin{proof}
To begin with, we note that two elements of $\af^+$ which are $\Ad(G)$-conjugate are equal, by Theorem~\ref{thm:kostant}(b), as the elements of $\pf$ are hyperbolic. Let $H\in\af$, let $Z\in\af$ with $\alpha(Z)>0$ for every $\alpha\in\Sigma^+$, and let $Y$ be an element of the finite set $\mathfrak WH$ at which $\ip Z\cdot_\theta$ attains its maximum. If $\alpha(Y)<0$ for some $\alpha\in\Sigma^+$, then $s_\alpha Y\in\mathfrak WH$ by Theorem~\ref{thm:roots}(b), and
\[
\ip Z{s_\alpha Y}_\theta=\ip ZY_\theta-\frac{2\alpha(Y)\alpha(Z)}{\alpha(H_\alpha)}>\ip ZY_\theta ,
\]
which is impossible. Hence $Y\in\af^+$. The elements of $\mathfrak WH$ are $\Ad(K)$-conjugate to one another, so $Y$ is the only element of $\mathfrak WH$ in $\af^+$, and (a) follows. If $H\in\af^+$, then $Y=H$, that is, $\ip Z{\sigma H}_\theta\le\ip ZH_\theta$ for $\sigma\in\mathfrak W$. For $X\in\af^+$ and $t>0$, the element $Z:=X+t\varpi$ satisfies $\alpha(Z)\ge t\alpha(\varpi)>0$ for $\alpha\in\Sigma^+$, and letting $t\to0$, we get (c). Every $X\in\pf$ lies in a maximal abelian subspace of $\pf$, so it is $\Ad(K)$-conjugate to an element of $\af$ by Theorem~\ref{thm:roots}(a), and to an element of $\af^+$ by (a). This element is unique, by our first observation, and for $X\in\af$, it is the element of $\af^+$ in $\mathfrak WX$.
\end{proof}

By Theorem~\ref{thm:cartan} and Lemma~\ref{lem:chamber}(b), every $g\in G$ lies in $Ka(g)K$ for a unique element $a(g)\in A_+$, and $\log a(g)=(\log|g|)^+$. We call $\log a(g)\in\af^+$ the \emph{Cartan projection} of $g$. For $G=SL_m(\C)$, with $\af$ the real diagonal matrices of trace $0$ and $\af^+$ those with decreasing diagonal entries, $\log a(g)$ and $\log b(g)$ are the diagonal matrices with entries $\log s_i(g)$ and $\log|\lambda_i(g)|$, respectively. We also use the following three theorems.

\begin{theorem}[Kostant's convexity theorem {\cite[Theorem 8.2]{Kostant73}}]\label{thm:convexity}
Let $\mathrm{pr}\colon\pf\to\af$ be the orthogonal projection, and let $H\in\af$. Then $\mathrm{pr}(\Ad(K)H)$ is the convex hull of $\mathfrak WH$.
\end{theorem}

\begin{theorem}[Iwasawa decomposition {\cite[Proposition 6.43 and Theorem 6.46]{Knapp}}]\label{thm:iwasawa}
Let $\Sigma'$ be a positive system of restricted roots, and put $\nf:=\bigoplus_{\alpha\in\Sigma'}\g_\alpha$. Then $\nf$ is a Lie subalgebra of $\g$. If $\mathscr N$ is the analytic subgroup of $G$ with Lie algebra $\nf$, then the map $K\times\exp\af\times\mathscr N\to G$, $(k,a,n)\mapsto kan$, is a diffeomorphism.
\end{theorem}

\begin{theorem}[Jacobson--Morozov theorem {\cite[Chapter III, Theorem 17]{Jacobson62}}]\label{thm:jm}
Let $\mathfrak s$ be a real semisimple Lie algebra, and let $N\in\mathfrak s$ be nonzero with $\ad N$ nilpotent. Then there are $N^+,Z\in\mathfrak s$ such that $[Z,N^+]=2N^+$, $[Z,N]=-2N$ and $[N^+,N]=Z$.
\end{theorem}

The triples in Theorem~\ref{thm:jm} follow the sign convention of Section~\ref{subsec:weight}. We need the following form of Theorem~\ref{thm:jm}, in which the $\slt$-triple commutes with a given hyperbolic element (cf.\ the proof of \cite[Lemma 3.5]{KimOhPan26}).

\begin{lemma}\label{lem:centralizer}
Let $X,N\in\g$ with $[X,N]=0$, where $X$ is hyperbolic and $N$ is nilpotent. Then there are $N^+,Z\in\g$ commuting with $X$ such that $[Z,N^+]=2N^+$, $[Z,N]=-2N$ and $[N^+,N]=Z$.
\end{lemma}

\begin{proof}
If $N=0$, we may take $N^+=Z=0$, so let $N\ne0$. By \eqref{eq:hyperbolic}, $\Ad(x)^{-1}X\in\af^+$ for some $x\in G$, and replacing $X$ and $N$ by $\Ad(x)^{-1}X$ and $\Ad(x)^{-1}N$, we may assume that $X\in\pf$. Let $\zf$ be the centralizer of $X$ in $\g$. As $\theta X=-X$, we have $\theta\zf=\zf$, and as $(\ad Y)^*=-\ad\theta Y$ for $Y\in\g$, the Lie algebra $\ad(\zf)$ is closed under taking adjoints. In an orthonormal basis of $\g$, it is thus a Lie algebra of real matrices closed under transposition, so it is reductive by \cite[Proposition 1.59]{Knapp}. As $\ad$ is injective, $\zf$ is reductive as well, and by \cite[Corollary 1.56]{Knapp}, $\zf=\mathfrak c\oplus\mathfrak s$, where $\mathfrak c$ is the centre of $\zf$ and $\mathfrak s:=[\zf,\zf]$ is semisimple.

The centre $\mathfrak c$ is invariant under $\theta$, so $\mathrm B(C,\theta C)=-\ip CC_\theta<0$ for $0\ne C\in\mathfrak c$, and the restriction of $\mathrm B$ to $\mathfrak c$ is nondegenerate. Write $N=N_{\mathfrak c}+N_{\mathfrak s}$ with $N_{\mathfrak c}\in\mathfrak c$ and $N_{\mathfrak s}\in\mathfrak s$. For $C\in\mathfrak c$, the operators $\ad N$ and $\ad C$ commute, and $\ad N$ is nilpotent, so $\ad N\ad C$ is nilpotent and $\mathrm B(N,C)=0$. Moreover, $\mathrm B([Y,Y'],C)=\mathrm B(Y,[Y',C])=0$ for $Y,Y'\in\zf$, whence $\mathrm B(N_{\mathfrak s},C)=0$. Therefore $\mathrm B(N_{\mathfrak c},C)=0$ for every $C\in\mathfrak c$, so $N_{\mathfrak c}=0$, that is, $N\in\mathfrak s$. As $\ad N$ is nilpotent on $\g$, it is nilpotent on $\mathfrak s$, and Theorem~\ref{thm:jm}, applied in $\mathfrak s$, gives $N^+,Z\in\mathfrak s\subseteq\zf$ with the asserted relations.
\end{proof}

\section*{Acknowledgements}
Claude (Anthropic) has been used in developing and refining the exposition in this article. The author takes full responsibility for its contents.


\begin{thebibliography}{99}

\bibitem{Beardon83} A. F. Beardon, \emph{The geometry of discrete groups}, Graduate Texts in Mathematics, vol. 91, Springer-Verlag, New York, 1983.

\bibitem{BhatBala24} B. V. R. Bhat and N. Bala, \emph{Nayak's theorem for compact operators}, preprint, arXiv:2408.16994, 2024.

\bibitem{Bhatia97} R. Bhatia, \emph{Matrix analysis}, Graduate Texts in Mathematics, vol. 169, Springer-Verlag, New York, 1997.

\bibitem{Bhatia07} R. Bhatia, \emph{Positive definite matrices}, Princeton Series in Applied Mathematics, Princeton University Press, Princeton, NJ, 2007.

\bibitem{BowenHayesLin21} L. Bowen, B. Hayes and Y. Lin, \emph{A multiplicative ergodic theorem for von Neumann algebra valued cocycles}, Comm. Math. Phys. \textbf{384} (2021), 1291--1350.

\bibitem{CattaniKaplanSchmid86} E. Cattani, A. Kaplan and W. Schmid, \emph{Degeneration of Hodge structures}, Ann. of Math. (2) \textbf{123} (1986), 457--535.

\bibitem{CollingwoodMcGovern93} D. H. Collingwood and W. M. McGovern, \emph{Nilpotent orbits in semisimple Lie algebras}, Van Nostrand Reinhold Mathematics Series, Van Nostrand Reinhold Co., New York, 1993.

\bibitem{Corduneanu68} C. Corduneanu, \emph{Almost periodic functions}, Interscience Tracts in Pure and Applied Mathematics, no. 22, Interscience Publishers, New York, 1968.

\bibitem{Davis70} C. Davis, \emph{On a theorem of Yamamoto}, Numer. Math. \textbf{14} (1970), 297--298.

\bibitem{DavisKahan70} C. Davis and W. M. Kahan, \emph{The rotation of eigenvectors by a perturbation. III}, SIAM J. Numer. Anal. \textbf{7} (1970), 1--46.

\bibitem{Deligne80} P. Deligne, \emph{La conjecture de Weil. II}, Inst. Hautes \'Etudes Sci. Publ. Math. \textbf{52} (1980), 137--252.

\bibitem{FlajoletOdlyzko90} P. Flajolet and A. Odlyzko, \emph{Singularity analysis of generating functions}, SIAM J. Discrete Math. \textbf{3} (1990), 216--240.

\bibitem{Gautschi53a} W. Gautschi, \emph{The asymptotic behaviour of powers of matrices}, Duke Math. J. \textbf{20} (1953), 127--140.

\bibitem{Gautschi53b} W. Gautschi, \emph{The asymptotic behaviour of powers of matrices. II}, Duke Math. J. \textbf{20} (1953), 375--379.

\bibitem{GohbergKaashoekKos96} I. Gohberg, M. A. Kaashoek and J. Kos, \emph{The asymptotic behavior of the singular values of matrix powers and applications}, Linear Algebra Appl. \textbf{245} (1996), 55--76.

\bibitem{GueritaudGuichardKasselWienhard17} F. Gu\'eritaud, O. Guichard, F. Kassel and A. Wienhard, \emph{Anosov representations and proper actions}, Geom. Topol. \textbf{21} (2017), 485--584.

\bibitem{HaagerupSchultz09} U. Haagerup and H. Schultz, \emph{Invariant subspaces for operators in a general $\mathrm{II}_1$-factor}, Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{109} (2009), 19--111.

\bibitem{HuangTam} H. Huang and T.-Y. Tam, \emph{Extensions of Yamamoto--Nayak's theorem}, preprint, arXiv:2308.04101v3, 2024.

\bibitem{Humphreys72} J. E. Humphreys, \emph{Introduction to Lie algebras and representation theory}, Graduate Texts in Mathematics, vol. 9, Springer-Verlag, New York, 1972.

\bibitem{Jacobson62} N. Jacobson, \emph{Lie algebras}, Interscience Tracts in Pure and Applied Mathematics, no. 10, Interscience Publishers, New York--London, 1962.

\bibitem{Kato} T. Kato, \emph{Perturbation theory for linear operators}, reprint of the 1980 edition, Classics in Mathematics, Springer-Verlag, Berlin, 1995.

\bibitem{KimOhPan26} D. M. Kim, H. Oh and W. Pan, \emph{Higher-rank local mixing for cusped positive representations}, preprint, arXiv:2610.12254, 2026.

\bibitem{Knapp} A. W. Knapp, \emph{Lie groups beyond an introduction}, 2nd ed., Progress in Mathematics, vol. 140, Birkh\"auser, Boston, 2002.

\bibitem{Kostant73} B. Kostant, \emph{On convexity, the Weyl group and the Iwasawa decomposition}, Ann. Sci. \'Ecole Norm. Sup. (4) \textbf{6} (1973), 413--455.

\bibitem{Nayak23} S. Nayak, \emph{A stronger form of Yamamoto's theorem on singular values}, Linear Algebra Appl. \textbf{679} (2023), 231--245.

\bibitem{NayakVNA} S. Nayak, \emph{The second layer of the normalized power sequence in finite von Neumann algebras}, preprint, 2026.

\bibitem{NayakShekhawatSpectral} S. Nayak and R. Shekhawat, \emph{On the convergence of the normalized power sequence of spectral operators}, J. Operator Theory \textbf{96} (2026), 121--143.

\bibitem{NayakShekhawatRiesz} S. Nayak and R. Shekhawat, \emph{On the convergence of the normalized power sequence of Riesz operators}, preprint, arXiv:2606.13743, 2026.

\bibitem{Ransford95} T. Ransford, \emph{Potential theory in the complex plane}, London Mathematical Society Student Texts, vol. 28, Cambridge University Press, Cambridge, 1995.

\bibitem{Schmid73} W. Schmid, \emph{Variation of Hodge structure: the singularities of the period mapping}, Invent. Math. \textbf{22} (1973), 211--319.

\bibitem{Stewart84} G. W. Stewart, \emph{On the asymptotic behavior of scaled singular value and QR decompositions}, Math. Comp. \textbf{43} (1984), 483--489.

\bibitem{TamHuang06} T.-Y. Tam and H. Huang, \emph{An extension of Yamamoto's theorem on the eigenvalues and singular values of a matrix}, J. Math. Soc. Japan \textbf{58} (2006), 1197--1202.

\bibitem{Wedin72} P.-\AA. Wedin, \emph{Perturbation bounds in connection with singular value decomposition}, BIT \textbf{12} (1972), 99--111.

\bibitem{Yamamoto67} T. Yamamoto, \emph{On the extreme values of the roots of matrices}, J. Math. Soc. Japan \textbf{19} (1967), 173--178.

\bibitem{Yamamoto68} T. Yamamoto, \emph{On the eigenvalues of compact operators in a Hilbert space}, Numer. Math. \textbf{11} (1968), 211--219.

\end{thebibliography}
\end{document}